\documentclass[11pt,a4paper]{article}
\newcommand{\PaperTitle}{Random words with prescribed multiplicities and their longest increasing subsequences}
\newcommand{\TitleLines}{Random words with prescribed multiplicities\\[.13em]and their longest increasing subsequences}
\newcommand{\ShortTitle}{Random words with prescribed multiplicities}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\Tr}{tr}
\newcommand{\eps}{\varepsilon}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newcommand{\dd}{\,d}
\newcommand{\wt}{\widetilde}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}

\newcommand{\cH}{\mathcal H}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cL}{\mathcal L}
\newcommand{\cN}{\mathcal N}

\newcommand{\bw}{\boldsymbol w}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\He}{\operatorname{He}}
\newcommand{\TV}{\mathrm{TV}}

\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\ind}{\mathbf 1}
\newcommand{\perm}{\operatorname{per}}
\newcommand{\Pois}{\operatorname{Pois}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\la}{\lambda}
\newcommand{\be}{\beta}

\newcommand{\ii}{\mathrm i}
\newcommand{\sumi}{\sum_{i=1}^k}
\newcommand{\calK}{\mathcal K}

\begin{document}
\frontmatterRMF
\begin{abstract}
Shuffle $d$ copies of each of $k$ letters uniformly, and write $N=kd$.
As $k$ tends to infinity, the longest weakly increasing subsequence
has Tracy--Widom fluctuations about $d+2\sqrt N$ on scale
$N^{1/6}(1+\sqrt{d/k})^{2/3}$, with convergence of moments,
for every sequence of positive integers $d$. For strict increase
we obtain a second Tracy--Widom regime, a discrete Hermite transition
and saturation. This answers the part of Gerin's question on
multiset permutations concerning the scale of length fluctuations.

For general counts $m_i$ of sum $N$, with $k,N$ tending to infinity,
we determine the total variation distance between the RSK shape
and that of a word of independent uniform letters. Equal counts
already give a nonzero limiting distance. We decompose the likelihood
by the number of tensor factors on which it is centred and control its
second moment by symmetric functions and Haar integration.

When $\sum_i(m_i-N/k)^2=O(N)$ we also describe the largest rows.
An excess of $\sqrt N$ marks the transition. Critical letters deform
the Airy kernel. Groups above the transition give independent Gaussian
Hermitian matrices with reduced diagonal variances. The remaining
upper edge, the first columns and the centred polynomial statistics
are asymptotically independent of one another and of these groups.
Rare letters deform the discrete Hermite process or leave a finite
random word controlling the defect from saturation.

For equal counts a separate expansion estimates the probability
of reading the full alphabet and its complement with relative
errors exponentially small in $k$, uniformly in $d$. The two
edges give thresholds for mixed moments of traces and coefficients
of a unitary characteristic polynomial or its reciprocal.
\end{abstract}
\begingroup\small\linespread{.94}\selectfont
\tableofcontents
\endgroup
\section{How much does fixing the number of each letter change?}
\label{sec:start}

A pack contains $d$ copies of each of $1,\ldots,k$. Shuffle the pack.
How long an increasing sequence can be read without going back?
For example, in
\[
                         2\ 1\ 1\ 3\ 3\ 2
\]
one can read $1,1,3,3$ if ties are allowed. Without ties one
cannot even read all three letters. Write $L_{\le}$ and $L_{<}$
for the two optimal lengths, with and without ties.

Put $N=kd$. Gerin \cite[Theorems 1 and 2]{Gerin} obtained
$\EE L_{\le}=d+2\sqrt N+o(\sqrt N)$ for arbitrary $d=d(k)$,
and $\EE L_{<}=2\sqrt N-d+o(\sqrt N)$ for $d\le k$.
He asked, after Proposition 3 on p.~3, for which multiplicities
the fluctuation scale $N^{1/6}$ of the random permutation survives.
Both the direction of the inequality and the ratio $d/k$ matter.
The parameter measuring distance from saturation for strict increase
is $\sqrt k-\sqrt d$.

Write $F_2$ for the distribution function of the largest point
of the Airy point process, and $\xi_2$ for a variable with this law
\cite{TW}. We use the kernel
\[
 K_{\rm Ai}(x,y)=\int_0^\infty\Ai(x+t)\Ai(y+t)\dd t,
\]
with the standard Airy function. In particular
$F_2(t)=\det(I-K_{\rm Ai})_{L^2(t,\infty)}$.
Let $\Phi$ and $\phi$ be the standard normal distribution function
and density. One more random variable is needed. For $\gamma\in\R$
take the determinantal process on $\Z_{\ge0}$ with kernel
\begin{equation}\label{eq:hermite}
 K_\gamma(n,m)=\int_{-\infty}^{\gamma}
    \frac{\He_n(x)\He_m(x)}{\sqrt{n!m!}}\,\phi(x)\dd x ,
 \qquad
 \sum_{j\ge0}\He_j(x)\frac{z^j}{j!}=e^{xz-z^2/2}.
\end{equation}
This means that the inclusion probability of a finite set is
the corresponding principal minor. Let $J_\gamma$ be the first
unoccupied site, counting from zero. In particular
$\PP(J_\gamma=0)=\Phi(-\gamma)$.

\begin{thm}[Equal counts]\label{thm:equal}
Let $k\to\infty$, let $d\ge1$ be any integer depending on $k$, and put
\[
                  B_\pm=N^{1/6}|1\pm\sqrt{d/k}|^{2/3}.
\]
For a uniform word with $d$ copies of each letter,
\begin{equation}\label{eq:weak}
              \frac{L_{\le}-d-2\sqrt N}{B_+}
                         \ \Longrightarrow\ \xi_2 .
\end{equation}
For strict increase the following limits hold.
\begin{align}
 \frac{L_{<}-2\sqrt N+d}{B_-}&\ \Longrightarrow\ \xi_2
             &&\text{if }\sqrt k-\sqrt d\to+\infty,\label{eq:strict}\\
 k-L_{<}&\ \Longrightarrow\ J_\gamma
             &&\text{if }(k-d)/\sqrt d\to\gamma\in\R,\label{eq:critcol}\\
 k-L_{<}&\ \longrightarrow\ 0
             &&\text{if }\sqrt d-\sqrt k\to+\infty.\label{eq:sat}
\end{align}
The last convergence is in probability. All four limits include
convergence of absolute moments of every positive order and of all
integer moments.
\end{thm}

For example, the standard deviation in \eqref{eq:weak} is
asymptotic to $B_+\sqrt{\Var(\xi_2)}$. Thus it has order
$N^{1/6}$ precisely when $d/k$ stays bounded. For strict increase
one needs $d/k$ bounded away from one on the lower side for this
order throughout a sequence. Indeed near one the scale contracts
until it reaches order one, and above the transition there is
eventually no fluctuation on that scale. These statements concern
the size of fluctuations, without any assertion about transverse
path exponents.

\subsection{The first hole, directly}

The probability of reading every letter in strict order can be
checked with the generalized Bernoulli clock of El Maazouz
and Pitman \cite[Proposition 5.2 and Corollary 5.5]{EMP}.
Give the $d$ copies
of each letter independent uniform times on a circle of length one
and read from zero. Starting with letter 1, always take the next
occurrence of the required letter, continuing around the circle
if necessary. The successive waiting times $W_i$ are independent
with $\PP(W_i>t)=(1-t)^d$ for $0\le t\le1$. Indeed each search
begins at a time determined by previously searched letters and
the next set of points is rotation invariant. The greedy rule
finishes within one turn exactly when a strict subsequence of
length $k$ exists. Hence
\[
                 \PP(L_{<}=k)=\PP\bigg(\sumi W_i\le1\bigg).
\]
The mean and variance of $W_i$ are $1/(d+1)$ and
$d/((d+1)^2(d+2))$. The variables $dW_i$ have bounded third
moments. Lyapunov's theorem in \eqref{eq:critcol} gives the
probability $\Phi(-\gamma)$ above. Finding the next possible length
once the greedy rule fails requires optimizing which letters to skip.
The entire distribution in \eqref{eq:critcol} will come from a
projection in the Hermite basis.

In Section~\ref{sec:run} we return to this short argument for a
relative estimate even when reading the whole alphabet is extremely
unlikely. For $k\ge d$ and $P_d$ of Poisson law with mean $d$,
\begin{equation}\label{eq:readall}
 \PP(L_{<}=k)=e^{1-d/k}\PP(P_d\ge k)(1+O(k^{-1/2})).
\end{equation}
The same waiting times give precise moments for reading
$1,2,\ldots$ without skipping a value.

\subsection{Two different comparisons}

Under independent uniform draws one expects about $d$ occurrences
of each letter. Johansson's formula \cite[Theorem 1.7]{JohW}
already has the centre and scale of \eqref{eq:weak} for these
draws. Could the two laws of the whole diagram be close?
An observable of degree two gives a useful warning.

Use ordinary row insertion in the Robinson--Schensted--Knuth
correspondence (RSK), bumping the first entry strictly greater than
the new one. The shape $\lambda$ has weak rows and strict columns
in its insertion tableau. Greene's theorem
\cite{Greene}, see also \cite[\S8.2]{DNV}, identifies the sum of
its first $j$ rows with the maximum total length of $j$ disjoint
weakly increasing subsequences. Its first column $\lambda'_1$
is the longest strictly decreasing subsequence. The shape law is
symmetric in the counts, as seen below. Reversing the alphabet
therefore gives $L_{<}\stackrel{\rm law}=\lambda'_1$ even for unequal
counts. We use this equality only for marginal laws. The joint laws
below use the first row and the first column of the same diagram.

For any list $m=(m_1,\ldots,m_k)$ of nonnegative integers of sum $N$,
write $\nu_m$ for the law of the shape of a uniform word with these
counts, and $\nu$ for the law with $N$ independent uniform letters.
Zero counts matter to the choice of reference $\nu$. Put
\begin{equation}\label{eq:beta}
  d=N/k,\qquad \be_i=(m_i-d)/\sqrt N,\qquad
  H=\sumi\be_i^2,\qquad u=\max_i|\be_i|.
\end{equation}
The mean $d$ need no longer be integral. For the content statistic
\[
       T=\frac2N\sum_{(i,j)\in\la}(j-i)-\frac{N-1}{k}
\]
we will find
\begin{equation}\label{eq:trans}
    \EE_{\nu} T=0,\qquad \EE_{\nu_m} T=H-1+1/k,\qquad
    \Var_{\nu_m}T=2\bigg(1-\sumi\frac{m_i^2}{N^2}\bigg).
\end{equation}
The first term of $T$ is the eigenvalue of the sum of transpositions
multiplied by $2/N$. Its diagonal in the word basis counts equal
pairs with that weight. In particular, fixing equal counts produces
a shift of nearly $-1$, on a scale of order one. For equal counts
we will show that asymptotically this statistic alone captures the
entire change of law. Its asymptotic independence from the edges
will allow \eqref{eq:weak} to survive a change of measure of
nonvanishing size.

\section{Arbitrary multiplicities}\label{sec:classification}

Henceforth $k,N\to\infty$ with no restriction on their relative
growth. In particular, $d$ can tend to zero. We take total variation
to be the supremum over events. For the description of a shape
by polynomials put
\begin{equation}\label{eq:statistics}
 \begin{split}
  p_j(2\cos t)&=2\cos(jt),\qquad
  D_i=\frac{\lambda_i-i-d}{\sqrt N},\\
  Y_j&=\sumi p_j(D_i)-\EE_{\rm P}\sumi p_j(D_i),\qquad j\ge2.
 \end{split}
\end{equation}
Rows are padded by zeros. The centring $\EE_{\rm P}$ uses independent
uniform letters with a Poisson length of mean $N$, keeping $k,d,N$
in $D_i$ fixed. The first polynomial has deterministic sum at fixed
length. The second satisfies $Y_2=T-1/k$ at length $N$, as follows
by summing contents in each row.

\begin{thm}[Distance between shape laws]\label{thm:law}
For any sequence of lists as in \eqref{eq:beta}, let
\[
 b_2=H-1,\qquad b_j=\sumi\be_i^j\quad(j\ge3),\qquad
                      V=\sum_{j\ge2} b_j^2/j .
\]
Then, with $\Phi(+\infty)=1$,
\begin{equation}\label{eq:tv}
             \|\nu_m-\nu\|_{\TV}=2\Phi(\sqrt V/2)-1+o(1).
\end{equation}
If $H=O(1)$, the $Y_j-b_j$ under $\nu_m$, in any fixed finite
list of distinct degrees, converge jointly in distribution and
moments to independent centred normals $G_j$ of variances $j$.
Under $\nu$ the same holds for $Y_j$ without the shifts.
If also $u\le\rho<1$ for a fixed $\rho$, the likelihood $R_m=\dd\nu_m/\dd\nu$
satisfies
\begin{equation}\label{eq:l2}
                         \EE_\nu R_m^2=e^V+o(1).
\end{equation}
More precisely, put
\[
 L_{J,A}=\ind_{\{\max_{2\le j\le J}|Y_j|\le A\}}
            \exp\left(\sum_{j=2}^J\frac{b_jY_j-b_j^2/2}{j}\right).
\]
Then
$\lim_{J\to\infty}\lim_{A\to\infty}\limsup_{k,N\to\infty}
\|R_m-L_{J,A}\|_{L^2(\nu)}=0$,
with the inner limit superior along the given sequence.
\end{thm}

For equal counts $V=1/2$, so the limiting distance is
$2\Phi(1/(2\sqrt2))-1$. A content with $H\to1$ and $u\to0$
instead gives distance tending to zero. Conversely, vanishing
distance forces both limits, by the terms of degrees two and four.
As soon as one $|\be_i|$ approaches one, even from below,
the even degrees together force complete separation.

The same calculation tells us how well two prescribed contents
can be distinguished if the observer is shown only the shape.

\begin{cor}\label{cor:experiment}
Take two lists $m,\wt m$ for the same $k,N$, both satisfying
$H\le K$ and $u\le\rho<1$. Use their respective shifts $b,\wt b$.
Then
\begin{align*}
 \|\nu_m-\nu_{\wt m}\|_{\TV}
   &=2\Phi\left(\tfrac12\sqrt{\sum_{j\ge2}(b_j-\wt b_j)^2/j}\right)-1+o(1),\\
 \EE_{\nu_m}\log R_m&=V/2+o(1).
\end{align*}
In particular for equal counts the relative entropy with respect
to independent sampling tends to $1/4$ in natural units.
\end{cor}

\subsection{The two edges below the threshold}

Write $a=\sqrt k$, $s=\sqrt d$, and use the scales $B_\pm$ of
Theorem~\ref{thm:equal}. Write
$\cA_1>\cA_2>\cdots$ for the points of the Airy process.
The particle sites $x_i=\la_i+k-i$ have complementary sites
$x'_j=k+j-1-\la'_j$, $j\ge1$, in $\Z_{\ge0}$. This is the
usual description of the two directions of steps along the
boundary of a diagram.

\begin{thm}[Both ends of the diagram]\label{thm:two}
Suppose $H=O(1)$ and $u\le\rho<1$. Under $\nu_m$,
\[
               \left(\frac{\la_j-d-2\sqrt N}{B_+}\right)_{j\ge1}
                           \ \Longrightarrow\ (\cA_j)_{j\ge1}.
\]
The following limits hold jointly with this one.
\begin{enumerate}[label=(\roman*)]
\item If $a-s\to+\infty$, then
$\big((\la'_j-2\sqrt N+d)/B_-\big)_{j\ge1}$
converges to a second Airy process.
\item If $(k-d)/s\to\gamma\in\R$, the particle and hole sets
on $\Z_{\ge0}$ converge to the process \eqref{eq:hermite} and
its complement, including the positions of the first particles
and the first holes counted from zero.
\item If $s-a\to+\infty$, then
$\big((d-2\sqrt N-\la_{k-j+1})/B_-\big)_{j\ge1}$
converges to a second Airy process, and $k-\la'_1\to0$ in probability.
\end{enumerate}
The two ends are independent in the limit, and independent of
the limiting normals for the $Y_j-b_j$. The conclusions apply
to any fixed number of ranks and modes, with convergence of joint
moments. They also hold under $\nu$ with zero shifts.
\end{thm}

In particular Theorem~\ref{thm:equal} follows since
$\la_1=L_{\le}$ and $x'_1=k-\la'_1$. The hypotheses above are
convenient for comparing the \emph{whole} diagram in $L^2$.
At the top one can dispense with the restriction on $u$.

\subsection{Letters near and above the transition}

For the upper edge use the two scales
\begin{equation}\label{eq:scales}
 R=a+s,\quad B=B_+=(sR^2/a)^{1/3},\quad
 C=aB/R,\quad B^2 C=sR,\quad BC^2=as=\sqrt N .
\end{equation}
Both $B$ and $C$ tend to infinity. A letter competes with the
rest of the word when $m_i$ is close to $d+\sqrt N$.
The width of the transition in its count is $\sqrt N/C=BC$.
Use the coordinate $w_i^{(N)}=C(\be_i-1)$.

For a finite list $\bw=(w_1,\ldots,w_b)$ of real parameters define
\begin{align}
 V_w(y)&=e^{wy-w^3/3}-\int_0^\infty e^{-wt}\Ai(y+t)\dd t,\label{eq:V}\\
 \calK_{\bw}(x,y)
   &=K_{\rm Ai}(x,y)+\sum_{i=1}^b
       [\ell_i(-\partial_x)\Ai(x)] V_{w_i}(y),\qquad
 \ell_i(z)=\prod_{l\ne i}\frac{z-w_l}{w_i-w_l}.\label{eq:def}
\end{align}
For coincident parameters interpolate $w\mapsto V_w(y)$ with
multiplicities, matching derivatives up to one less than each
multiplicity. Apply the resulting polynomial in $-\partial_x$
to $\Ai(x)$. Let $\cA_{\bw}$ be the decreasing sequence of
points of the determinantal process with this kernel. The empty
list gives the ordinary Airy process. The construction by limits
below also proves existence.

For $\alpha\ge1$ and real $\theta_1,\ldots,\theta_l$, write
$G(\alpha,\theta)$ for an $l\times l$ Hermitian matrix. The
diagonal entries have laws $\cN(\theta_i,\alpha^{-2})$.
The strict upper entries are standard complex Gaussians, with
independent real and imaginary parts of variance $1/2$.
All these entries are independent. Use decreasing order for the
spectrum.

\begin{thm}[The largest rows for bounded dispersion]\label{thm:top}
Assume only $H=O(1)$. Arrange the counts in nonincreasing order.
The following description applies along every subsequence on
which the indicated parameters have limits, allowing further
extraction. There are only $O(1)$ letters with $\be_i\ge1/2$.

Suppose $p$ parameters $w_i^{(N)}$ tend to $+\infty$, the next
$b$ tend to finite limits $\bw$, and all remaining parameters
have maximum tending to $-\infty$. Then
\begin{equation}\label{eq:res}
 \left(\frac{\la_{p+j}-d-2\sqrt N}{B}\right)_{j\ge1}
                       \ \Longrightarrow\ \cA_{\bw}.
\end{equation}
For the first $p$ letters repeat the following rule, starting
at $i=1$. Set
\[
       \be=\be_i\to\alpha,\quad M=m_i,\quad h=1-\be^{-2},
               \qquad S=\sqrt{Mh}.
\]
Take the maximal consecutive group $i,\ldots,i+l-1$ starting
there for which
\begin{equation}\label{eq:theta}
                (m_{i+j-1}-M)h/S\longrightarrow\theta_j\in\R,
                                      \qquad 1\le j\le l .
\end{equation}
If another letter follows the group its corresponding expression
tends to $-\infty$. Then
\begin{equation}\label{eq:detached}
 \left(\frac{\la_{i+j-1}-d-(\be+\be^{-1})\sqrt N}{S}\right)_{1\le j\le l}
                 \ \Longrightarrow\ \operatorname{spec}G(\alpha,\theta).
\end{equation}
Resume the rule at $i+l$ if this is at most $p$.
The limits for all groups and \eqref{eq:res} hold jointly, are
mutually independent and include convergence of joint moments
for any fixed number of rows.
\end{thm}

The group scale satisfies $S\asymp B\sqrt{Ch}$ and $Ch\to\infty$.
In particular this includes $\alpha=1$ approached from above at
any rate outside the critical window. A single isolated letter
with $\be\to\alpha>1$ gives a normal fluctuation of variance
asymptotic to $M(1-\be^{-2})\be^{-2}$. The reduction of the
diagonal variance in \eqref{eq:detached} records the constraint
that the number of occurrences is fixed. We next give the corresponding laws for
the first columns.

\subsection{What can prevent strict increase?}

Near saturation a letter occurring only $t\sqrt d$ times has
a waiting time of order $1/\sqrt d$ when $t>0$ is fixed.
This is also the order of the fluctuation of the sum of all
the ordinary waiting times. To describe the transition for
several such letters put $h_n(x)=(-1)^n\He_n(x)/\sqrt{n!}$
and define
\begin{align}
 D_\gamma(n,m)&=\int_{-\infty}^{\gamma} h_n(x)h_m(x)\phi(x)\dd x ,
                                                      \notag\\
 V(t,m)&=\int_\gamma^\infty h_m(x)e^{-t(x-\gamma)}\phi(x)\dd x ,
                                                      \label{eq:lowv}\\
 D_{\gamma,\boldsymbol t}(n,m)
   &=D_\gamma(n,m)+\sqrt{n!}\,[z^n]e^{-\gamma z-z^2/2}
                (I_{\boldsymbol t}V(\cdot,m))(z).\label{eq:rare}
\end{align}
Here $I_{\boldsymbol t}$ is interpolation at finitely many
nonnegative $t_i$, including derivatives at repetitions as
in \eqref{eq:def}, and zero for the empty list.
Conjugation by signs gives the same minors for $D_\gamma$ as
for $K_\gamma$ of \eqref{eq:hermite}. We use the signs above
to keep the interpolation variable positive.

\begin{thm}[The first columns for bounded dispersion]\label{thm:bottom}
Assume $H=O(1)$. The following limits hold jointly with all the
groups and the remaining rows in Theorem~\ref{thm:top}, and with
the centred modes $Y_j-b_j$ in Theorem~\ref{thm:law}.
All these families are independent of each other in the limit,
with convergence of joint moments for fixed ranks and degrees.
Take subsequences as necessary to have all indicated limits.
\begin{enumerate}[label=(\roman*)]
\item If $a-s\to+\infty$, then
$\big((\la'_j-2\sqrt N+d)/B_-\big)_{j\ge1}$ tends to an Airy process.
\item If $(k-d)/s\to\gamma\in\R$, retain the letters for which
$m_i/s\to t_i<\infty$. The particle set at the nonnegative
integers converges to the process with inclusion kernel
\eqref{eq:rare}, including the first particles and first holes
counted from zero. In particular $\big(k+j-1-\lambda'_j\big)_{j\ge1}$
tends to the ordered holes.
\item If $s-a\to+\infty$, put $q=1-k/d\to q_*$.
Retain the letters with $q m_i\to\eta_i<\infty$, say $r$ letters.
Form a uniform word $W$ on these letters given independent counts
of laws
\[
  \begin{cases}
       \Pois(\eta_i),&q_*=0,\\
       \operatorname{Bin}(m_i^*,q_*),&q_*>0 ,
  \end{cases}
\]
where $m_i^*$ is the eventual value of $m_i$ in the second case.
Then
\begin{equation}\label{eq:terminal}
      (k-\lambda'_j)_{j\ge1}\ \Longrightarrow\
                              (r-\lambda'_j(W))_{j\ge1}.
\end{equation}
With no retained letters all limiting defects are zero.
\end{enumerate}
In (ii) and (iii) only boundedly many letters are retained.
The minimum of the corresponding parameters among the remaining
letters is understood to tend to infinity.
\end{thm}

Indeed, the retained letters have $m_i=o(d)$, since $dq\to\infty$
in (iii). Thus each contributes at least $1-o(1)$ to $H$.
This also justifies the subsequence convention by first singling
out all $|\be_i|\ge1/2$.

For instance, in (ii) with independent mean-one exponentials $E_i$,
\begin{equation}\label{eq:expdelays}
 \PP(L_{<}=k)\ \longrightarrow\
            \EE\Phi\left(-\gamma-\sum_i E_i/t_i\right).
\end{equation}
A zero parameter means an infinite delay. To see this for distinct
positive $t_i$, the survival function of $\sum_i E_i/t_i$ at
$v\ge0$ is $\sum_i\ell_i(0)e^{-t_i v}$ with $\ell_i$ the Lagrange
polynomials for these nodes, by convolution or partial fractions.
Substitution in \eqref{eq:lowv} at $m=0$ identifies the right
side with $1-D_{\gamma,\boldsymbol t}(0,0)$.
Continuity gives the remaining cases.
In (iii) even seeing all the retained letters may be insufficient.
If there are two, each with original count one, the chance of
seeing both in the available fraction tends to $q_*^2$,
whereas the limiting probability of a full strict subsequence
is $q_*^2/2$. More generally in (iii) saturation with probability
tending to one is equivalent to $q\min_i m_i\to\infty$.
Indeed if a retained letter is present in the list, then
$q_*<1$ since $s/a\to\infty$ would force $m_i/d\to1$
uniformly by bounded $H$. Its count in $W$ can be zero.

The additional law of the \emph{last rows} in
Theorem~\ref{thm:two}(iii) still uses its stronger hypotheses.
The first column and the last row encode different questions
once saturation becomes probable.

\section{Comparison with earlier work and plan of proof}
\label{sec:route}

\subsection{Which word is being shuffled?}

For a uniform permutation the limit in \eqref{eq:weak} is the
theorem of Baik, Deift and Johansson \cite[Theorem 1.1]{BDJ}.
In the repeated-letter problem Balogh
\cite[(1) and Theorem 1]{Balogh} gives exact formulae for
enumerating words with equal counts and a bound on strict
increase. Gerin \cite{Gerin} treats the same sampling model as
Theorem~\ref{thm:equal}. See also the question on ordinary
increasing subsequences in \cite[Question 4.3]{CDHSY}.
Gerin's Proposition 3 gives convergence in
probability in two ranges of multiplicities. The changes of scale
in Theorem~\ref{thm:equal} give fluctuation laws and moments
also when $d$ is comparable to $\log k$ or to $k$.

For independent uniform letters, Johansson \cite[Theorem 1.7]{JohW}
proved the upper Tracy--Widom law in the Poisson model and
at fixed length with $(\log N)^{1/6}/k\to0$.
Breton and Houdr\'e \cite[Theorem 4 and Corollary 5]{BreHou}
obtained joint row results by Brownian approximation in the
range $k=o(N^{3/10}(\log N)^{-3/5})$. The two results together
already cover the upper one-point law for independent letters,
since $B_+\sim N^{1/2}k^{-2/3}$ in the second range.
The discrete Hermite process appears in Borodin and Olshanski
\cite[Theorem 4.1]{BOHerm} for the Poissonized Schur--Weyl measure.
Their parameter in $N=k^2+(\sigma+o(1))k^{3/2}$ is
$\sigma=-\gamma$ in \eqref{eq:hermite}, with reflection of the
Gaussian variable. We use their spectral interpretation.
A discrete Hermite limit also occurs in a different Schur
measure, at a corner in skew Howe duality, as shown by Betea,
Nazarov, Nikitin and Scrimshaw \cite[Theorem 1.7]{BNNS}.

Independent letters of unequal probabilities can also produce
groups of rows. See Its, Tracy and Widom \cite[\S1]{ITW} and
Houdr\'e and Xu \cite[Theorem 3.1]{Houx} for fixed alphabets.
For strict increase from general fixed distributions with atoms,
Basdevant, Gerin and Marivain \cite[Theorems 1.2 and 1.6]{BGM}
study growth rates. See also He \cite[Theorems 1 and 2]{HeWords}
for a fixed discrete law and a first-order estimate with
independent Poisson counts on a finite alphabet. Here the counts
are prescribed, the alphabet grows, and we track separated groups
and the rows immediately below them.

The critical kernel belongs to the family associated
with the sample covariance transition of Baik, Ben Arous and
P\'ech\'e \cite[Theorem 1.1]{BBP} and the parameterized Airy
kernel of Borodin and P\'ech\'e \cite[Definition 1]{BP}.
In Section~\ref{sec:critical} we give our sign convention.
The identification of the matrices above the transition uses
the joint law of all GUE minors from \cite[Theorem 1]{BGH}.
Houdr\'e and Kidonakis \cite[Theorem 4.2 and Corollary 4.3]{HK}
also condition on the diagonal in their work on Markov words.

For global fluctuations, the results of Ivanov and Olshanski
\cite[Sections 6--7]{IO} concern Plancherel measure, and
M\'eliot \cite[Theorem 14]{Mel} treats Schur--Weyl measure
when $k$ is on the scale of $\sqrt N$. For comparison by
coupling, see the majorization argument of O'Donnell and Wright
\cite[proof of Theorem 1.11 and Corollary 7.27]{OW}.
Here we seek an asymptotic distance, optimizing over all events
on the shape.

The change of measure in \cite[\S13]{PoulyShapes} compares prescribed margins to
Plancherel in a sparse range. A word of prescribed content is a
table with all column sums one. Its row count vector can have
$\sum_i m_i^2/N=d+H$ arbitrarily large even when $H=0$.
Here we compare to the Schur--Weyl measure itself. Centring a
permutation separately at every position allows us to use the
same observables all the way from $d\to0$ to $d/k\to\infty$.
Section~\ref{sec:run} returns to complete reading, where
the whole-shape comparison alone would give little information
about an exponentially small probability. The application in
Section~\ref{sec:unitary} uses both mixed moment identities of
Gorodetsky \cite[Proposition 4.1]{GMagic}.

\subsection{What has to be controlled beyond a central limit theorem?}

RSK gives a standard recording tableau and a semistandard insertion
tableau. Denote the number of standard tableaux by $f^\lambda$,
the Schur polynomial by $s_\lambda$, and the number of semistandard
tableaux of content $m$ by $K_{\lambda,m}$. Thus
\begin{equation}\label{eq:laws}
 \nu(\lambda)=\frac{f^\lambda s_\lambda(1^k)}{k^N},\qquad
 \nu_m(\lambda)=\frac{\prod_i m_i!}{N!} f^\lambda K_{\lambda,m},
 \qquad R_m(\lambda)=\frac{k^N\prod_i m_i!}{N!}
                       \frac{K_{\lambda,m}}{s_\lambda(1^k)}.
\end{equation}
Symmetry follows from the symmetry of $s_\lambda$. We use the
standard Schur function identities of \cite[Chapter I, Sections
3, 5 and 7]{Mac}, in particular the Frobenius formula, the
expansion on a union of alphabets and Pieri's rule.

Suppose for a moment that the values $b_j$ have limits and we
can show that every fixed list of $Y_j$ has the shifted Gaussian
limit of Theorem~\ref{thm:law}. The normal likelihood through
degree $J$ then has second moment
$\exp(\sum_{2\le j\le J} b_j^2/j)$ in the limit. This gives
a lower bound for the second moment of $R_m$, by testing
against truncated normal likelihoods. A larger answer would
leave room for extra information in the shape on scales missed
by every fixed list. An upper bound matching the lower bound
will exclude such information, even at the edges.

The next six sections are devoted to this upper bound.
We split the likelihood into orthogonal pieces indexed by
a number $h$ of occupied tensor positions. Two formulae for
the squared norms play different roles. A sum of squares
over partitions of $h$ works for fixed $h$ and also controls
the tail when $N=o(k^2)$. For larger $N$, we return to the
generating polynomial of these norms, an average of permanents
over the unitary group. An estimate on a disc of radius greater
than one works for typical matrices. For the others it will
suffice to estimate the polynomial at the single real point one.

Sections~\ref{sec:charlier}--\ref{sec:fixed} connect the resulting
observables to the Charlier ensemble, prove the distance formula
and transfer both edges. The local kernel estimates there come
from a positive Poisson--binomial formula. For the inward tails
we instead construct many orthogonal test vectors. This second
step will be needed for moments and for maxima over random cut
times.

The rest of the proof treats letters which invalidate the second
moment argument. First we insert finitely many critical letters
and separate their local effect from the global modes of the
original diagram. Above the transition, we keep the counts fixed
and optimize paths through the added letters. The gain depends
on where each path leaves the ordinary word. To control several
different exit times we average integral flows. Finally we
recover the edge below the separated rows by inverting only
the exceptional counts, on bounded windows of the ordinary edge.

For the first columns the proof divides according to the time
left after the ordinary letters have been read. Above saturation
we isolate a short word in the remaining time. At the transition
the lower edge requires its own interpolation. The two
interpolations on one diagram can give large entries of the kernel
between the two windows. A commutator identity retains the
cancelling factors in the mixed determinants.

\section{Two formulae for the same orthogonal decomposition}
\label{sec:supports}

Identify a word with a vector of the standard tensor basis of
$\cH=(\C^k)^{\otimes N}$. Give operators the inner product
$\langle A,B\rangle=k^{-N}\Tr(A^*B)$. We use Schur--Weyl
duality in the form
\[
             \cH=\bigoplus_{\la\vdash N,\ \ell(\la)\le k}
                               U_\la\otimes S_\la ,
\]
where the two irreducible factors have characters $s_\la$ on
the unitary group and $\chi^\la$ on permutations. Their dimensions
are $s_\la(1^k)$ and $f^\la$. Thus the operators commuting with
both actions are the scalars on the displayed blocks, and their
norms are exactly those of $L^2(\nu)$.

Let $V_m$ be the diagonal projection onto words of content $m$
divided by its normalized trace $N!/(k^N\prod m_i!)$.
Before this division its action in $U_\la$ is projection onto
the weight space of dimension $K_{\la,m}$. Averaging $V_m$
over conjugation by $U^{\otimes N}$ for Haar $U\in{\rm U}(k)$
therefore gives precisely $R_m$ in \eqref{eq:laws}. In particular,
averages of central scalars under $\nu_m$ are normalized traces
on the space of words of content $m$.

Here is the calculation promised in \eqref{eq:trans}. The sum of
transpositions has eigenvalue $\sum_{(i,j)\in\la}(j-i)$,
an identity also derived in Section~\ref{sec:modes}. On the
content space each diagonal entry is $\sum_i\binom{m_i}{2}$.
The off-diagonal part of each column has a one for each pair of
positions with different letters, all in distinct rows.
Its squared norm is $(N^2-\sum_i m_i^2)/2$. This proves
\eqref{eq:trans} after scaling. On the full tensor space each
transposition has normalized trace $1/k$, and a product of two
different ones has trace $1/k^2$, giving
\begin{equation}\label{eq:trvar}
                 \Var_\nu T=2(1-1/N)(1-1/k^2).
\end{equation}

\subsection{Counting the positions on which an operator is centred}

On $\operatorname{End}(\C^k)$ let $E$ be projection onto scalars,
$E(A)=(\Tr A/k)I$. Decompose each operator position by $E$ and
$I-E$, where $I$ also denotes the identity map. For $0\le h\le N$
let $\Pi_h$ sum over all choices with $I-E$ at exactly $h$
positions. These are orthogonal projections commuting with
unitary conjugation and with permutation of positions. In
particular $\Pi_h R_m$ is still central. Write
\[
                    A_h=\|\Pi_h R_m\|_2^2 .
\]
For a $k\times k$ matrix $P$ let $P[m]$ be the $N\times N$
matrix repeating row $i$ and column $i$ each $m_i$ times.
Set
\[
             P_{ij}=|U_{ij}|^2,\qquad
             P_0=\one\one^t/k,\qquad D=P-P_0,
\]
where $\one$ is the column of ones. In matrix expressions $D$
denotes this matrix, distinct from the scalar arguments $D_i$
of \eqref{eq:statistics}.

\begin{prop}[The permanent polynomial]\label{prop:per}
For every complex $t$,
\begin{equation}\label{eq:per}
    \sum_{h=0}^N t^h A_h=\EE_U M(t),\qquad
         M(t)=\frac{k^N}{N!}\perm\big((P_0+tD)[m]\big).
\end{equation}
\end{prop}

\begin{proof}
The left side is the inner product of $R_m$ with
$(E+t(I-E))^{\otimes N}R_m$. Move the first Haar average
onto the second factor. The resulting relative unitary is
again Haar. Between two diagonal basis projections the resulting
one-position transition has entries $1/k+t(|U_{ij}|^2-1/k)$.
Fix the first word of content $m$. Summing the products of
the transition entries over second words of that content gives
the repeated permanent divided by $\prod m_i!$, because copies
of a column are labelled in the permanent. The remaining factor
is the reciprocal of the content probability. This gives
\eqref{eq:per}.
\end{proof}

\subsection{Turning a coefficient into a sum of squares}

Let $(x)_r=x(x-1)\cdots(x-r+1)$ and $(x)_0=1$.
Use the linear functional $\cL$ on commuting variables $Z_i$
given by
\[
    \cL\prod_i Z_i^{r_i}=\prod_i(m_i)_{r_i},\qquad
    Y_i^\circ=(Z_i-d)/\sqrt N,\qquad
    X_i=Y_i^\circ-\frac1k\sum_l Y_l^\circ.
\]
It is a formal moment functional. For instance the second
cumulant of $Z_i$ is $-m_i$. We use $\mathsf p_j(X)=\sum_i X_i^j$
and $\mathsf p_\mu=\prod_{j\in\mu}\mathsf p_j$ for power sums,
reserving $p_j$ for the polynomials in \eqref{eq:statistics}.

\begin{prop}[Coefficient formula]\label{prop:fock}
For $0\le h\le N$,
\begin{equation}\label{eq:fock}
 A_h=c_h\sum_{\substack{\la\vdash h\\\ell(\la)\le k}}
          w_\la|\cL s_\la(X)|^2,\qquad
 c_h=\frac{N^h}{(N)_h},\qquad
 w_\la=\prod_{(i,j)\in\la}\frac{k}{k+j-i}.
\end{equation}
\end{prop}

\begin{proof}
In the normalized sum over matchings for $M(t)$ mark $h$ edges
and expand the factors $1+ktD_{ij}$. The endpoints on either
side of the ordered marked edges are drawn without replacement,
independently on the two sides. A given sequence of labels, using
label $i$ exactly $r_i$ times, has probability
$\prod_i(m_i)_{r_i}/(N)_h$. With a prime for a second set of
variables and its own functional we obtain
\begin{align}
 [t^h]M(t)
   &=\frac{k^h}{h!(N)_h}\cL\cL'(Z^t D Z')^h
     =c_h\frac{k^h}{h!}\cL\cL'(X^t P X')^h .\label{eq:marks}
\end{align}
Here $D=(I-P_0)P(I-P_0)$ because $P$ is doubly stochastic.

The bilinear form in the last power is
$\Tr(\diag(X)U\diag(X')U^*)$. Take the tensor power $h$
and decompose it as above. On the unitary factor of type $\la$,
averaging the conjugated operator from $\diag(X')$ gives
$s_\la(X')/s_\la(1^k)$ times the identity, by irreducibility.
The trace thus gives
\[
      \EE_U(X^t P X')^h=
          \sum_{\la\vdash h,\ \ell(\la)\le k}
             \frac{f^\la}{s_\la(1^k)}s_\la(X)s_\la(X').
\]
The identity can first be read for diagonal matrices of complex
numbers and then as a polynomial identity. By the hook and
content formulae
$f^\la/s_\la(1^k)=h!/\prod_{(i,j)\in\la}(k+j-i)$.
Substitution proves \eqref{eq:fock}.
\end{proof}

The first few $A_h$ will come from a simple cumulant
calculation. The factor $w_\la$ makes the large degrees less
straightforward. On a column of height $k$ it is $k^k/k!$.
Just replacing it by its fixed-degree limit one would lose
an exponential factor.

\section{What a finite number of degrees sees}\label{sec:cycles}

For a partition $\mu$ with $r_j$ parts $j$, put
$z_\mu=\prod_j j^{r_j}r_j!$. When $r_1=0$ put
$b_\mu=\prod_{j\ge2} b_j^{r_j}$. We use value one for an empty product.

\begin{lem}\label{lem:fixedh}
If $H=O(1)$ and $h$ is fixed, then
\begin{equation}\label{eq:fixedh}
 \cL\mathsf p_\mu(X)= b_\mu+o(1)
            \quad(|\mu|=h,\ r_1=0),\qquad
 A_h=\sum_{\substack{|\mu|=h\\r_1=0}}\frac{b_\mu^2}{z_\mu}+o(1).
\end{equation}
For arbitrary $H$ and fixed $h$ the $A_h$ are bounded by
$C_h(1+H)^{C_h}$ whenever $N\ge h$.
\end{lem}

\begin{proof}
The formal cumulants of each $Y_i^\circ$ are read off from
\[
           \cL e^{zY_i^\circ}
             =e^{-dz/\sqrt N}(1+z/\sqrt N)^{m_i}.
\]
They are $\be_i$ at order one and
$(-1)^{l-1}(l-1)! m_i/N^{l/2}$ at order $l\ge2$.
Mixed cumulants on different labels vanish.
Expand a product of power sums in $Y^\circ$ using set partitions
of the individual factors. Positions within a power have a common
index and any cumulant block forces its positions to have the
same index. After these identifications, indices of distinct
components are summed freely.

A component of one power of degree $j$ with only singletons
gives $\sum\be_i^j$. A single pair alone gives $-1$.
All other components containing a nonsingleton are negligible.
Indeed a block of order at least three has total absolute mass
$O_h(N^{-1/2})$, and two pairs at the same index cost at most
$\max m_i/N=o(1)$. A pair and a singleton cost at most
$\sum (m_i/N)|\be_i|\le(\max m_i/N)^{1/2}\sqrt H=o(1)$.
Here $\max m_i/N\le1/k+\sqrt{H/N}$. A lone pair cannot
connect two distinct powers of degrees at least two without
further factors in its component. These observations give the
first formula for $Y^\circ$ in place of $X$.

Products allowing $\mathsf p_1(Y^\circ)$ are bounded by the
same argument, since a free singleton sums to zero. In replacing
$Y^\circ$ by $X$ inside a power of degree $j\ge2$, every added
term contains at least one factor $1/k$, including
$k(-\mathsf p_1(Y^\circ)/k)^j$. This proves the first formula.
The bounds just used remain polynomial in $1+H$ without assuming
$H$ bounded.

For the second formula apply the Frobenius expansion
$s_\la=\sum_{\mu\vdash h}\chi^\la(\mu)\mathsf p_\mu/z_\mu$
and character orthogonality, using $\mathsf p_1(X)=0$.
For fixed $h$, eventually $k\ge h$, and $w_\la,c_h\to1$
in \eqref{eq:fock}. For the bound at all sizes both weights
are bounded in terms of $h$ alone on the allowed partitions.
\end{proof}

\subsection{An observable for each power sum}

For $|\mu|=h$ with no part one, fix a permutation $\sigma_\mu$ on
$h$ positions of type $\mu$. Project its operator on the tensor
power onto trace-zero matrices in each of these positions. Insert
the result in the $N$ positions in every possible way, using ordered
injections and the identity elsewhere. Divide the sum by $N^{h/2}$
and call the resulting central scalar $C_\mu$. Use $C_j$ for
$C_{(j)}$. Occasionally the word length is $n$ with reference size $N$,
meaning the injections are into $n$ positions, with denominator
still $N^{h/2}$. An empty sum of injections gives zero.
For a single transposition the projection subtracts $I/k$, so
$C_2=T$ at length $N$.

\begin{lem}\label{lem:cycle}
At length $N$ the exact identity
\begin{equation}\label{eq:ec}
                       \EE_{\nu_m} C_\mu=\cL\mathsf p_\mu(X)
\end{equation}
holds. Under $\nu$, the $C_\mu$ for any fixed list of partitions
without ones converge jointly in moments to
\begin{equation}\label{eq:wick}
                 W_\mu(G)=\prod_{j\ge2}
                    j^{r_j/2}\He_{r_j}(G_j/\sqrt j).
\end{equation}
In particular for any fixed $J$, $C_2,\ldots,C_J$ converge in
distribution to the corresponding independent normals.
\end{lem}

\begin{proof}
Move the trace-zero projections onto each tensor in the diagonal
word projection. For label $i$ this gives $e_{ii}-I/k$,
where $e_{ii}$ projects onto the $i$th coordinate. A permutation
traced against a product of matrices takes an ordinary trace of
their product around each cycle. Here the matrices are diagonal.
Introduce a formal factor $Z_i$ for a position of label $i$.
Summing over labels inside a trace gives
$\sum_i Z_i(e_{ii}-I/k)=\sqrt N\diag(X)$.
The functional $\cL$ counts assignments to distinct positions of
the actual word. This proves \eqref{eq:ec}.

For a product of the $C_\mu$ let $l$ be the sum of the weights $h$.
In its normalized trace a position used only once contributes zero.
Each projected permutation has operator norm at most $2^h$,
since partial normalized trace followed by insertion of the
identity is a contraction. For fixed $l$ there are finitely many
patterns of position coincidences. Those with fewer than $l/2$
different positions therefore contribute $o(1)$ in total.

Suppose each position is used twice. Removing the projections now
changes each trace by $O_l(1/k)$. Indeed the first partial
normalized trace over a moved position gives $1/k$ times
the permutation with that position deleted from its cycle,
and all further partial expectations contract. The normalized
trace of a nonidentity permutation is at most $1/k$. Thus it
remains to count patterns whose product of ordinary permutations
is the identity.

We give the pairing argument, as in the uncentred calculation
of \cite[\S13]{PoulyShapes}. Apply the permutations in order,
and follow the label originally at each position. Until its
first use that position is unchanged. At its second use it
must receive its original label. Consider a cycle containing a
second use. The position sending the required label cannot
be new, as a new position still has its own label. Following the
cycle backwards shows that every position in it is used for
the second time. Inductively the open positions thus carry
disjoint cycles from earlier first uses. Each closing cycle
must undo one of them exactly. Within a single permutation
the cycles are disjoint, so no pairing is internal to a factor.
There are $j$ rotational identifications for two paired cycles
of length $j$. Assigning the different positions costs
$(N)_{l/2}/N^{l/2}\to1$. This is exactly the Wick rule for the
products in \eqref{eq:wick}, with internal contractions removed.
For instance it follows by expanding products of
$\exp(tG_j-jt^2/2)$ and taking expectations.
The joint normal law for single cycles is moment determinate.
\end{proof}

\begin{cor}\label{cor:shift}
If $H=O(1)$ then under $\nu_m$ the variables $C_j-b_j$,
for any fixed list of distinct indices $j\ge2$, converge jointly
to the independent normals in distribution and moments.
\end{cor}

\begin{proof}
Under $\nu$, Lemma~\ref{lem:cycle} gives
$\|C_\mu-W_\mu(C)\|_2=o(1)$ by taking the square of the
difference. The difference involves only $\Pi_h$ of bounded
degree, since the product of operators on two sets is supported
on their union. Thus in its expectation against $R_m$ one may
keep just these degrees of $R_m$, of bounded norm by
Lemma~\ref{lem:fixedh}. Cauchy--Schwarz and \eqref{eq:ec}
give $\EE_{\nu_m}W_\mu(C)=b_\mu+o(1)$.
These are the moments of $W_\mu(G+b)$ up to $o(1)$,
and the products of Hermite polynomials span the ordinary
polynomials. The shifts are bounded, which gives the result
also for varying shifts.
\end{proof}

It remains to control degrees tending to infinity. Our target
under $H\le K$ and $u\le\rho<1$ is
\begin{equation}\label{eq:tail}
                \lim_{L\to\infty}\limsup\sum_{h>L} A_h=0.
\end{equation}
It suffices by extraction to treat $N=o(k^2)$ and $N\ge c k^2$
for any fixed $c>0$. Constants may depend on $K,\rho$ and in
the second case on $c$.

\section{High degrees below the quadratic range}\label{sec:sparse}

Assume $H\le K$ and $u\le\rho<1$. In this section we prove
\begin{equation}\label{eq:geom}
                   A_h\le C_1 e^{-c_1 h}\qquad(0\le h\le N)
\end{equation}
for large sizes along any sequence with $N=o(k^2)$.
All constants here may also depend on fixed auxiliary parameters
in the order specified below.

The difficulty in \eqref{eq:fock} is a long column. A letter
with $|\be_i|$ just below one does not provide enough exponential
decay to pay for that column. Separate such letters into a small
alphabet. Their Schur polynomials have a bounded number of rows.
The price for a long column will then fall on the other alphabet,
where the exponential decay can be made arbitrarily strong.

\subsection{A bound with a small and a large alphabet}

It suffices to work along any sequence $h\to\infty$ with $h\le N$.
Choose $\rho<R_0<1$ and a small positive $\eta$. Let $S$ be the
set of labels with $|\be_i|\ge\gamma$ and $T$ its complement.
Here $\gamma>0$ will be small enough in terms of earlier choices,
and $b=|S|\le K/\gamma^2$. Write $X_S,X_T$ for the two parts of
the centred alphabet. For $|\mu|=l\le h$, $\ell(\mu)\le b$ and
$\tau\vdash h-l$, write $r_j$ for the multiplicities in $\tau$.
We claim
\begin{align}
 |\cL(s_\mu(X_S)\mathsf p_\tau(X_T))|
 &\le (1+h)^{C_b} e^{C_2 c_0^2 h} R_0^l D_b^{r_1}
    \prod_{j\ge2}(D_0\,A\,\eta^j)^{r_j},\label{eq:sparse}\\
 &\hspace{25mm} A=1+h/k+\gamma h/\sqrt N .\notag
\end{align}
Here $c_0>0$ can be arbitrarily small depending on $R_0,\rho$.
The constant $C_2$ is absolute, and $D_0$ can depend on
$K,\eta,c_0$ but is independent of $\gamma$.
There is also a version with $R_0^l$ replaced by
$\eta^l\exp(O_b(\sqrt N))$, allowing dependence on $\eta$.

First use $\mathsf p_1(X_T)=-\mathsf p_1(X_S)$.
The monomials of $s_\mu$ have nonnegative coefficients of sum
$s_\mu(1^b)\le(1+h)^{C_b}$ by the Weyl dimension formula.
The parts of size one give at most $b^{r_1}$ choices.
If $S$ is empty only the empty $\mu$ and $r_1=0$ need be considered.

In expanding each $X_i=Y_i^\circ-\mathsf p_1(Y^\circ)/k$,
the common term prevents direct factorization by label. We
remove it by one coefficient extraction. For every polynomial $f$,
\begin{equation}\label{eq:tilt}
 \cL\big(e^{z\mathsf p_1(Y^\circ)} f(Y^\circ)\big)
   =w^N e^{-\sqrt N z}
      \cL f\left(\frac{Y^\circ-(z/k)\one}{w}\right),
                          \qquad w=1+z/\sqrt N .
\end{equation}
Indeed, differentiating the generating function for the $Z_i$
shows that under the tilt $Z_i$ is replaced by $Z_i/w$.
Apply Cauchy's estimate on $|z|=c_0\sqrt h$. The prefactor
in \eqref{eq:tilt} costs at most $e^{C_2 c_0^2 h}$.
For $t$ choices of the common term, the extraction and the powers
of $1/k$ cost at most
\[
       t!(c_0 k\sqrt h)^{-t}\le\sigma^t,\qquad
                      \sigma=\sqrt h/(c_0 k)=o(1).
\]
The prefactor is paid only once. All single-coordinate bounds
below hold uniformly on this circle. For a monomial, after taking
absolute values, sum over the choices of which occurrences use
the common term, paying $\sigma$ per such occurrence.

For $i\in S$ occurring $v$ times, the cost is at most
\[
              \left(\frac{m_i}{|w|\sqrt N}
                      +\frac d{\sqrt N}+\sigma\right)^v\le R_0^v .
\]
Here $d/\sqrt N=\sqrt N/k=o(1)$, and $c_0$ is small enough that
$\rho/(1-c_0)<R_0$. Alternatively the expansion in powers of $Z_i$
stops after $m_i$. With $C_3$ an absolute upper bound for
$m_i/(|w|\sqrt N)$, take $\delta=\eta/2<C_3$ and use
\[
 \sum_{j\le\min(v,m_i)}\binom vj C_3^j(d/\sqrt N+\sigma)^{v-j}
 \le (C_3/\delta)^{m_i}(\delta+d/\sqrt N+\sigma)^v .
\]
This gives the second version since
$\sum_{i\in S}m_i=O_b(\sqrt N)$.

For $i\in T$ put $q_i^2=\be_i^2+\sigma^2$. The cost for $v\ge2$
occurrences is at most
\begin{equation}\label{eq:price}
               \min\big(\eta_0,C_4\sqrt{q_i^2+v m_i/N}\big)^v .
\end{equation}
The first bound follows as for $S$ by choosing $\gamma$ small
after $\eta_0$. For the other bound use the generating function
\[
           e^{-td/\sqrt N}(1+t/(w\sqrt N))^{m_i}
\]
of the tilted coordinate. Its modulus is bounded by
$\exp(C q_i |t|+C m_i|t|^2/N)$ since
$\log|1+y|\le\Re y+|y|^2/2$ and
$|m_i/w-d|/\sqrt N\ll|\be_i|+\sqrt h/k$.
For the $l'$th moment, $l'>0$, use the circle of radius
$l'/(q_i+\sqrt{l'm_i/N})$. This gives
$(C(q_i+\sqrt{l'm_i/N}))^{l'}$. The binomial sum with the
remaining choices of cost $\sigma$ gives \eqref{eq:price}.

Several power sums can use the same index. If $r$ of them, all
of degrees at least two, use label $i$ with total degree $v$,
then $2r\le v$. Retain the second bound of \eqref{eq:price}
on $2r$ factors and the first on the rest. For $1\le l'\le r$,
\[
 q_i^2+v m_i/N\le(v/l')(q_i^2+l'm_i/N),\qquad v^r/r!\le e^v.
\]
Taking $\eta_0\le\eta/e$ gives the bound
\[
              \eta^v\prod_{l'=1}^r C_\eta(q_i^2+l'm_i/N).
\]
Thus we can assign the factors in a fixed order. With $l_i$
previous visits to index $i$, the sum of the next charges
apart from $\eta^j$ is at most
\[
 C_\eta\sum_{i\in T}(q_i^2+(l_i+1)m_i/N)
 \le C_\eta(K+k\sigma^2+1+h/k+\gamma h/\sqrt N)\le D_0 A .
\]
This uses only $\sum l_i\le h$ and the definition of $T$.
Sum over the monomials of $s_\mu$ and $\mathsf p_1^{r_1}$
on the small alphabet, using the coefficient sums above.
All these bounds apply after taking absolute values, with
the single common Cauchy factor $e^{C_2 c_0^2 h}$. This proves
\eqref{eq:sparse}, with $D_0$ independent of the number of large
coordinates.

\subsection{How the column factors are paid}

Use the Hall inner product, with the Schur functions orthonormal
and the power sums orthogonal of squared norm $z_\tau$. For each
$\mu$ as above, let $t=h-|\mu|$ and form the vector
\[
 L_{\mu,t}=\sum_{\tau\vdash t}
          \cL(s_\mu(X_S)\mathsf p_\tau(X_T))\,\mathsf p_\tau/z_\tau .
\]
For any fixed $v>1$ with $\eta v<1$, \eqref{eq:sparse} gives
\begin{equation}\label{eq:hall}
 \|L_{\mu,t}\|\le(1+h)^{C_b}
       \exp(C_2 c_0^2h+C_b'+C_5 A^2)\,R_0^{h-t}v^{-t}.
\end{equation}
Indeed multiply the squared norm by $v^{2t}$ and drop the weight
constraint. The sum over multiplicities then contributes
$\exp(D_b^2 v^2+D_0^2 A^2\sum_{j\ge2}(\eta v)^{2j}/j)$.
The constant $C_5$ is independent of $\gamma$.

By the Schur identity on a union of alphabets and adjunction of
skewing to multiplication, the coefficient of $s_\la$ in
$\sum_\mu s_\mu L_{\mu,h-|\mu|}$ is $\cL s_\la(X)$.
Multiplication by $s_\mu$ in these degrees costs at most
$\exp(O_b(1+\sqrt h))$ in operator norm. In fact Pieri's rule
gives matrices with entries zero or one for multiplication by a
complete symmetric function. Their dimensions are bounded by
$\exp(O(\sqrt h))$, by evaluating Euler's partition series
at $e^{-1/\sqrt h}$ and using
$\sum_{r\ge1}1/(r(e^{r/\sqrt h}-1))\ll\sqrt h$.
Apply Jacobi--Trudi with at most $b$ rows. In each nonzero
product in that determinant the total degree added is $|\mu|$.

In the summand for $\mu$, only $\la\supset\mu$ occur.
On the boxes of $\mu$ the factors in $w_\la$ are at most
$(1-b/k)^{-1}$ for large $k$. In column $j$ of $\la/\mu$
with $q$ boxes, starting below $i_0=\mu'_j\le b$, the product
of the denominators $k+j-i$ is at least $(k-i_0)_q$.
For $\ell(\la)\le k$ its geometric mean is at least
$(k-i_0)/e$, by comparison with the full factorial. Hence
\[
                  \sqrt{w_\la}\le (1-b/k)^{-h/2}e^{t/2}.
\]

Choose $v$ with $e^{1/2}/v<e^{-2}$ and
$\eta<\min(e^{-2},1/v)$. The number of choices of $\mu$ is
at most $(1+h)^b$. In applying the triangle inequality to
\eqref{eq:fock}, \eqref{eq:hall} we have
$(1+h/k)^2=o(h)$ and $\gamma^2 h^2/N\le\gamma^2 h$.
Choose $c_0$, then $\gamma$, then $\eps>0$ small enough
compared to $-\log R_0$, with $C_5$ fixed before $\gamma$.
For $h\le\eps N$ the extra factor $\sqrt{c_h}$ is at most
$(1-\eps)^{-h/2}$, so the total decays geometrically.
For $h>\eps N$, replace $R_0$ by $\eta$ and pay
$\exp(O_b(\sqrt N))=\exp(o(h))$. Now $\sqrt{c_h}\le e^{h/2}$
suffices. This proves \eqref{eq:geom} and hence \eqref{eq:tail}
in this range.

\section{Three bounds for a Haar matrix}\label{sec:haar}

For the rest of the proof of \eqref{eq:tail} suppose
$d\ge c k$, $H\le K$, $u\le\rho<1$. We first record estimates
involving $P,D$ of Proposition~\ref{prop:per}. In this section
and the next two write
\[
    \sigma=\|D\|_{\op},\quad F=\|D\|_{\HS},\quad
    \Sigma=\prod_{j=1}^{k-1}(1-\sigma_j)^{-1},\quad
    W=k\be^t D\be ,
\]
where $\sigma_j$ are the singular values on the orthogonal
complement of the constants, and $\be=(\be_i)$ from \eqref{eq:beta}.
All norms on vectors are Euclidean. For Haar measure we use
\cite[Theorem 15 and (6)]{Meckes},
\begin{equation}\label{eq:lsi}
    \Ent(f^2)\le(12/k)\EE |\nabla f|^2,\qquad
    \Ent(Y)=\EE[Y\log Y]-(\EE Y)\log\EE Y .
\end{equation}
Here the slope is measured in Hilbert--Schmidt distance on
$\mathrm{U}(k)$. In particular an $L$-Lipschitz function has tails
$2\exp(-c_1 k t^2/L^2)$ about its mean, by applying \eqref{eq:lsi}
to $e^{zf/2}$ and integrating the derivative of
$z^{-1}\log\EE e^{zf}$. The same bound with adjusted constants
holds about a median.

\subsection{Norms and nearly invariant sets}

The functions $\sigma,F$ are $2$-Lipschitz. We have
\[
                   \EE F^2=\frac{2k}{k+1}-1,\qquad
                   \EE \sigma^4=O(1/k).
\]
Indeed a row of $P$ is uniform on the simplex, by normalization
of independent complex Gaussians. This gives the first identity.
For the second, bound by $\EE\Tr((DD^t)^2)$, the sum of the second
moments of the entries of $DD^t$. If $p$ is the first row of $P$,
then $\EE(\sum p_i^2)^2=O(k^{-2})$ by the same simplex integral.
For the inner product with a different row, condition on the
first row of $U$. The other row is uniform on the unit sphere
in its orthogonal complement. The inner product before centring
is the quadratic form with matrix $\diag(p)$ on this unit vector.
Its mean is $(1-\sum p_i^2)/(k-1)$ and its variance is at most
$\sum p_i^2/(k(k-1))$, by diagonalizing the compression and
using the simplex integral in dimension $k-1$. After subtracting
$1/k$ its second moment is $O(k^{-3})$. This proves the bound.
In particular for fixed $r>0$,
\begin{equation}\label{eq:op}
           \PP(\sigma>r)\le C_r e^{-c_r k},
           \qquad \EE e^{A F^2}=O_A(1)
\end{equation}
for every fixed $A$ as $k\to\infty$.

We will also need
\begin{equation}\label{eq:singular}
 \EE\Sigma^2\le e^{C_1 k},\qquad
 \PP(\sigma>1-\delta)\le e^{-D_1 k}
\end{equation}
for any fixed $D_1$ and sufficiently small $\delta>0$ depending
on $D_1$, once $k$ is large. To see the second assertion use
the weighted bipartite graph with edge weights $P_{ij}$, of
degree one at every vertex. Its adjacency eigenvalues are the
signed singular values of $P$. If $\sigma>1-\delta$, a nonconstant
eigenvector of sum zero has Rayleigh quotient greater than
$1-\delta$. Choose its sign so the positive part $f$ has
support of size at most $k$. Testing the eigenvalue equation
against $f$ gives
$\sum_{vw}P_{vw}(f(v)-f(w))^2\le\delta\sum_v f(v)^2$,
summing once per edge. Hence
\[
 \sum_{vw}P_{vw}|f(v)^2-f(w)^2|
           \le\sqrt{2\delta}\sum_v f(v)^2 .
\]
Integrate the cuts of the level sets of $f^2$. Some nonempty
set of at most $k$ vertices has boundary weight at most
$\sqrt{2\delta}$ times its size. In its more numerous class
there is a vertex with mass at least $1-2\sqrt{2\delta}$ on a
set of at most $k/2$ opposite vertices. For a given set of $l$
coordinates the mass has beta law of parameters $l,k-l$.
For $1\le l\le k/2$ the probability of mass at least $1-\eps$
is at most $2^k\eps^{k/2}$ by integration. A union bound over
the $2k$ vertices and all subsets suffices.

For the first assertion of \eqref{eq:singular}, the matrix-tree
identity on this graph gives
\[
       \prod_j(1-\sigma_j^2)
          =\EE_{\rm tree}\prod_{ij\ {\rm in\ tree}} k P_{ij}
          \ge\prod_{ij}(kP_{ij})^{(2k-1)/k^2},
\]
where the tree is uniform among spanning trees of the complete
bipartite graph. Indeed the nonconstant Laplacian eigenvalues
are $2$ and $1\pm\sigma_j$. Compare their product with the
case $P=P_0$, and apply Jensen using symmetry of the $2k-1$ edges.
The determinant identity also follows by deleting a row of the
incidence matrix and applying Cauchy--Binet, since its maximal
minors have modulus one exactly on trees and vanish otherwise.
As $\prod(1+\sigma_j)\le2^k$, it suffices to prove
\[
 \EE e^{4L/k}\le e^{C_2 k},\qquad
                L=\sum_{ij}\max(0,-\log(kP_{ij})).
\]

Split $\sqrt k U$ into a bounded number of rectangular blocks
with side lengths at most $k/3$. The density of a $p\times q$
block $X$ is bounded by
$\pi^{-pq}\det(I-XX^*/k)^{k-p-q}$ on $XX^*<k I$, and zero
outside. Indeed, before scaling, condition on the first $j-1$
columns and write $Z$ for the preceding $p$-row block. The next
$p$ coordinates have the law of the first $p$ coordinates of a
uniform unit vector in dimension $k-j+1$, multiplied by
$G^{1/2}$ with $G=I-ZZ^*$. This follows by taking the polar
decomposition of the coordinate map on the remaining subspace.
Their density on $y^*G^{-1}y<1$ is
\[
       \frac{(k-j)!}{\pi^p(k-j-p)!\det G}
                    (1-y^*G^{-1}y)^{k-j-p}.
\]
Use $\det(G-yy^*)=\det G(1-y^*G^{-1}y)$ and multiply over
$j=1,\ldots,q$. Scaling by $\sqrt k$ gives the stated bound.
It is at most $\pi^{-pq}e^{-\Tr(XX^*)/3}$.
A small negative power of $|X_{ij}|^2$ is integrable against
each complex Gaussian. H\"older over the blocks now gives
$\EE e^{c_2 L}\le e^{C_3 k^2}$ for an absolute $c_2>0$.
Taking the power $4/(c_2 k)$ proves the assertion.

\subsection{The linear term with its sharp coefficient}

There is a $p>1$, depending on $K,\rho$, such that
\begin{equation}\label{eq:linear}
                       \EE e^{p |W|}=O(1).
\end{equation}
To see why the coefficient matters, one pair $i,j$ with
$|\be_i\be_j|$ near one contributes a multiple of $k|U_{ij}|^2$,
whose limiting exponential distribution has moment generating
function singular at one.

Separate coordinates with $|\be_i|>\eta$ and let their number
be $b\le K/\eta^2$. On the rectangle of these coordinates
against themselves the absolute contribution is bounded by
a constant depending on $K,\eta$ plus
$\rho^2 k\sum_{i,j\le b}|U_{ij}|^2$, after reordering.
Its exponential moment of order $t$ is bounded whenever
$t\rho^2<1$. Indeed, successively conditioning on columns as
above, the sum on each column is dominated by a beta variable
of parameters $b,k-j+1-b$ for $b>0$. Its moment generating
function at $t\rho^2 k$ is bounded by
$(1-t\rho^2 k/(k-j+1))^{-b}$ for large $k$, by the beta moments.

On each other rectangle write $f=k x^tD y$ with
$\|x\|_\infty\|y\|_\infty\le\eta$ and
$\|x\|,\|y\|\le\sqrt K$. Then $\EE f=0$,
\[
        |\nabla f|\le 2k L_0,\qquad
        L_0^2=\sum_{ij}x_i^2 y_j^2|U_{ij}|^2.
\]
The function $L_0$ is $\eta$-Lipschitz and $\EE L_0^2\le K^2/k$,
so $\EE e^{A k L_0^2}$ is bounded for any fixed $A$ if $\eta$
is chosen small enough. For $\psi(t)=\log\EE e^{tf}$ write
$\EE_t$ for expectation under this tilt. By \eqref{eq:lsi}
and Jensen under the tilt,
\[
 t\psi'(t)-\psi(t)
 \le 12 t^2\EE_t k L_0^2
 \le \frac{12t^2}{A}
          \big(t\psi'(t)-\psi(t)+\log\EE e^{A k L_0^2}\big).
\]
Choose $A$ larger than $24$ times the square of the desired
order. Integrating $(\psi(t)/t)'$ from zero then bounds the
moment generating functions of $f$ and $-f$ at that order.
For \eqref{eq:linear} take $p>1$ and a H\"older exponent
$p_1>1$ with $p p_1\rho^2<1$ for the first rectangle,
and choose $\eta$ after the other exponents have been fixed.

\subsection{Quadratic terms on a set of small operator norm}

For any fixed $A>0$, with $r>0$ sufficiently small,
\begin{equation}\label{eq:quadratic}
  \EE\ind_{\{\sigma\le r\}}\exp\big(Ak(\|D\be\|^2+\|D^t\be\|^2)\big)
                              =O_A(1).
\end{equation}
The simplex integral gives $\EE\|D\be\|^2=H/(k+1)$.
On $\sigma\le r$, every $|U_{ij}|^2\le r+1/k$. Between two
points of this set the function $\|D\be\|$ is therefore
$2\sqrt{K(r+1/k)}$-Lipschitz. Extend it with the same constant by
taking the infimum of its value at each point of the set plus
that constant times the distance. A median of the extension is
$O_K(k^{-1/2})$ by the second moment estimate on the set and
\eqref{eq:op}. Concentration about this median gives the desired
exponential moment for small $r$. Apply the same argument to the
transpose and use Cauchy--Schwarz.

\section{The permanent on a larger disc}\label{sec:dense}

We return to the polynomial $M(t)$ in \eqref{eq:per}.
After repeating the rows and columns the sums of a matrix can
change. The next estimate isolates the change in the leading
singular value to first order.

\begin{lem}\label{lem:complex}
Let $e=\one/\sqrt N$ and $A=ee^*+E$ be a complex $N\times N$
matrix. If $\|E\|_{\op}$ is sufficiently small, then
\begin{equation}\label{eq:complex}
 \frac{N^N}{N!}|\perm A|
 \le C_1\exp\left(N\Re(e^*Ee)
      +C_1 N(\|Ee\|^2+\|E^*e\|^2)+C_1\|E\|_{\HS}^2\right)
\end{equation}
with an absolute constant.
\end{lem}

\begin{proof}
Write $\alpha$ for the top singular value. In the splitting
$\C e\oplus e^\perp$, the first diagonal entry of $A^*A$
is $1+2\Re(e^*Ee)+\|Ee\|^2$, the other diagonal block has
norm at most $\|E\|_{\op}^2$, and the off-diagonal block has
norm $O(\|Ee\|+\|E^*e\|)$. In the Rayleigh quotient bound the
cross term by a quarter of the squared norm of the second
component plus four times the squared norm of that block
times the squared norm of the first component. Taking logs gives
\[
               \log\alpha\le\Re(e^*Ee)
                      +O(\|Ee\|^2+\|E^*e\|^2).
\]
The other singular values are at most $\|E\|_{\op}$ and their
squares sum to at most $\|E\|_{\HS}^2$, by rank-one approximation.

For $A/\alpha=U S V^*$ a singular value decomposition, take a
vector $g$ of independent standard complex Gaussians and set
$X=U\sqrt S g$, $X'=V\sqrt S g$. Expanding the Gaussian moments
gives
\[
          \perm(A/\alpha)=\EE\prod_{i=1}^N X_i\overline{X'_i}.
\]
Indeed the pairings between unconjugated and conjugated factors
use the cross covariance $A/\alpha$. By Cauchy--Schwarz we need
only bound either marginal product of squared moduli. Each vector
has the form $z v+Y$, where $z$ is standard complex Gaussian,
$v$ is a unit vector and $Y$ is independent circular Gaussian with
covariance $Q$ annihilating $v$. Its other eigenvalues are the
remaining singular values divided by $\alpha$.

We use the upper bound of \cite[Lemma 3.2]{PoulyPerm}.
For deterministic $h$ with $Qh=0$, $\|Q\|_{\op}$ sufficiently
small and $Y$ as above it gives
\[
 \EE\prod_i|h_i+Y_i|^2
 \le\exp\left(\|h\|^2-N-c_2\sum_i(|h_i|-1)^2+
                   \tfrac12\Tr(Q^2)+C_2\Tr(Q^3)\right).
\]
Here $h=zv$, so the sum in the exponent is at least
$(|z|-\sqrt N)^2$. The two traces are $O(\|E\|_{\HS}^2)$
since $\alpha$ is close to one. The density of $z$ cancels
the term $|z|^2$, and the remaining radial integral is
$O(\sqrt N)$, by integrating $2r e^{-c_2(r-\sqrt N)^2}$.
Stirling's formula and the bound on $\alpha^N$ now give
\eqref{eq:complex}.
\end{proof}

To apply this estimate take
\[
         q_i=m_i/d=1+\sqrt{k/d}\,\be_i,\qquad
                   E=tD[m]/d .
\]
Thus $M(t)=N^N\perm(ee^*+E)/N!$. The $q_i$ are bounded since
$d\ge ck$. On the active labels the repetition map divided
by $\sqrt d$ has orthogonal columns of lengths $\sqrt{q_i}$,
with zero columns for absent labels. Hence
$\|E\|_{\op}\ll |t|\sigma$ and $\|E\|_{\HS}\ll|t|F$.
The two more precise identities are
\begin{equation}\label{eq:repeated}
        N e^*Ee=tW,\qquad
        N\|Ee\|^2=|t|^2 k\sumi q_i|(D\be)_i|^2 .
\end{equation}
Indeed $D$ annihilates the constants on both sides and
$m=d\one+\sqrt N\be$. There is an identical estimate with
$D^t$ for $E^*e$.

It follows that for some $R_1>1$ and some fixed $r>0$,
\begin{equation}\label{eq:disk}
          \EE\ind_{\{\sigma\le r\}}\sup_{|t|\le R_1}|M(t)|=O(1).
\end{equation}
Choose $1<R_1<p$ with $p$ from \eqref{eq:linear}. In H\"older's
inequality choose the exponent for $\exp(R_1|W|)$ less than
$p/R_1$, then fix the other exponents, and then choose $r$
small enough for \eqref{eq:quadratic} and Lemma~\ref{lem:complex}.
The $F^2$ term is covered by \eqref{eq:op}. It was important
that the coefficient of the linear term in \eqref{eq:complex}
be exactly one.

\section{Exceptional matrices at one real point}\label{sec:exceptional}

For $\sigma>r$ the argument on a larger disc is unavailable.
We show instead that
\begin{equation}\label{eq:ex}
                       \EE\ind_{\{\sigma>r\}} M(1)=o(1).
\end{equation}
The permanent is nonnegative at this point. The first estimate,
for any doubly stochastic $P$ with $\sigma<1$, is
\begin{equation}\label{eq:cost}
                     M(1)\le\Sigma\prod_i q_i^{m_i}\le e^{kH}\Sigma ,
\end{equation}
with $0^0=1$. Indeed use the complex Gaussian pairing of
Lemma~\ref{lem:complex} on the $k\times k$ matrix $P$, with
each component repeated $m_i$ times. For either marginal vector
$X$ use the weighted arithmetic--geometric mean inequality
\[
     \prod_i |X_i|^{2m_i}
       \le \bigg(\sum_i |X_i|^2\bigg)^N\prod_i(m_i/N)^{m_i}.
\]
The norm squared is a sum of independent exponentials with
means $1,\sigma_1,\ldots,\sigma_{k-1}$, allowing zero terms.
Its $N$th moment divided by $N!$ is at most $\Sigma$ by the
geometric series for the moment generating function. Finally
$\sum m_i\log q_i\le\sum m_i(q_i-1)=kH$.

Take $\delta$ sufficiently small and $L_0$ sufficiently large,
both fixed. By \eqref{eq:singular}, \eqref{eq:cost},
Cauchy--Schwarz and concentration of $F$, the contribution of
$\sigma>1-\delta$ or $F>L_0$ to \eqref{eq:ex} is negligible.
In the remaining range
\begin{equation}\label{eq:middle}
                    r<\sigma\le1-\delta,\qquad F\le L_0
\end{equation}
the available exponential rate in \eqref{eq:op} might be much
smaller than $K$. We will recover the linear term and prove
\begin{equation}\label{eq:medium}
                           M(1)\le e^{W+o(k)}
\end{equation}
uniformly there. It suffices by \eqref{eq:linear} and H\"older.

\subsection{Changing the row probabilities}

Assume $M(1)>0$. Put $z=Pq$ and for each active row define
$p_{ij}=P_{ij}q_j/z_i$. Positivity of the permanent ensures
$z_i>0$ on these rows. Write $L_m$ for the probability of total
counts $m$ in independent draws with $m_i$ draws from each
row $p_i$. Write $B_m$ for the corresponding probability with
all $N$ draws from $q/k$. Multiplying along a given word
of output counts $m$ shows that
\[
       M(1)=\Big(\prod_{i:m_i>0} z_i^{m_i}\Big)L_m/B_m,\qquad
       \sum_{i:m_i>0}m_i\log z_i\le\sum_i m_i(z_i-1)=W .
\]
We need just the leading exponential order of this local probability
ratio, but the estimate has to work for arbitrarily large $d$.

We have $\|q-\one\|^2=kH/d=O(1)$. By Stirling,
\begin{equation}\label{eq:baseline}
              B_m=N!\prod_i\frac{(m_i/N)^{m_i}}{m_i!}
                  =(2\pi d)^{-(k-1)/2}\exp(o(k)).
\end{equation}
For $d/k$ bounded, at most a bounded number of $q_i$ are below
$1/2$. They cost $O(\log k)$ in the logarithm, using $0!=1$.
For the rest, $\sum|\log q_i|\ll\sqrt k$ and the Stirling
errors are $O(k/d)$. For $d/k\to\infty$ all $q_i$ are eventually
in $[1/2,3/2]$. The factor $\sqrt N/d^{k/2}$ is exactly
$\sqrt k\,d^{-(k-1)/2}$, so there is no loss of order $\log d$.
These two cases suffice by subsequences.

\subsection{A Fourier majorant retaining the leading constant}

Drop the rows with $z_i<1/2$ in the upper bound on the modulus
of the characteristic function. Define $p_i$ also on any
remaining inactive rows and set
\[
         T_0=\sum_{i:z_i\ge1/2}q_i(\diag(p_i)-p_i p_i^t),
\]
using columns for probability vectors. Then $T_0\ge0$,
$T_0\one=0$ and $\|T_0-I\|_{\HS}=O(1)$.
Indeed $\|z-\one\|\le\|q-\one\|$ and
$v_i=q_i/z_i$ on the retained rows, zero elsewhere, gives
$\|v-\one\|=O(1)$. The diagonal term has vector
$\diag(q)P^t v$, at bounded distance from $\one$ since
$\max q_i=O(1)$. The subtracted positive matrix has trace
$O(\sum P_{ij}^2)=O(1)$ by \eqref{eq:middle}.

Fix the last phase to be zero, removing the common rotation.
Put $x_j=e^{\ii\theta_j}-1$ for $j<k$ and let $T'$ be the
corresponding principal minor. The identity
$|\sum p_j e^{\ii\theta_j}|^2=1-\Var_p(e^{\ii\theta_j})$
gives
\begin{equation}\label{eq:fourier}
          L_m\le\int e^{-d x^*T'x/2}
                           \prod_{j<k}\frac{\dd\theta_j}{2\pi}.
\end{equation}
Here and below each angular integral is over a full period.
Up to a bounded factor we can replace $T'$ in this upper
bound by a matrix $0<A\le I$ with $\log\det A\ge-o(k)$.
If $d/k$ stays bounded, add $(kd)^{-1}I$ at cost at most $e^2$
since $\|x\|^2\le4k$, then cap the eigenvalues at one.
Only a bounded number are initially below $1/2$, so the
negative logarithm of the determinant is
$O(\log(kd)+\sqrt k)$ by the Hilbert--Schmidt bound.
If $d/k\to\infty$, all rows are retained and $p_{ij}\ge P_{ij}/3$.
Comparing variances by minimizing over constants gives
\[
                   T_0\ge c_1(I-P^tP)\ge c_\delta(I-P_0).
\]
Thus $T'\ge c_\delta I/k$ and we can cap the eigenvalues without
adding anything.

Take a complex vector $G$ with independent real and imaginary
parts, each centred Gaussian with covariance $d^{-1}(A^{-1}-I)$.
Gaussian integration gives
\[
        e^{-d x^*Ax/2}=(\det A)^{-1}\EE e^{-d\|x-G\|^2/2}.
\]
For any $w\in\C$,
\[
       \int e^{-d|e^{\ii\theta}-w|^2/2}\frac{\dd\theta}{2\pi}
                  \le(2\pi d)^{-1/2}(1+O(d^{-1})).
\]
For $|w|<1/2$ this is immediate. Otherwise factor out
$\exp(-d(1-|w|)^2/2)$ and integrate
$\exp(-d|w|(1-\cos\theta))$ after a rotation.
Taylor expansion at zero gives $(2\pi d|w|)^{-1/2}(1+O(d^{-1}))$
uniformly, since $1-\cos\theta\gg\theta^2$ on $[-\pi,\pi]$ and
the integrated fourth-order error is $O((d|w|)^{-3/2})$.
The supremum of $|w|^{-1/2}\exp(-d(1-|w|)^2/2)$ over
$|w|\ge1/2$ is at most $1+O(d^{-1})$.
Apply this estimate conditionally with $w=1+G_j$ at each coordinate.
Equations \eqref{eq:fourier} and \eqref{eq:baseline} give
$L_m/B_m\le e^{o(k)}$, proving \eqref{eq:medium} and
\eqref{eq:ex}.

\subsection{Completing the tail estimate}

For any fixed $h$, uniformly over all $U$,
$|[t^h]M(t)|=O_h(k^h)$ by \eqref{eq:complex} on $|t|=1/k$,
since $|W|\le kK$, $\sigma\le1$ and $F^2\le k$.
Its integral over $\sigma>r$ therefore tends to zero.
For $\sigma\le r$ the integral of the sum of absolute coefficients
of degrees above $L$ is $O(R_1^{-L})$ by \eqref{eq:disk}.
For $\sigma>r$ subtract only the first $L+1$ coefficients
from $M(1)$, at $L$ fixed, and apply \eqref{eq:ex}.
The averaged coefficients $A_h$ are nonnegative by construction.
This proves \eqref{eq:tail} in the remaining range.
In particular \eqref{eq:fixedh} gives
\[
           \EE_\nu R_m^2=\sum_h A_h
                   =\exp\left(\sum_{j\ge2}b_j^2/j\right)+o(1),
\]
since $|b_j|\le K\rho^{j-2}$ for $j\ge3$ allows uniform
summation of the limiting coefficient formula. This establishes
\eqref{eq:l2} without any assumptions on the existence of
individual limits for the $b_j$.

\section{The Charlier ensemble and its two bases}\label{sec:charlier}

Give the independent uniform word a Poisson length $n$ of
mean $N$, so each letter occurs a Poisson number of times
of mean $d$, independently. Use the particle sites
$x_i=\la_i+k-i$. The dimension formulae in \eqref{eq:laws}
give density proportional to
\begin{equation}\label{eq:charlier}
             \prod_{i<j}(x_i-x_j)^2\prod_i\frac{d^{x_i}}{x_i!}
\end{equation}
on decreasing $k$-tuples of nonnegative integers. This is the
Charlier ensemble of \cite[\S4]{JohW}. We recall two operator
descriptions to keep track of the scales in both directions.

Use the Hilbert space of entire functions with orthonormal basis
$z^n/\sqrt{n!}$ for $n\ge0$. Equivalently the squared norm is
the integral of the squared modulus against
$\pi^{-1}e^{-|z|^2}\dd\Re z\dd\Im z$. The shift
\[
       f(z)\longmapsto e^{-s^2/2+sz} f(z-s)
\]
is unitary by translation. Denote the shifted basis by
\begin{equation}\label{eq:phi}
   \varphi_j(z)=e^{-s^2/2+sz}\frac{(z-s)^j}{\sqrt{j!}}
        =\sum_{n\ge0}\varphi_j(n)\frac{z^n}{\sqrt{n!}} .
\end{equation}
We distinguish the function from its coefficient at an integer
by using $z$ for the function variable. The coefficients are real,
and $\varphi_j(n)$ is $\sqrt{d^n/n!}$ times a polynomial of
degree $j$ in $n$. Thus the square of the determinant of the
first $k$ columns on the selected sites is proportional to
\eqref{eq:charlier}. Write $P_k$ for the orthogonal projection
onto those columns. With $U_k$ the isometry whose columns they
are, Cauchy--Binet gives
\begin{equation}\label{eq:cauchy}
             \EE_{\rm P}\prod_i v(x_i)
                   =\det(U_k^* v U_k)
\end{equation}
for bounded multiplication operators $v$, also coefficient by
coefficient for formal power series with polynomial coefficients
in the site. In the latter case every needed sum is absolutely
convergent. Taking $v=1$ plus a function on finitely many sites
shows that the inclusion kernel is $P_k$. Complementation gives
$I-P_k$ for the holes.

In the column basis $(\varphi_j)$, multiplication by the site $n$
has diagonal $j+d$ and adjacent entries $s\sqrt{j+1}$ between
$j$ and $j+1$. Conversely, on the sites, the columns are an
eigenbasis with eigenvalues $j$ for the operator
\begin{equation}\label{eq:J}
       (\cJ f)(n)=(n+d)f(n)-s\sqrt n f(n-1)
                                      -s\sqrt{n+1}f(n+1).
\end{equation}
Both formulae follow by conjugating $z\partial_z$ by the shift
and its inverse. We take the self-adjoint operators given by
these unitary equivalences. In particular $P_k=\ind_{\{\cJ<k\}}$.

Write $D(n)=(n-k-d)/\sqrt N$, so $D(x_i)=D_i$.
In the column basis at any fixed offset from $k$,
the diagonal of $D$ tends to zero and the off-diagonals to one.
For every fixed $l\in\Z$, the probability measure
\begin{equation}\label{eq:arcsine}
                    \sum_n \varphi_{k+l}(n)^2\,\delta_{D(n)}
\end{equation}
therefore tends to the arcsine law on $[-2,2]$.
Indeed each moment is a finite sum over paths near $k$ and
converges to the constant coefficient of the corresponding
power of $z+z^{-1}$. These are the moments of $2\cos t$ for
uniform $t$ on $[0,2\pi]$.
For the same reason $p_j(D)$ tends locally near $k$ to the
matrix with ones on the two diagonals at offsets $\pm j$
and zero elsewhere, since $p_j(z+z^{-1})=z^j+z^{-j}$.

\section{From cycles to statistics of the rows}\label{sec:modes}

We first work under the Poisson reference law at fixed $k,N$,
with the random number of positions denoted by $n$. Let $C_j(n)$
use denominator $N^{j/2}$ at this length. The claim is
\begin{equation}\label{eq:replace}
           \EE_{\rm P}|Y_j-C_j(n)|^2=o(1),\qquad
           \EE_\nu|Y_j-C_j(N)|^2=o(1)\qquad(j\ge2).
\end{equation}
Support orthogonality avoids taking a limit in a change of
polynomial basis whose coefficients depend on $d$.

\subsection{The highest projection}

In the group algebra on $n$ letters put $J_l=\sum_{i<l}(i\,l)$.
These Jucys--Murphy elements commute, since $J_l$ commutes with
the permutations of earlier letters. The identity
\[
              \prod_{l=1}^n(z+J_l)=\sum_{\pi\in S_n}z^{\#\text{cycles of }\pi}\pi
\]
follows by inserting one letter at a time. On the irreducible
of type $\la$, the right side is central with scalar
$n!s_\la(1^z)/f^\la$ by Frobenius, initially for large integer
$z$. By the hook and content formulae this is
$\prod_{(i,j)\in\la}(z+j-i)$, hence the equality is polynomial.
Symmetric polynomials in the $J_l$ act by evaluation at the
contents. In particular their sum is the sum of transpositions
used in \eqref{eq:trans}.

Telescope the contribution of each row to \eqref{eq:statistics}
over its boxes, as in \cite[\S13]{PoulyShapes}. Up to a
deterministic additive constant we get the scalar of
\[
          \sum_{l=1}^n\left[
             p_j\left(\frac{J_l-d}{\sqrt N}\right)
             -p_j\left(\frac{J_l-1-d}{\sqrt N}\right)\right].
\]
The top power contributes $j N^{-j/2}\sum_l J_l^{j-1}$.
The terms supported on $j$ distinct positions use $j-1$ distinct
indices below $l$ and give each $j$-cycle once, with $l$ its
largest label. Each cycle occurs $j$ times in the sum over
ordered injections. Every other term uses fewer than $j$ positions.
Consequently $Y_j$ has degree at most $j$ in the decomposition
by $\Pi_h$, and
\begin{equation}\label{eq:top}
                             \Pi_jY_j=C_j(n)
\end{equation}
at every length, using zero projection when $n<j$.

\subsection{The norm of the remainder}

From \eqref{eq:cauchy}, for $W=p_j(D)$,
\[
     \EE_{\rm P}Y_j^2
       =\Tr(P_k W(I-P_k)W P_k)
       =\sum_{l<k,\ r\ge k}|\langle\varphi_l,W\varphi_r\rangle|^2
       \longrightarrow j .
\]
Only paths crossing $k$ appear. For the limiting pair of
diagonals there are exactly $j$ such entries. On the other hand
the two cycles in $\EE(C_j(n)^2\mid n)$ must have the same support,
by centring. On that support the inverse cycle counts give
$j+O_j(1/k)$ as in Lemma~\ref{lem:cycle}, whence
\begin{equation}\label{eq:cyclevar}
     \EE(C_j(n)^2\mid n)=a_{k,j}(n)_j/N^j,\qquad a_{k,j}\to j .
\end{equation}
Since $\EE_{\rm P}(n)_j=N^j$, orthogonality in \eqref{eq:top}
gives the first assertion of \eqref{eq:replace}.

For clarity, the conditional squared error $Q(n)$ is a polynomial
of bounded degree in $n$, even when its coefficients depend on
$N,k$. Expand the transposition sums and the two sums of injections.
There are finitely many equality and order patterns on the indices,
each realized $\binom n r$ times if $r$ distinct ordered indices
are needed. For a fixed pattern the normalized trace depends only
on $k$ and the operators on those positions. This argument includes
the scalar terms and partial traces. Express $Q$ as a polynomial
in $(n-N)/\sqrt N$. If $Q(N)$ did not tend to zero, along a
subsequence divide the coefficients by their largest absolute
value, bounded below there. A further subsequence gives a nonzero
limit polynomial. It is nonnegative on $\R$ because the rescaled
nonnegative integer lattice becomes dense on each compact and
$Q(n)\ge0$ there. Its integral against a standard normal must
be zero by the first assertion of \eqref{eq:replace} and convergence
of Poisson moments. This is impossible. This proves \eqref{eq:replace}.

\subsection{Higher moments and changes of measure}

For later use both errors in \eqref{eq:replace} tend to zero in
every fixed positive moment. To see this, all fixed moments of
$C_j(n)$ under the Poisson reference are bounded by the support
count in Lemma~\ref{lem:cycle}, since $\EE(n)_r=N^r$. For $Y_j$
take coefficients in
$\log\det(I+U_k^*(e^{tW}-1)U_k)$, as formal series. In every
degree $r\ge2$, paths of matrix entries of $W$ staying below
the cut cancel. Indeed the intermediate projections can be
removed on those paths, and the coefficient is then that of
$\log e^{tW}=tW$. All remaining paths start within $jr$ of
$k$ and have bounded entries. This is the finite-band cumulant
argument underlying \cite[Corollary 2.2]{BD}. Thus the centred
moments are bounded. Interpolation gives convergence of all
moments of the error under the Poisson law, and the polynomial
argument just given works for every even power at fixed length.

Under $\nu_m$ with $H=O(1)$, apply Cauchy--Schwarz to a fixed
even power of the error against $R_m$, retaining only degrees up
to that power times $j$. Lemma~\ref{lem:fixedh} controls them
regardless of $u$. Together with Corollary~\ref{cor:shift} this
proves the normal limit of Theorem~\ref{thm:law} including joint
moments.

\section{From the modes to total variation}\label{sec:likelihood}

We complete the proof of Theorem~\ref{thm:law}. First assume
$H\le K$, $u\le\rho<1$ and pass to a subsequence along which
the $b_j$ converge to $b_j^*$. Write $V_J^*=\sum_{j=2}^J(b_j^*)^2/j$,
and $V^*=\lim_J V_J^*$. Then $V\to V^*$ by geometric summability.
For fixed $J,A$, expand the square
\[
        \EE_\nu(R_m-L_{J,A})^2
             =\EE_\nu R_m^2-2\EE_{\nu_m}L_{J,A}+\EE_\nu L_{J,A}^2.
\]
The first term tends to $e^{V^*}$. The remaining expectations
have the corresponding normal limits, since the cutoff boundary
is null and the integrands are bounded. In that experiment the
uncut exponential is exactly the ratio of the shifted density
to the original one. Thus both expectations tend, as $A\to\infty$
after the size limit, to $e^{V_J^*}$. Their truncation errors
tend to zero uniformly for the possible limiting vectors at
fixed $J$, by the normal tails and boundedness of the shifts.
The difference $e^{V^*}-e^{V_J^*}$ tends to zero uniformly
by $|b_j|\le K\rho^{j-2}$ for $j\ge3$. This proves the stated
order of limits for the likelihood approximation, also before
passing to a subsequence.

It follows that $\tfrac12\EE_\nu|R_m-1|$ has the same limit
as the distances between the finite normal experiments as
$J\to\infty$. Their log likelihood is normal of variance $V_J^*$
and mean $-V_J^*/2$ or $V_J^*/2$ under the two laws. Testing
on the positive half-line gives $2\Phi(\sqrt{V_J^*}/2)-1$,
also valid at zero. This proves \eqref{eq:tv} in the first case.

For arbitrary sequences we can extract subsequences where
$H\to\infty$ or $H$ stays bounded. If $H\to\infty$, the test
at the midpoint of the means of $T$ separates the laws by
\eqref{eq:trans} and \eqref{eq:trvar}, while $V\to\infty$.
For bounded $H$ the remaining case after extraction is
$u\to u_*\ge1$. Take convergent $b_j$ again. Then
$b_{2j}^*\ge1$ for $j\ge2$ and $V_J^*\to\infty$. Each fixed
normal half-space test gives a lower bound using just the weak
limits of the modes. Taking $J\to\infty$ gives complete separation,
and $\liminf V\ge V_J^*$ for every $J$. This finishes the proof.

For Corollary~\ref{cor:experiment} approximate both likelihoods
under the same reference by Theorem~\ref{thm:law} and use
$\tfrac12\EE_\nu|R_m-R_{\wt m}|$. At finite degree, after
removing the cutoffs in the normal limit, this is the distance
between two normal vectors with the same covariance. Translating
one mean to zero gives the formula, using the same geometric
tail bound for the shifts. For relative entropy, the likelihood
under $\nu$ tends in distribution along the subsequence to
$\exp(Z-V^*/2)$ with $Z\sim\cN(0,V^*)$, by the very same
approximation. Since $x\log x$ with $0\log 0=0$ is continuous
on $[0,\infty)$ and $o(x^2)$ at infinity, \eqref{eq:l2} gives
uniform integrability. Its expectation at the limit is $V^*/2$.

We record the resulting transfer principle. Suppose
a statistic, possibly of data in addition to a shape, converges
under the independent model jointly with each list of $Y_j$
to a limit independent of the normal modes. Suppose also that
the change of law of the data has density $R_m$ of this shape.
For $H\le K$, $u\le\rho<1$ the statistic has the same limiting
law after this change, jointly independent of the shifted normal
modes. Indeed for bounded continuous tests replace $R_m$ by
$L_{J,A}$, take subsequences of shifts as above and use the normal
change of measure. The $L^2$ bound \eqref{eq:l2} transfers uniform
moment bounds using twice the order in the independent model.
If the full data include the word, the stated density condition
need not hold. We will verify it on the smaller data used in
each application.

\section{A positive transform at a moving edge}\label{sec:airy}

We next prove the edge laws for the independent Poisson word.
Instead of estimating oscillatory Charlier polynomials at the
bottom, we transform the full spectral measure in the column
index $j$. Its transform is a probability of coincidence of two
independent lattice variables, after an explicit normalization.

\subsection{Three choices of orientation}

Use the following parameters, temporarily allowing $R,B,C$ to
refer to either end. The inward direction corresponds to decreasing
$x$ in all three cases.
\[
\begin{array}{lcccc}
 \toprule
 \text{points observed}&\text{condition}&R&\tau&\xi\\
 \midrule
 \text{highest particles}&\text{all sizes}&a+s&1&1\\
 \text{lowest holes}&a-s\to+\infty&a-s&-1&-1\\
 \text{lowest particles}&s-a\to+\infty&s-a&1&-1\\
 \bottomrule
\end{array}
\]
Thus $|R-\tau s|=a$ and $\xi=\tau\operatorname{sgn}(R-\tau s)$.
Put
\begin{equation}\label{eq:bothscale}
  B^3=sR^2/a,\quad C=aB/R,\quad C^3=sa^2/R,\quad
  x=\xi(n-R^2)/B,\quad v=\tau(j-k)/C .
\end{equation}
Here $n$ denotes a site. Again $BC^2=as$, $B^2C=sR$,
and $B$ is the corresponding $B_\pm$ of Theorem~\ref{thm:equal}.
We have $B,C\to\infty$, $B/R=C/a\to0$, $s/(CR)\to0$
and $C/k\to0$. For example
$(B/R)^3=s/(aR)$ and $(s/(CR))^3=s^2/(a^2R^2)$.
If $s/a$ stays away from one the assertions follow from
$as=\sqrt N\to\infty$ and $a\to\infty$. When $s/a\to1$
use $R\to\infty$ also. We will repeatedly use
$B(1-\tau s/R)/C=(R-\tau s)/a$.

For particles let $K=P_k$ and for holes $K=I-P_k$.
These correspond to $v<0$ and $v\le0$, respectively.
Conjugate by the signs $\tau^n$ without changing the process.
For $m$ another site write $y=\xi(m-R^2)/B$. We claim
\begin{equation}\label{eq:airyconv}
         B\tau^{m-n}K(n,m)=K_{\rm Ai}(x,y)+o(1)
\end{equation}
uniformly for $x,y$ in compact sets.

\subsection{Computing the transform}

For $u>0$ fixed set $t=u/C$, $q=e^{-\tau t}$ and
$\Delta=1-q$. Conjugating the substitution $z\mapsto qz$ by
the shift in \eqref{eq:phi} gives
\begin{equation}\label{eq:q}
 \sum_{j\ge0}q^j\varphi_j(n)\varphi_j(m)
    =e^{-d(1-q)}\sqrt{n!/m!}\,[z^n]e^{s(1-q)z}(qz+s(1-q))^m .
\end{equation}
This series converges also for $q>1$ at fixed sites, as is
seen directly by expanding \eqref{eq:phi} at those sites.
For $n>0$ put
\[
 r=\sqrt n,\qquad p=\tau s/r,\qquad L=q+p\Delta,\qquad
 \alpha=sr|\Delta|,\qquad E=n\{p(1-p)\Delta+\log L\}.
\]
Extract the coefficient at radius $r$ using $z=\tau r z'$.
The exponential at $z'=1$ has exponent $\alpha$.
Each linear factor, after division by $\tau r L$, is
$(qz'+p\Delta)/L$ with nonnegative coefficients of sum one.
Thus, with independent $Z\sim\Pois(\alpha)$ and
$W\sim\operatorname{Bin}(m,p\Delta/L)$, we have exactly
\begin{align}
 \tau^{m-n}\sum_{j\ge0}e^{-uv}\varphi_j(n)\varphi_j(m)
     =e^{\tau tk+E}\sqrt{n!/m!}\,
            r^{m-n} L^{m-n}\,\PP(Z-W=n-m).
    \label{eq:positive}
\end{align}
In particular no cancellation has to be estimated in this formula.

\subsection{The cubic term and the lattice probability}

Let $x,y$ stay bounded. Since $L=1-(1-p)\Delta$ and
$\tau t=\sum_{l\ge1}\Delta^l/l$, after adding
$\tau t(r-\tau s)^2$ to $E$ the series starts at $l=3$
with coefficients
$n(1-p)^2(1-(1-p)^{l-2})/l$.
As $(1+|p|)t=o(1)$, the resulting estimate is
\begin{equation}\label{eq:cubic}
 E=-\tau t(r-\tau s)^2+\frac{s}{3r}(r-\tau s)^2 t^3
       +O\big((r-\tau s)^2|p|(1+|p|)t^4\big).
\end{equation}
Indeed $|1-(1-p)^{l-2}|\le(l-2)|p|(1+|p|)^{l-3}$.
Keeping the factor $|p|$ here also covers $s/r$ tending to zero.
Using $r-R=\xi Bx/(r+R)$ gives
\[
 \tau tk+E=-ux+u^3/3+o(1),\quad
 \sqrt{n!/m!}\,r^{m-n}=1+o(1),\quad
 (m-n)\log L=-u(y-x)+o(1).
\]
For the factorial ratio use $B^2/R^2=o(1)$.

The two variances divided by $B^2$ tend to $u$.
Indeed $\alpha/B^2\to u$, $\EE W=(m/n)\alpha/L$ and
$p\Delta/L=o(1)$. Further,
\[
        (\EE W-\alpha)/B
            =(\alpha/B)((m/n)/L-1)=\xi u^2+o(1),
\]
using $B(m/n-1)=o(1)$ and $B(1-L)=\xi u+o(1)$.
Fourier inversion on the lattice now gives
\[
 B\,\PP(Z-W=n-m)
 =\frac{1}{\sqrt{4\pi u}}
          \exp\left(-\frac{(u^2-y+x)^2}{4u}\right)+o(1).
\]
In fact at frequency $\theta/B$ the centred characteristic
function tends to $e^{-u\theta^2}$ by the Taylor expansions
for the Poisson and binomial variables. The Poisson modulus is
bounded by $e^{-c_u\theta^2}$ for $|\theta|\le\pi B$.
Substituting into \eqref{eq:positive} yields
\begin{equation}\label{eq:laplace}
 B\tau^{m-n}\sum_j e^{-uv}\varphi_j(n)\varphi_j(m)
  =\frac{e^{-u(x+y)/2-(x-y)^2/(4u)+u^3/12}}{\sqrt{4\pi u}}+o(1).
\end{equation}

\subsection{Removing the transform}

The main term on the right is
$\int_{\R}e^{-uv}\Ai(x-v)\Ai(y-v)\dd v$.
Indeed insert
\begin{equation}\label{eq:airyintegral}
     \Ai(x)=\int_{c-\ii\infty}^{c+\ii\infty}
                  e^{z^3/3-xz}\,\frac{\dd z}{2\pi\ii},\qquad c>0,
\end{equation}
on the line $c=u/2$ and use Plancherel. The remaining Gaussian
integral gives \eqref{eq:laplace}.

Take any sequence of sites with $x,y$ convergent. Place masses
$B\tau^{m-n}\varphi_j(n)\varphi_j(m)e^{-v}$ at the points $v$.
For $m=n$ these measures are positive of bounded mass and the
transforms at $u=1/2,2$ bound both tails exponentially. For
general $m,n$ the same bounds on total variation follow by
Cauchy--Schwarz on the two diagonal measures. Subsequential limits
are determined by their Laplace transforms near zero, hence have
density $e^{-v}\Ai(x-v)\Ai(y-v)$ with $x,y$ replaced by their limits.
In removing the weight on the negative half-line the test function
is bounded, and the endpoint is harmless by the nonatomic diagonal
limits and Cauchy--Schwarz. This gives \eqref{eq:airyconv}, including
uniformity by the sequence argument.

\section{The outer tails and the transition at zero}\label{sec:outside}

For each fixed $A>0$, on the top edge we have
\begin{equation}\label{eq:diagonal}
                  B K(n,n)\ll_A e^{-A x}\qquad(x\ge0).
\end{equation}
The same holds at either moving bottom edge when $n\ge R^2/2$.
To see this use \eqref{eq:positive} with $m=n$ as a majorant,
since the desired indices have $v\le0$. The probability is
$O_u(B^{-1})$ by the largest atom of the Poisson variable,
as $\alpha\gg_u B^2$. Moreover
\[
                    \tau((r-\tau s)^2-k)\ge c x C .
\]
At the top this follows from
$(r-s+a)/(r+R)\ge a/R$ for $r\ge R$. For the lowest particles
use $(s-r+a)/(R+r)\ge a/R$ when $r\le R=s-a$.
For the holes use $(a+r+s)/(R+r)\ge a/(2R)$.
The remainder after the linear term in \eqref{eq:cubic} is
$O_u((r-\tau s)^2/k)$ throughout these ranges, by
$C^3=sa^2/R$ and $r\ge R/\sqrt2$. When $(r-\tau s)^2>2k$
in the particle cases this is absorbed by half the linear loss,
since $C/k\to0$. In the other cases it is bounded.
Choosing $u$ large enough proves \eqref{eq:diagonal}.

At the bottom for $r<R/\sqrt2$ we use just the bound one for
the probability. The exponent $E$ in \eqref{eq:positive} is
increasing in $r$ up to $R/\sqrt2$. For holes this follows from
\[
         E=d(q-1)+s(q-1)r+r^2\log(q+s(q-1)/r)
\]
and $\log(1+y)\ge y/(1+y)$ for $y\ge0$. For particles $s>r$,
$\Delta>0$, $L\ge1$ and
$E'=s\Delta(1-1/L)+2r\log L\ge0$. The value for $n=0$ follows
from \eqref{eq:q} or continuity of the exponential factor.
Consequently
\begin{equation}\label{eq:deep}
        \sum_{0\le n<R^2/2} K(n,n)
                     \ll_A(1+R^2)e^{-A R^2/B}=o(1)
\end{equation}
for each $A>0$, using a sufficiently large $u$ at $r=R/\sqrt2$.
Together with \eqref{eq:airyconv}, these bounds give convergence
of the particle or hole counts on compact intervals and on rays
towards the outside. Indeed the factorial moments are sums of
minors. The positive minors are bounded by products of diagonal
entries, so the generating series converge absolutely and uniformly
on bounded sets of their arguments. In particular the expected
count beyond $x=z\ge0$ is $O(e^{-c z})$, since in the deep zone
$z\le R^2/B$ whenever it contributes.

\subsection{The discrete limit}

If $(k-d)/s\to\gamma\in\R$, no rescaling of the sites near zero
is needed. Following the spectral method of
\cite[\S4]{BOHerm}, use $(\cJ-d)/s$ in \eqref{eq:J}.
At fixed sites its diagonal tends to zero, and its off-diagonal
entries are $-\sqrt{n+1}$. The limiting recurrence is multiplication
by $x$ in the basis $(-1)^n\He_n(x)/\sqrt{n!}$ in
$L^2(\phi(x)\dd x)$. For a finitely supported vector all spectral
moments converge by finite paths. The limiting spectral density
is a squared polynomial times $\phi$, so these moments determine
it. Polarization and the cutoff $(k-d)/s$ give the limit kernel
\eqref{eq:hermite} up to conjugation by signs. The limiting
projection and its complement both have infinite rank, since
the two half-lines each support an infinite dimensional subspace.
Their counts on initial intervals tend to infinity almost surely.
Indeed the expectations diverge and the variances are bounded by
the expectations by \eqref{eq:cauchy} or its limit. This also
shows that every fixed index from either list of sites is finite.

\section{Finding enough points inside the edge}\label{sec:inside}

A local limit near the outermost site does not bound the
chance that an unusually long stretch just inside the edge is
empty. We will use the tridiagonal operator to find many
orthogonal vectors concentrated in its relevant spectral subspace.
The estimate will also bound atypically short subsequences.

For any finite set $I$ of sites, if the expected count in $I$ is
at least $v$ then
\begin{equation}\label{eq:few}
             \PP(\# I<j)\le\exp(j-(1-e^{-1})v)
\end{equation}
by applying the count generating function at $e^{-1}$ and
bounding $1-x$ by $e^{-x}$ on the eigenvalues of the restriction.
Here $\# I$ denotes the random number of the points under
consideration in $I$. This works for particles and holes.

\begin{lem}\label{lem:inner}
In each of the three moving regimes, under Poisson sampling,
the expected number of the indicated points in $x\ge-z$ is
at least $c z$ for $z_0\le z\le4 C^2$. If $|a-s|$ is bounded,
both expected counts on $[0,z]$ are at least $c z$ for
$z_0\le z\le 2k$, with constants depending on the bound.
All assertions hold for sufficiently large sizes.
\end{lem}

\begin{proof}
In the moving case take disjoint intervals of length comparable
to $L=A B$, with $A$ large and fixed, in
\[
                n=R^2-\xi B y,\qquad z/8\le y\le z/4 .
\]
There are at least $c_A z$ of them if $z_0$ is sufficiently large.
They lie on the nonnegative axis. At the top
$n\ge R^2-as$ and $\sqrt n\asymp R$. For the lowest particles,
$R\le\sqrt n\le s$ since $R^2+as\le s^2$ when $s>a$.
For holes $\sqrt n\ge R$.

Conjugate \eqref{eq:J} by $\tau^n$, so that both off-diagonal
terms carry the sign $-\tau$, and denote this operator by
$\cJ_\tau$. The desired projection is below $k$ for $\tau=1$
and on $[k,\infty)$ for $\tau=-1$. At the centre $n_0=r^2$ of
each interval put $V=(r-\tau s)^2$. It is on the desired side
and
\begin{equation}\label{eq:gap}
            |V-k|\gg z B(a+|r-\tau s|)/r .
\end{equation}
Indeed for the top $r\ge s$ and the difference of squares
is $(R-r)(a+r-s)$. For the lowest particles it is
$(r-R)(a+s-r)$, and for the holes $(r-R)(a+r+s)$.
Use $|r-R|=|n_0-R^2|/(r+R)$ and $r+R\ll r$.

In each interval take a unit vector $f$ obtained by sampling
a fixed smooth function supported in $(0,1)$, rescaled to
the interval and normalized. Its second difference has norm
$O(L^{-2})$ by Taylor's formula. Uniformly on these intervals
$n\asymp r^2$ including a one-site enlargement since $L=o(R^2)$.
The potential $(\sqrt n-\tau s)^2$ varies by at most
$O(L(a+|r-\tau s|)/r)$, since
$|\sqrt n-r|\ll L/r\ll a$. Replacing $\sqrt{n+1}$ by $\sqrt n$
in the off-diagonal term costs $O(s/r)$. The remaining term
after subtraction of the potential is a multiple of the second
difference. Hence
\[
        \|(\cJ_\tau-V)f\|
        \ll L(a+|r-\tau s|)/r+sr/L^2+s/r .
\]
Upon division by \eqref{eq:gap} the first and last bounds are
$O(A/z)$ and $O(s/(z a B))$. The middle bound is
$O(A^{-2}(1/z+s/(aB^2)))$ since $r^2\le R^2+z B$ and
$B^3=sR^2/a$. The quantities $s/(aB)$ and $s/(aB^2)$
are bounded in all three regimes. Choose $A$ large, then $z_0$
large enough to make the norm at most $|V-k|/2$.
The squared projected norm is then at least $3/4$ by the spectral
theorem. The vectors are orthonormal, so the trace of the
restricted projection is at least $3c_A z/4$.

For $|a-s|$ bounded use $B=1$ and the region $[z/8,z/4]$
of sites. For $z$ large enough and $z\le 2k$ one has
$r\le a/\sqrt2$, $r\gg\sqrt z$ at the centres, so that the
two potentials $(r-s)^2,(r+s)^2$ are on the correct sides
of $k$ with gaps $\gg ar$. The same estimate for the residual
with $L=A$ now has ratios $O(A/z)$, $O(A^{-2})$ and
$O(1/z)$ to the gaps, with $z_0$ taken large after $A$.
This proves both lower bounds.
\end{proof}

It follows from \eqref{eq:few} that at every moving edge the
$j$th point in the outward ordering is tight on the inside,
for fixed $j$. The corresponding bound for the limiting
Airy process also follows by taking the limit first at each
fixed $z$, so every such rank exists. At deterministic length we
will extend the estimate to all $z$ using the exact sum of the
row lengths.

\section{Independence and the return to fixed length}\label{sec:fixed}

\subsection{Disjoint edges and polynomial statistics}

In the Poisson model restrict attention first to bounded windows
in the edge coordinates, or finitely many sites in the Hermite
case. In the variable $D(n)=(n-k-d)/\sqrt N$ these lie in
$D\ge2-o(1)$ and $D\le-2+o(1)$, since $B/\sqrt N=1/C^2$
at a moving edge. Write $P=P_k$ in this subsection and $E_\pm$
for the two window projections on sites, $E=E_++E_-$.
For any fixed polynomial $p$, the commutator $[P,p(D)]$ in
the column basis is supported on a bounded number of indices
about $k$, and all its entries are bounded. By \eqref{eq:arcsine}
each of these column vectors has $o(1)$ norm on the windows.
Thus, in trace norm,
\begin{equation}\label{eq:commute}
                   \|E[P,p(D)]\|_1=o(1).
\end{equation}
For the off-diagonal block $X=E_+PE_-$, put $D_\pm$ equal
to the restrictions of $D$ to the two windows. Then
\[
          X=\int_0^\infty e^{-tD_+} E_+[D,P]E_- e^{tD_-}\dd t
\]
by integration of the derivative. The spectra have a fixed gap
so \eqref{eq:commute} gives $\|X\|_1=o(1)$.
Consequently the joint generating function for the two sets
of counts factors up to $o(1)$. For detail, take diagonal phase
multipliers $V_\pm$ equal to one off the respective windows.
The determinant on the two windows is that of
$I+(V_+V_--I)EPE$. Dropping the off-diagonal blocks changes it
by $o(1)$ in determinant value when the window traces are bounded.
For windows of holes the particle trace can be large. In this case
first multiply the rows of the hole window by the inverse phase.
This replaces its diagonal block by
$I+(V_-^{-1}-I)E_-(I-P)E_-$ and the corresponding off-diagonal
block still has trace norm $o(1)$. The removed determinant is a
deterministic phase. The diagonal perturbations now have bounded
trace norms by the expected counts. We used the elementary bound
\[
       |\det(I+A)-\det(I+B)|
            \le\|A-B\|_1\exp(\|A\|_1+\|B\|_1),
\]
obtained by integrating the determinant derivative along the
segment and bounding the product of the largest singular values
of $I+H$ by $\prod_j(1+s_j(H))$.

For $W=e^{\ii p(D)}$, Duhamel's identity and commutation of $E$
with $p(D)$ give $\|E[P,W]\|_1=o(1)$ as well. The identity
holds entrywise on the sites, or by integrating the commutator
of finite rank against the two unitary multipliers.
With $V=V_+V_-$ the two compressions
\[
                     PVWP,\qquad PVPWP
\]
to the range of $P$ differ by $P(V-I)[W,P]P$, of trace norm
$o(1)$. They are contractions, as is every point of the segment
between them. Their determinants differ by $o(1)$ by the same
derivative argument, now with adjugate norm at most one.
By \eqref{eq:cauchy} this separates the counts from the global
polynomial statistics, including any deterministic centring.
The joint normal limits of the $Y_j$ under Poisson sampling
follow from \eqref{eq:replace} and the proof of
Lemma~\ref{lem:cycle}, with $\EE(n)_r=N^r$ for each support
size $r$. The tail bounds permit removing the window truncations.
This proves independence of both sets of ranks and the modes
in the Poisson limit.

\subsection{A martingale for the global observables}

Use one infinite sequence of independent uniform letters, and
write $\la(n)$ for the shapes of its prefixes. The sequence of
shapes is the recording tableau. Given $\la(n)$ the previous
path is uniform over all such tableaux. Counting insertions,
the probability of extending a given path ending at $\la$
by one box to $\mu$ is
\[
                           \frac{s_\mu(1^k)}{k s_\la(1^k)} .
\]
Indeed the probabilities of the two specified paths are
$s_\la(1^k)/k^n$ and $s_\mu(1^k)/k^{n+1}$.
For the scalar $C_j(n)$ with constant denominator $N^{j/2}$,
\begin{equation}\label{eq:mart}
      \EE(C_j(n+1)\mid\la(0),\ldots,\la(n))=C_j(n).
\end{equation}
To check this, take normalized partial trace at the last tensor
position. Every term of $C_j(n+1)$ using this position vanishes
and the remaining operator is $C_j(n)$. Taking trace against
the $\la$-projector in the first $n$ positions gives exactly
the displayed transition probabilities, by restriction of
$S^\mu$ to $S_n$ with one copy of each allowed $S^\la$.
In particular for $Z$ independent of the letters and Poisson
of mean $N+O(\sqrt N)$, \eqref{eq:cyclevar} gives
\[
        \EE|C_j(Z)-C_j(N)|^2
              =a_{k,j}\EE|(Z)_j-(N)_j|/N^j=o(1).
\]

The ranks themselves are monotone in the length of a prefix,
as every step adds a box. Couple the lengths using an independent
rate-one Poisson process at times $N-A\sqrt N,N,N+A\sqrt N$
for fixed large $A$. The outer two lengths enclose $N$ except
on an event of probability $O(A^{-2})$. The limiting laws of
the individual normalized ranks at the two outer lengths are
the same in the normalization for $N$. Indeed the upper centre
changes by $O_A(1+s/a)=o(B_+)$, the lower moving centre by
$O_A(|1-s/a|+1/k+1/\sqrt N)=o(B_-)$, by Taylor's formula.
The ratios of corresponding scales tend to one.
At a bounded lower parameter $(k-d)/s$ the change is $o(1)$.
Two ordered, tight variables with the same limiting distribution
differ by $o_{\PP}(1)$, by testing against a strictly increasing
bounded continuous function and then using tightness. Thus the
difference between the normalized ranks at time $N$ of the
Poisson process and at length $N$ tends to zero in probability,
taking $A\to\infty$ last. The martingale comparison and
\eqref{eq:replace} retain the joint convergence with the modes.

\subsection{Moment control at every distance}

For the independent word at fixed length $N$, each event of
a single rank exceeding or falling below a threshold is monotone
in the length in the prefix coupling. Its probability is thus
at most a constant times the corresponding Poisson probability,
by dividing by the smaller of $\PP(Z\ge N)$ and $\PP(Z\le N)$
for $Z\sim\Pois(N)$. For a moving edge let $X_j$ denote its
$j$th site in coordinate $x$ from \eqref{eq:bothscale}.
Equations \eqref{eq:diagonal}, \eqref{eq:deep}, \eqref{eq:few}
and Lemma~\ref{lem:inner} give
\begin{equation}\label{eq:tails}
                       \PP(|X_j|>z)\ll_j e^{-c_j z}
\end{equation}
up to $z=4C^2$, and for all outward deviations. The inward
deviations beyond this range are controlled by the fixed sum.

Indeed, for $z>4C^2$ at the top, $x_j<R^2-z B$ in the
original site notation forces $\la_j<d-z B/3$ for large sizes,
since $z B>4\sqrt N$ and $j$ is fixed. This is impossible
for $j=1$ and otherwise implies
$\la_1>d+(k-j+1)z B/(3(j-1))$. Apply the outward bound
at rank one. For the bottom holes the bound $x'_j\le k+j-1$
excludes the event since $k-R^2\le2\sqrt N$.
For the lowest particles the condition
$\la_{k-j+1}+j-1>R^2+z B$ implies
$\la_{k-j+1}>d+z B/3$. This is impossible for $j=1$
and otherwise forces
$\la_k<d-(k-j+1)z B/(3(j-1))$, again covered by the
outward estimate. In the Hermite window the first $j$ holes
and particles have sites at most $k+j-1$ and
$N/(k-j+1)+j-1$, respectively, both below $2k$ for large sizes.
Lemma~\ref{lem:inner} and \eqref{eq:few} suffice throughout.

For $s-a\to+\infty$ the last particle has site
$(s-a)^2+O_{\PP}(B_-)$, so zero is empty with probability tending
to one. For uniform integrability of powers of $k-\la'_1$ compare
with the prefix of length $k^2\le N$, whose first hole has a
uniform exponential tail by the Hermite case.
All the bounds just obtained transfer to $\nu_m$ by
\eqref{eq:l2} and Cauchy--Schwarz. Applying the change of measure
of Section~\ref{sec:likelihood} proves Theorem~\ref{thm:two},
including moment convergence, and Theorem~\ref{thm:equal}.

\section{A finite number of critical letters}\label{sec:critical}

We now add $b$ new letters, with $b$ fixed, to an ordinary
word on $k$ letters. The ordinary word has reference length
$N$, and $a,s,R,B,C$ again refer to its \emph{upper} edge
in \eqref{eq:scales}. The added letters have counts, or
Poisson means, of the form
\begin{equation}\label{eq:critical}
       r_i=d+\be_i\sqrt N,\qquad
             w_{i,N}=C(\be_i-1)\to w_i\in\R,\qquad 1\le i\le b .
\end{equation}
In this part $\be_i$ denotes the parameter of a new letter.
The new letters are higher than all ordinary ones. Given counts,
interleave the letters uniformly, preserving the order of the
ordinary word. Denote the final shape by $\mu$.

Why is the window of width $BC$ useful? The count at the centre
is $M_0=d+\sqrt N=B^2 C$. The fluctuation from replacing such
a count by a Poisson variable has order $B\sqrt C$, smaller
than the width by a factor $\sqrt C$. This will let us compute
the critical law under Poisson sampling, then keep the same law
with prescribed counts. The argument needs independence from
the modes of the \emph{original} shape to handle prescribed
ordinary counts.

\subsection{The limiting kernel and its sign}

For comparison with \cite[Definition 1, (4) and Figure 1]{BP},
take equal times zero, the first set of parameters empty and the
second set $\bw$. With $P(z)=\prod_i(z-w_i)$, the extra rational
factor in the double integral there is
\[
     \frac{P(\sigma)/P(\tau)-1}{\tau-\sigma}
                         =-\sum_i\frac{\ell_i(\sigma)}{\tau-w_i}.
\]
The $\sigma$ contour in that figure runs downwards, reversing
the sign in \eqref{eq:airyintegral}. The upward $\tau$ contour
passes to the right of the poles. Moving it to the line
$\Re\tau<\min(0,w_i)$ in each term gives the residue
$e^{w_i y-w_i^3/3}$. On this line insert
$(\tau-w_i)^{-1}=-\int_0^\infty e^{t(\tau-w_i)}\dd t$.
After reflection the vertical integral is the second term in
\eqref{eq:V}. Thus \eqref{eq:def} uses the parameters with their
displayed signs. The calculation for distinct parameters extends
by interpolation to coincident ones.

\subsection{An exact oblique projection}

Start with independent Poisson counts of means $d$ for the ordinary
letters and $r_i$ for the others. Put the sites at $n_j=\mu_j+k+b-j$.
This is the multiple Charlier ensemble of Duits, Fahs and
Kozhan \cite[\S5.3.3, pp.~44--45]{DFK}. We need a formula
adapted to a fixed number of additional letters. With all
means $z_1,\ldots,z_{k+b}$ distinct the shape has mass
\[
                  e^{-\sum z_i}\frac{f^\mu}{|\mu|!}s_\mu(z).
\]
This follows by summing the probabilities of the words given
their recording and insertion tableaux. The dimension formula
gives a Vandermonde in the sites divided by $\prod_j n_j!$,
and the Schur alternant gives the determinant of the powers
$z_i^{n_j}$ up to a fixed factor. At repeated means take
successive derivatives of the rows. Thus the law is proportional
to a product of two determinants with respective column spaces
\begin{align*}
 &\operatorname{span}\{\varphi_0,\ldots,\varphi_{k+b-1}\},\\
 &\operatorname{im}P_k+
       \operatorname{span}\left\{
       \left((s+a\be_i)^n/\sqrt{n!}\right)_{n\ge0}:1\le i\le b\right\},
\end{align*}
initially for distinct $r_i\ne d$. Indeed the first determinant
uses the weights $s^n/\sqrt{n!}$, leaving $(z_i/s)^n/\sqrt{n!}$
in the second, and $r_i/s=s+a\be_i$. If a mean coincides with
$d$, the derivative orders at $d$ in the second determinant
must continue from $k$, since orders $0,\ldots,k-1$ already
give $\operatorname{im} P_k$.

For now take distinct nonzero $\be_i$ and put
\[
   \rho_l=a^l\sqrt{k!/(k+l)!}\quad(l\ge-k),\qquad
      L_i(z)=\prod_{j\ne i}\frac{z-\be_j}{\be_i-\be_j}.
\]
After normalizing the coefficient at column $k$ to one, the
additional vectors in the second space are
\begin{equation}\label{eq:H}
 H_{\be}(n)=e^{-d/2-sa\be}\sqrt{k!/n!}\,
            \frac{(s+a\be)^n}{(a\be)^k}
             =\sum_{l\ge-k}\rho_l\be^l\varphi_{k+l}(n).
\end{equation}
Expand the exponential in the shifted basis to check the identity.
Eliminate the terms with $l<0$ from these columns. The resulting
correlation kernel is
\begin{align}
 Q&=P_k+\sum_{i=1}^b F_i G_{\be_i}^t,\label{eq:Q}\\
 F_i&=\sum_{l=0}^{b-1}([z^l]L_i(z))\rho_l^{-1}\varphi_{k+l},
 &G_{\be}&=\sum_{l\ge0}\rho_l\be^l\varphi_{k+l} .\notag
\end{align}
In fact $G_{\be_j}^t F_i=\delta_{ij}$ by interpolation, and both
families are orthogonal to the first $k$ columns. Thus $Q$ is
a projection with the two indicated spaces as the ranges of
$Q$ and $Q^t$. As in \eqref{eq:cauchy}, Cauchy--Binet with the
two dual sets of columns gives inclusion probabilities by the
principal minors of $Q$. We use transpose without conjugation
so that the identities extend in the parameters.

The first vectors have the useful coefficient formula
\begin{equation}\label{eq:F}
 F_i(n)=\sqrt{n!/k!}\,e^{-d/2}
          [z^n]e^{s z}(z-s)^k L_i((z-s)/a).
\end{equation}
In particular $\sum_i F_i(n)G_{\be_i}(m)$ can be calculated by
interpolating $\be\mapsto G_{\be}(m)$ before extracting the
coefficient at $n$. Equivalently, interpolate
$w\mapsto G_{1+w/C}(m)$ at $w_{i,N}$ and evaluate the polynomial
at $C(z-R)/a$. The series for $G_{\be}$ in \eqref{eq:Q} is
entire in $\be$, even as an $\ell^2$ vector by the factorial in
$\rho_l$. Thus interpolation extends the formula to repeated
nodes, including zero, after the lower columns have been removed.
This agrees with confluence in the two determinants by continuity
of the word probabilities and their Poisson mixture.

\section{Columns and exponentials at the upper edge}
\label{sec:coherent}

Here $x=(n-R^2)/B$, $y=(m-R^2)/B$ for two sites.
We prove that $B Q(n,m)$ converges locally to
$\calK_{\bw}(x,y)$, with bounds on the right tails. Two different
normalizations are needed for the left and right vectors in
\eqref{eq:Q}.

\subsection{The coefficient with a polynomial factor}

In \eqref{eq:F}, more generally, use any polynomial
$P(C(z-R)/a)$ of bounded degree with bounded coefficients.
Write $F[P](n)$ for the resulting expression. Uniformly on
compact $x$ sets,
\begin{equation}\label{eq:FP}
           \sqrt{BC}\, F[P](n)=P(-\partial_x)\Ai(x)+o(1).
\end{equation}
For every fixed $L>0$,
\begin{equation}\label{eq:FPtail}
              \sqrt{BC}\, |F[P](n)|\ll_L e^{-Lx}\qquad(x\ge0).
\end{equation}
The constants here may depend on the coefficient and degree bounds.

For the local calculation use $z=R e^{\zeta/B}$,
$\zeta=u+\ii v$ with $u>0$ fixed and $|v|\le\pi B$.
At $z=R$ the factor
$\sqrt{n!/k!}\,e^{-d/2+sR}a^k R^{-n}$ is
$(1+o(1))\sqrt{R/a}$ by Stirling and $B/R=o(1)$.
The logarithm of the ratio at the new point, without the
polynomial, is
\[
    sR(e^{\zeta/B}-1)+k\log(1+(R/a)(e^{\zeta/B}-1))-n\zeta/B
                  =\zeta^3/3-x\zeta+o(1)
\]
for bounded $\zeta$. Indeed the second logarithmic derivative
with respect to $z$, meaning the second derivative in $\log z$,
is $s z(1-k/(z-s)^2)$. It vanishes at $R$, the third derivative
there is $2sR^2/a$, and the fourth derivative is $O(sR^3/a^2)$
on the small disc in use. Dividing by $B^4$ gives $O(1/C)$.
The argument $C(z-R)/a$ tends to $\zeta$.

On the circle of radius $r'=R e^{u/B}$ the loss in the logarithm
of the modulus at angle $\theta$ from the positive real axis is
at least
\begin{equation}\label{eq:angle}
     sr'\left(1-\frac{k}{(r'-s)^2}\right)(1-\cos\theta)
                                  \gg_u B^2\theta^2 .
\end{equation}
This follows from $\log(1+t)\le t$ and $r'-s\ge a(1+u/C)$.
The polynomial is bounded by a fixed power of $1+B|\theta|$
times a constant. Using \eqref{eq:airyintegral} and
$\sqrt{R/a}/B=1/\sqrt{BC}$ gives \eqref{eq:FP}.
The same calculation with a column offset gives, for bounded $l/C$,
\begin{equation}\label{eq:offset}
           \sqrt{BC}\,\varphi_{k+l}(n)=\Ai(x-l/C)+o(1).
\end{equation}
Indeed the extra factor is $\rho_l((z-s)/a)^l$,
$\rho_l=1+o(1)$ since $C^2/k\to0$, and the power contributes
$\exp(l\zeta/C+o(1))$ locally. Replacing $k$ by $k+l$ in
\eqref{eq:angle} preserves the bound for the same reason.

For \eqref{eq:FPtail} start instead at $r=\sqrt n\ge R$.
The prefactor there is $O(\sqrt{r/a})$ since
\[
           -((r-s)^2-a^2)/2+k\log((r-s)/a)\le0 .
\]
Move to $r'=r e^{u/B}$. The initial logarithmic derivative
is $-r((r-s)^2-k)/(r-s)\le-(n-R^2)/2$.
Along the move the second derivative is at most
\[
        O_u\left(\frac{sr((r-s)^2-k)}{(r-s)^2}
                        +\frac{sr^2}{B(r-s)}\right)
\]
by the formula above and $r/B=o(r-s)$ uniformly.
After division by $B^2$ the first bound is $o(1)$ times the
linear loss since $s/(aB)\le1/C$. The second is
$O_u(1+xB/R^2)$ by $r-s\ge a$.
The angular bound \eqref{eq:angle} is still valid. The extra
$\sqrt{r/R}$ and the polynomial are bounded by a fixed power
of $1+x+B|\theta|$ up to constants, since
$B(r-R)/R\le xB^2/R^2$. Taking $u$ sufficiently large in
terms of $L$ proves \eqref{eq:FPtail}.

\subsection{Subtracting the lower columns}

For $w$ in a fixed compact subset of $\C$ put $\be=1+w/C$.
Then
\begin{equation}\label{eq:G}
       \sqrt{B/C}\,G_{\be}(m)=V_w(y)+o(1),\qquad
       \sqrt{B/C}\,|G_{\be}(m)|\ll e^{C_1 y}\quad(y\ge0),
\end{equation}
where the first equality holds on compact $y$ sets.
Start with the full vector $H_{\be}$ in \eqref{eq:H}.
For $\be=1$, $\sqrt{B/C}\,H_1(m)=1+o(1)$ locally by Stirling.
The logarithm of its change is
\[
           -s a w/C+m\log(1+w/B)-k\log(1+w/C)
                          =wy-w^3/3+o(1).
\]
At $m=R^2$ the linear and quadratic terms cancel and the cubic
coefficient is $-1/3$. For terms of order $j\ge4$ use
$|1-(a/R)^{j-2}|\le(j-2)s/R$ and $ks/R=C^3$.
The ratio of consecutive absolute values at the sites to the
right is $|s+a\be|/\sqrt{m+1}\le 1+O(1/B)$.
This gives the exponential bound for $H_{\be}$ there.

In \eqref{eq:H} we must subtract the sum for $-k\le l<0$.
After multiplication by $\sqrt{B/C}$ its limit is
$\int_0^\infty e^{-wt}\Ai(y+t)\dd t$, by \eqref{eq:offset}
and Riemann sums for $-l/C$ bounded. For the tail $l<-A C$
use Cauchy--Schwarz with weights $e^{-ul/C}$ on the squared
columns. Their weighted sum is $O_u(1/B)$ by
\eqref{eq:laplace} on compact windows and its diagonal proof
in Section~\ref{sec:outside} for $y\ge0$.
The remaining sum of $\rho_l^2|\be|^{2l}e^{ul/C}$ is
$O_u(C e^{-A})$ for $u>2\sup|w|+2$ and large $C$,
since $\rho_l\le1$ for $l<0$. This proves \eqref{eq:G}.

\subsection{Collisions, determinants and ordered points}

Write $g(w)=\sqrt{B/C}\,G_{1+w/C}(m)$.
For $P(w)=\prod_i(w-w_{i,N})$ the interpolating polynomial is
\begin{equation}\label{eq:interp}
          \frac1{2\pi\ii}\oint g(w)
                    \frac{P(v)-P(w)}{(v-w)P(w)}\dd w ,
\end{equation}
on a positively oriented circle surrounding the nodes. The
quotient by $v-w$ in the numerator is polynomial. This identity
follows by residues at distinct nodes and remains valid with
multiplicities. Since $g$ is entire by its defining series,
\eqref{eq:G} controls every coefficient, even when some nodes
are equal or tend to one another. Applying \eqref{eq:FP} gives
\begin{equation}\label{eq:Qlimit}
                  B Q(n,m)=\calK_{\bw}(x,y)+o(1)
\end{equation}
locally uniformly. At exact coincidences use derivatives in the
second determinant or continuity of the probabilities.

On $x,y\ge x_0$ the finite rank part of $B Q$ is bounded by
$C_L e^{-L x+C_1 y}$ for every fixed $L>0$.
Conjugate the whole kernel by multiplying by $e^{A(x-y)}$ with
$A>C_1+1$ and then take $L>A+1$.
For $P_k$ use \eqref{eq:diagonal} and Cauchy--Schwarz.
The rescaled entries are now bounded by $C_{x_0} e^{-x-y}$.
Hadamard's inequality bounds the integrated terms of degree $j$
in the generating series for bounded count multipliers by
$C_2^j j^{j/2}/j!$, uniformly in size. This proves convergence
of the process on every right half-line, with exponential
moments of its counts. In particular
\begin{equation}\label{eq:criticalouter}
   \PP\{\mu_1>d+2\sqrt N+z B\}\le C_3 e^{-c_3 z}\qquad (z\ge0)
\end{equation}
in this Poisson model. The first $j$ rows have a lower bound
in the coupling with the ordinary word by restriction of the
insertion tableau to the ordinary alphabet. Thus each fixed
rank is tight on the left also. This gives the claimed process
$\cA_{\bw}$ and convergence of its ordered ranks.

\section{A critical edge independent of the original modes}
\label{sec:criticalmodes}

The projection $Q$ of \eqref{eq:Q} need not be self-adjoint.
The right vectors $G_{\be_i}$ can have large norms away from
the edge. The argument by unitary multipliers used in
Section~\ref{sec:fixed} would lose control of these norms.
Instead, we transfer polynomial statistics to the final shape
and differentiate the projection at the level of formal series.

\subsection{Coupling the original and final cycles}

At fixed ordinary length $n_0$ and added counts $r_1,\ldots,r_b$,
let $n=n_0+\sum r_i$. For independent uniform ordinary letters,
the joint law of the ordinary and final shapes is
\begin{equation}\label{eq:pair}
  \PP(\la,\mu)=
        \frac{n_0!\prod r_i!}{n!}\, k^{-n_0}
                       f^\mu s_\la(1^k)K_{\mu/\la,r}.
\end{equation}
Here $K_{\mu/\la,r}$ counts semistandard skew tableaux of
shape $\mu/\la$ with the indicated added counts.
Restriction of the insertion tableau to letters at most $k$
gives the insertion tableau of the ordinary subword. Thus
\eqref{eq:pair} follows by counting tableaux, every word in
this model having the same probability. Replacing the ordinary
word by a prescribed composition $m$ of $n_0$ changes the
law of the pair by exactly $R_m(\la)$, by \eqref{eq:laws}.
The same is true for any chain of shapes obtained by adding
successive groups of letters in increasing alphabet order, by
using a product of skew counts.

Write $C_j^0,C_j^+$ for the cycles of the ordinary and final
shapes with respective alphabet sizes $k,k+b$ and reference
lengths $N,N_+$. With independent uniform ordinary letters,
\begin{equation}\label{eq:cross}
           \EE C_j^0 C_j^+=(N/N_+)^{j/2}\EE(C_j^0)^2.
\end{equation}
For a proof, consider the product state on $n$ positions with
the first $n_0$ uniform on the first $k$ basis vectors, followed
by $r_i$ copies of basis vector $k+i$ for each $i$. A state
evaluates an operator by taking its trace against the given
density matrix. Take the central projectors for type $\la$
in the first $n_0$ positions and type $\mu$ in all positions.
They commute. Their joint probabilities in this state are
\eqref{eq:pair}. Indeed expand the second projector as
$(f^\mu/n!)\sum_{\pi\in S_n}\chi^\mu(\pi^{-1})\pi$.
Only permutations preserving the ordinary set and each constant
set contribute. Against the first projector the ordinary trace
gives $k^{-n_0}s_\la(1^k)\chi^\la(\pi_0)$ on this subgroup.
Character orthogonality and induction from the subgroup give
the coefficient of $s_\mu$ in $s_\la\prod_i h_{r_i}$,
where $h_r$ is the complete symmetric function. This is
$K_{\mu/\la,r}$ by Pieri. The subgroup order gives the
factorials in \eqref{eq:pair}.

Now take the trace of the two cycle operators in this state.
One may lift the first operator from $k$ dimensions to the
first $n_0$ positions in $k+b$ dimensions using the same linear
combination of permutations (partial traces contract cycles
with scalar coefficients). Its restriction to the ordinary
subspace is the original operator. Any position of the first
injection absent from the second has partial trace zero on
the ordinary subspace. Thus the supports must agree. For equal
supports, in the second projected permutation any subtraction
of a partial trace leaves a scalar at some position and again
vanishes against the first. The raw permutation restricts to
the ordinary space as the same permutation of its tensor factors.
Reinstating its ordinary centring changes nothing, giving
\eqref{eq:cross} after adjusting denominators.

\subsection{How much do the modes move?}

We write $O_{L^q}(A)$ and $o_{L^q}(A)$ for random variables
whose $L^q$ norms are $O(A)$ and $o(A)$ for fixed $q\ge1$.
For the moment the new counts $r_i=d+\be_i\sqrt N\ge0$ may
have any \emph{bounded} $\be_i$, with $b$ fixed.
Consider either fixed ordinary length $N$ and fixed new counts,
or independent Poisson counts for every letter, with the indicated
parameters as means. In both cases $N_+=N+\sum_i r_i$ satisfies
$N_+/N\to1$. For $j\ge2$ fixed,
\begin{equation}\label{eq:modeplus}
             C_j^+-C_j^0-\sum_i\be_i^j\longrightarrow 0
                                      \quad\text{in }L^2.
\end{equation}
Here are details of the uniformity needed to use
Corollary~\ref{cor:shift} with random counts. For independent Poisson ordinary
counts $M_i\sim\Pois(d)$ put $Z_i=(M_i-d)/\sqrt N$.
Then $\sum_{i\le k} Z_i^2\to1$ and $\max_{i\le k}|Z_i|\to0$
in all fixed moments. The sum has variance $1/N+2/k$.
For $l\ge2$, $\sum_i\EE Z_i^{2l}=O_l(N^{1-l}+k^{1-l})$,
by expanding the centred Poisson moments into partitions
without singletons. Products on distinct indices factor, which
also bounds all moments of the sum of squares.

At fixed ordinary length the $M_i$ are multinomial.
Now $\sum_i Z_i^2$ on the ordinary letters is
$1-N/k$ plus twice the number of equal pairs divided by $N$.
The pair indicators are pairwise independent, so the mean is
$1-1/k$ and the variance at most $2/k$. Binomial fourth moments
give $\sum_i\EE Z_i^4=O(1/N+1/k)$. To bound higher moments
write $Z$ as a normalized sum of $N$ independent centred
vectors of norms at most one, each a basis vector minus its mean.
In the expansion of $\|Z\|^{2p}$ in inner products a position
used just once gives zero. There are $O_p(N^p)$ surviving terms
before division by $N^p$. This proves the same two limits.

In either model the $b$ additional counts centred at $d$ and
divided by $\sqrt N$ differ from the corresponding $\be_i$
by quantities tending to zero in all moments, since $r_i=o(N)$.
Recentering the full vector by its own mean changes it in
Euclidean norm by $O_{L^q}(k^{-1/2})$ for fixed $q\ge1$,
since the sum of the coordinates has bounded moments.
The same holds in the ordinary vector alone. Dividing by the
square root of the actual length instead uses a ratio tending
to one in moments on lengths at least half their means.

Thus for the full counts the parameters $b_j$ of
Theorem~\ref{thm:law} differ from $\sum_i\be_i^j$ by $o(1)$
in each fixed moment, and for the ordinary ones they tend to zero.
At fixed total $n$ use the polynomial bound in
Lemma~\ref{lem:fixedh} for the projection of the likelihood
onto any bounded set of degrees. It bounds every fixed
conditional cycle moment by a polynomial in $1+H$, by
Cauchy--Schwarz and the support count. Hence the conditional
moment limits pass through averaging, first truncating $H$.
The factors $(n/N_+)^{j/2}$ for deterministic denominators
tend to one in every moment. Lengths below half the mean give a
negligible contribution by Poisson tails and the crude bound
$2^j n^j/N_+^{j/2}$ on a cycle. These arguments give convergence
of all fixed joint moments within each of the two families
$(C_j^0)_{j\ge2}$ and $(C_j^+-\sum_i\be_i^j)_{j\ge2}$ to
those of independent centred normals of variances $j$.
One can first pass to subsequences on which every $\be_i$
converges. The centred limit is the same on all of them.
Averaging \eqref{eq:cross} proves \eqref{eq:modeplus}.

We may also replace $C_j^+$ in \eqref{eq:modeplus} by the final
polynomial statistic $Y_j^+$ of \eqref{eq:statistics} using
$k+b,N_+$ and centring at the corresponding \emph{uniform}
Poisson reference. Indeed the error has moments tending to zero
under that reference by Section~\ref{sec:modes}.
At each total $n$, apply Cauchy--Schwarz to an even power of
the error against the likelihood of the counts, retaining only
degrees up to the power times $j$. The likelihood bound is
polynomial in $1+H$. Average and apply Cauchy--Schwarz again,
using the bounded moments of $H$ just proved and the same
Poisson law of $n$ under both models, or the same fixed length.
For small lengths the
fixed-degree bound applies also after omitting degrees above
$n$, and $H\le n$ for $n>0$ (use $H=0$ at $n=0$).
This proves replacement in every fixed moment.
The statistics $Y_j^+$ are, up to deterministic constants,
sums of polynomials of bounded coefficients in
$D(n)=(n-k-d)/\sqrt N$ at the final sites. Indeed
$N_+/(k+b)-d=O_b(\sqrt N/k)$ and $N_+/N\to1$.

In particular, for fixed counts the coupling satisfies
\begin{equation}\label{eq:shiftcouple}
      (Y_j^+-b_j^+)-(Y_j^0-b_j^0)=o_{L^p}(1)
\end{equation}
for every fixed $p\ge1$ when the ordinary word has prescribed
counts with bounded $H$ and $u\le\rho<1$. Indeed, first use
\eqref{eq:modeplus}, the polynomial replacement for both shapes
and interpolation in moments under independent ordinary letters.
Transfer the resulting error to the prescribed model by
\eqref{eq:pair} and \eqref{eq:l2}. The deterministic shifts
$b_j^+,b_j^0$ for the prescribed lists satisfy
$b_j^+-b_j^0=\sum_i\be_i^j+o(1)$ by the same recentering
estimate on vectors of bounded Euclidean norm.

\subsection{Tilting a nonorthogonal projection}

Return to \eqref{eq:critical}, where $\sum_i\be_i^j\to b$.

Let $W$ be multiplication by such a polynomial and use a formal
parameter $t$. Multiply the law by $e^{t\sum_i W(n_i)}$
and divide by its formal expectation. The resulting inclusion
kernel satisfies
\begin{equation}\label{eq:tilted}
 \begin{split}
 Q_t&=e^{tW}Q(I+(e^{tW}-I)Q)^{-1},\\
 Q_t-Q&=(I-Q)(e^{tW}-I)Q(I+(e^{tW}-I)Q)^{-1}.
 \end{split}
\end{equation}
For example, if $Q=U V^t$ with $V^tU=I$, the changed kernel
is $e^{tW}U(V^t e^{tW}U)^{-1}V^t$ by Cauchy--Binet.
The inverses are power series at the identity. No exponential
moment for the polynomial is needed. All finite products with
powers of $W$ are defined on the columns in use by their
factorial decay.

We claim that for each $h\ge1$ on compact windows at the edge,
\begin{equation}\label{eq:tcoef}
                   [t^h](Q_t-Q)(n,m)=O_h(1/(BC)).
\end{equation}
In the column basis $W$ has fixed bandwidth and bounded entries
at bounded distance from $k$. The image of $Q$ consists of the
indices below $k+b$, on which it is the identity. On rows below
$k$ it is also the identity. For every fixed $l\ge0$, $Q$
applied to the column with index $k+l$ has support in
$k,\ldots,k+b-1$ with bounded coefficients even for colliding
parameters. Indeed, up to the factors $\rho_l$ and $\rho_j^{-1}$,
these are the coefficients of the remainder of $z^l$ modulo
$\prod_i(z-\be_i)$ by \eqref{eq:Q}. Polynomial division gives
the bound.

In every term of positive degree from \eqref{eq:tilted}, the first
factor $I-Q$ kills the indices below $k+b$. Trace the intervening
indices towards the right. Each $W^j$ can move them by at most
a constant times $j$. Every $Q$ has outputs below $k+b$, and,
when followed to its right by a power of $W$ and another $Q$,
can only have inputs at most a bounded distance above $k$.
It follows that all intervening indices stay within bounded
distance of $k$. Only the last $Q$ on the right can receive a
distant input.

The left vector after $I-Q$ therefore has the form
$\sum_{l\ge0}c_l\varphi_{k+l}$ with bounded coefficients and
bounded range of $l$. The polynomial $\sum c_l\rho_l z^l$
is divisible by $\prod_i(z-\be_i)$, since this vector is
annihilated by the rows $G_{\be_i}^t$, including derivatives at
repeated nodes. The quotient also has bounded coefficients.
To evaluate this vector use \eqref{eq:F} with that polynomial
in place of $L_i$. At $z$ on the coefficient contour, with
$v=C(z-R)/a$, each factor $(z-s)/a-\be_i$ equals
$(v-w_{i,N})/C$. Therefore \eqref{eq:FP} bounds the left
vector by $O(C^{-b}/\sqrt{BC})$.

For the final row on the right, an index below $k$ gives a
transposed ordinary column of size $O(1/\sqrt{BC})$ by
\eqref{eq:offset}. At indices $k,\ldots,k+b-1$ the size is
$O(C^{b-1}\sqrt{C/B})$ for $b\ge1$. Indeed the interpolant
in the variable $w$ in \eqref{eq:interp} has bounded coefficients,
and returning to $w=C(z-1)$ costs at most $C^{b-1}$.
Use \eqref{eq:Q} for the remaining normalizations.
The product with the left vector gives \eqref{eq:tcoef}.
For $b=0$ use the ordinary column bound on both sides.

For any joint factorial moment of counts on disjoint bounded
intervals, sum the minors of the tilted kernel. Every positive
degree in $t$ gains $O(1/C)$ after rescaling by the mesh, by
\eqref{eq:Qlimit} and \eqref{eq:tcoef}. Multiply back by the
normalizing series with the deterministic centring included.
Its coefficients converge to those of the corresponding shifted
normal moments, by the comparison of modes above. Hence the mixed
moments factor in the limit. The counts have bounded exponential
moments on the windows and the limiting polynomial statistics
are normal. The joint limit is determined by these moments,
using linear combinations of the statistics. Truncation towards
the right and tightness of the fixed ranks to the left now give
independence of the edge and the final modes. By \eqref{eq:modeplus}
and \eqref{eq:replace} this is also independence of the edge and
the original modes.

\section{Fixing the counts of the critical letters}\label{sec:transfer}

We now take $N,r_i$ to be integers and keep the ordinary alphabet
independent for the moment. Adding letters at arbitrary positions
need not preserve monotonicity of each row. The sums of the first
$j$ rows are monotone by Greene's theorem. We use this property
while also coupling the ordinary subwords by \emph{prefixes}
to keep \eqref{eq:mart} available.

\subsection{An ordered coupling}

Take a rate-one Poisson process on $[0,\infty)$ with independent
uniform ordinary marks, and let $T$ be the time of arrival $N+1$.
Conditional on $T$, the preceding $N$ times are uniform order
statistics on $[0,T]$. For each added letter take an independent
unit-rate Poisson process in the positive time-height quadrant.
In the strip $[0,T]\times[0,\infty)$ retain its $r_i$ points of
smallest height. Their times are independent uniforms on $[0,T]$
conditional on $T$, independent of the original times. Reading
by time now gives the desired word.

For fixed large $A$ take ordinary times $T_\pm=N\pm A\sqrt N$
and for added letter $i$ take the rectangles of those widths
and heights
\[
                       h_i^\pm=(r_i\pm4A\sqrt{r_i})/N.
\]
For large sizes the lower word is a subword of the desired one
and that one a subword of the upper word, except with probability
$O_b(A^{-2})$. In fact $T_-\le T\le T_+$ except for this error.
Conditional on such a $T$, the numbers below the two heights
in the strip of width $T$ straddle $r_i$ with the stated
probability, by the Poisson variance bound and $r_i=o(N)$.
The ordinary words in this coupling are prefixes of a common
sequence.

In each deterministic rectangle model the ordinary mean per
letter is $T_\pm/k$ and the added means are $T_\pm h_i^\pm$.
The change of an added mean is
$O_A(\sqrt{r_i}+r_i/\sqrt N)=o(BC)$, and the changes in
$d,\sqrt N$ are $O_A(\sqrt N/k)$ and $O_A(1)$,
also $o(BC)$. The upper centre moves by $o(B)$ and $B,C$
retain their equivalents. Thus the two Poisson models have
the same limiting $w_i$. Their rescaled sums of the first $j$
rows are ordered and have the same limit, hence differ by
$o_{\PP}(1)$. The exceptional coupling error is removed by
letting $A\to\infty$ last. By \eqref{eq:mart} and
\eqref{eq:cyclevar} the original modes at the ordinary Poisson
lengths and at length $N$ differ by $o_{\PP}(1)$, using first
the common denominator and then the equivalent denominators.
This proves the critical limit and independence from the
ordinary modes at fixed lengths.

For a bound on the right tail of the largest row at fixed
lengths, take independent Poisson counts of the given means.
The probability that all added counts and the ordinary length
are simultaneously at least their means is bounded below at
fixed $b$. Conditional on such counts, uniform times give
a subword coupling by deletion. By monotonicity of the
largest row, \eqref{eq:criticalouter} holds with a changed
constant for fixed lengths. The lower tails of each row are
bounded by the ordinary rows, by restriction to the ordinary
alphabet. The transfer principle after Theorem~\ref{thm:law},
proved in Section~\ref{sec:likelihood}, now applies to
\eqref{eq:pair}. It gives the critical limit for ordinary
counts prescribed with $H\le K$, $u\le\rho<1$ in the ordinary
word, with convergence of joint moments.

\subsection{New letters with parameters tending to minus infinity}

The same conclusion holds if a further fixed number of letters
have $C((r_i-d)/\sqrt N-1)\to-\infty$. Their counts can even be
zero. For an upper bound on sums of the first $j$ rows, give
the further letters fixed critical parameters $-lL$,
$l=1,2,\ldots$, rounding the resulting counts to integers.
Take $L>0$ large enough that these parameters are distinct
from the finite ones. For a lower bound omit the further letters
altogether. Coupling by uniform times orders the two sets of
sums and includes the desired sums between them for large sizes.

As $L\to\infty$ the two bounding limits coincide. Indeed for $w<0$
the bilateral Airy transform gives
\[
          V_w(y)=\int_{-\infty}^0 e^{-wt}\Ai(y+t)\dd t,\qquad
                       |V_w(y)|\ll1/|w|.
\]
The transform follows from \eqref{eq:airyintegral} by Fourier
inversion on the line $\Re z=-w$, and $\Ai$ is bounded on
the real line. The Lagrange polynomials for nodes $-lL$ have
bounded coefficients as $L$ grows, even with the finitely
many other nodes present. The part of \eqref{eq:interp} on
a fixed circle around the finite nodes has the additional
ratios $(v+lL)/(w+lL)$ tending to one. Hence the local kernels
converge on compacts, with confluent finite nodes included.
Tightness of the sums and all their moments is uniform for
large $L$ by comparison with a single fixed $L_0$ and with
the lower word. Thus the ordered sums have the same limiting
laws. Testing against a strictly increasing bounded function
as in Section~\ref{sec:fixed} proves the sandwich claim jointly
for any fixed list of ranks. This proves \eqref{eq:res} in the
added-letter model when there are no detached rows.

\section{Short time intervals near a tangent}\label{sec:estimates}

For the detached rows it is important to work with fixed counts
from the start. We give every occurrence an independent uniform
time in $[0,1]$. The ordinary word has length $N$, with prescribed
counts satisfying $H\le K$, $u\le\rho<1$, or with independent
uniform letters. Write $L_j(t)$ for the sum of its first $j$ rows
at time $t$ and $L=L_1$. Define
\[
       f(t)=dt+2\sqrt{Nt},\qquad n_*=\sqrt N=BC^2,\qquad
                         M_0=d+n_*=B^2 C.
\]
The shifted tangent $f(t)+(1-t)r$ is maximized at
$t=\be^{-2}$ if $r=d+\be n_*$ with $\be>1$.
Near the transition this leaves only a short interval
$h=1-\be^{-2}$ for the new letter. Its fluctuations have size
$\sqrt{rh}\asymp B\sqrt{Ch}$ for bounded $\be$.
The gain from moving the cut must therefore be controlled even
when $Ch$ diverges more slowly than any prescribed rate.

Constants in the $L^q$ estimates may depend on the fixed order
$q\ge1$, on fixed ranks and on fixed bounds for the parameters.
All supremum bounds below are for finite samples, with any
consistent convention for including a point at a cut.

\subsection{The ordinary prefix}

For any deterministic $t\in[0,1]$, possibly varying with the size,
\begin{equation}\label{eq:atcut}
                L_j(t)=j f(t)+O_{L^q}(B).
\end{equation}
For each fixed $\delta>0,c>0$ we also have
\begin{equation}\label{eq:pen}
 \sup_{0\le y\le1}
        \big\{L(1-y)-f(1-y)-c n_*(y-z)^2\big\}_+
                        =O_{L^q}(B)\qquad(0\le z\le1-\delta),
\end{equation}
uniformly in deterministic $z$. To transfer these estimates
from independent to prescribed ordinary letters, note that
conditional on the final shape, the entire path of prefix shapes
is uniform on recording tableaux under either law. The ordered
times are independent uniform order statistics in both cases.
Thus the change on this path and these times has density $R_m$
of the terminal shape. By \eqref{eq:l2} estimates for independent
letters at order $2q$ suffice.

In the independent case the number $n(t)$ already present is
binomial with parameters $N,t$. Conditional on it, use
\eqref{eq:tails} at the top with $B_+(n(t))\le B$, where
$B_+(n)$ uses $n$ in place of $N$. The bounds hold with uniform
constants when $k,n$ are large by the proof or by choosing
contradicting sequences. Bounded lengths cost only a constant.
Moreover
\[
  |n(t)/k-dt|+2|\sqrt{n(t)}-\sqrt{Nt}|
       \le (2+2\sqrt N/k)|\sqrt{n(t)}-\sqrt{Nt}|.
\]
The last absolute difference has uniformly sub-Gaussian tails
by the binomial Chernoff bound, and $1+\sqrt N/k=B/C$.
This proves \eqref{eq:atcut}.

For the upper bounds on $L(t)-f(t)$ over time intervals
we can further pass to independent ordinary Poisson processes
of rates $d$ per letter. The corresponding exceedance events
are increasing under insertion and the total is at least $N$
with probability bounded below. Write $T\in[1/2,1]$ and
$I=[T-1/C,T]\cap[1/2,1]$. In this Poisson model
\begin{equation}\label{eq:short}
     \PP\left\{\sup_{t\in I}(L(t)-f(t))>z B\right\}\ll e^{-c_1 z}
                         \quad(z\ge0).
\end{equation}
To prove it, add one higher letter of rate
$f'(T)=d+\sqrt{N/T}$. Its expected count by $T$ is
$dT+\sqrt{NT}$, exactly critical for reference length $NT$.
Write $L^+(T)$ for the new length, and $D(t)$ for the number of
new points in $(t,T]$. Every optimal path to time $t$ can use
all these points, so $L(t)\le L^+(T)-D(t)$.
By \eqref{eq:criticalouter} the upper tail of $L^+(T)-f(T)$
is exponential on scale $B$, uniformly for the given $T$.
The tangent error
$f(T)-(T-t)f'(T)-f(t)$ is $O(n_*/C^2)=O(B)$ on $I$.
Finally $D(t)$ in reverse time is a Poisson counting process
with terminal mean at most $f'(T)/C=O(B^2)$.
Applying the exponential martingale with parameters $\pm1/B$
bounds the maximum of its centred absolute value by an
exponential tail on scale $B$. This proves \eqref{eq:short}
without a logarithmic loss.

A global bound that does allow a logarithm is
\begin{equation}\label{eq:global}
           \sup_{0\le t\le1}(L(t)-f(t))_+
                           =O_{L^q}(B\log(2+C)).
\end{equation}
For $T=2^{-l}$ with $NT$ sufficiently large rescale $[T/2,T]$
to $[1/2,1]$ and use \eqref{eq:short} with the parameters
$B_T,C_T$ of length $NT$. Cover by at most $2+C_T$ intervals.
The union bound gives norm $O_q(B_T\log(2+C_T))$.
Since $B_T\le T^{1/6}B$ and $C_T\le C$, the sum of these norms
converges geometrically, independently of how many scales occur.
The remaining interval starting at zero is covered by the total
number of points there, of bounded Poisson mean.

On $1-y\ge\delta/2$, use \eqref{eq:short} on a bounded number
of dyadic ranges. In each range partition into intervals of
length $1/C$, shortening the last one if necessary. Each is
covered by $O_\delta(1)$ rescaled intervals of \eqref{eq:short},
since $T\ge\delta/2$ and $C_T\le C$. For each integer $l\ge0$ only $O(1)$ intervals have distance from $z$
in $[l/C,(l+1)/C)$. On these the penalty in \eqref{eq:pen} is
at least $c B l^2$. Summing \eqref{eq:short} gives the bound
there. On $1-y<\delta/2$ the penalty is at least a fixed multiple
of $n_*$. By \eqref{eq:global} at order $2q$ the remaining
positive part has norm $O_q(B^2\log^2(2+C)/n_*)=O_q(B)$.
This proves \eqref{eq:pen}.

\subsection{The empirical counts of an added letter}

Let $X$ count $r\le K_1 M_0$ independent uniform points in
$[0,1]$ and $Z(E)=X(E)-r|E|$, where $|E|$ denotes Lebesgue
measure. For any interval $I$ of length $v$,
\begin{equation}\label{eq:empirical}
                \left\|\sup_{J\subset I}|Z(J)|\right\|_q
                         \ll_q 1+\sqrt{M_0 v}
\end{equation}
with the supremum over subintervals. Condition on the binomial
number of points in $I$. For $m$ uniform points the maximum
centred prefix count has norm $O_q(\sqrt m)$. Indeed subtract
an independent copy by Jensen, insert independent signs since
each pair is exchangeable, and use the triangle inequality on
the two signed samples. Within each sample, sorting by time
gives partial sums of independent signs, so the bound follows
from Doob's inequality for $q\ge2$ and the sub-Gaussian final
sum. For subintervals take differences of prefixes.
The binomial number and its centred moments satisfy the required
bounds by Bernstein's inequality. This proves \eqref{eq:empirical}.

Uniformly for $0\le z\le1$ and fixed $c>0$,
\begin{equation}\label{eq:empcharge}
       \sup_E\left\{|Z(E)|-c n_*\int_E|y-z|\dd y\right\}
                            = O_{L^q}(B),
\end{equation}
where $E$ ranges over unions of at most a fixed number of
intervals, including the empty set. Use \eqref{eq:empirical}
on $|y-z|\le1/C$. Farther out, take each side of the bands
$D/C\le|y-z|\le 2D/C$ for $D=1,2,4,\ldots\le C$.
Divide a band into $O(D^3)$ cells of length $1/(CD^2)$,
with possibly one last shorter cell. For a block of $l$ consecutive
cells the maximum over its subintervals has norm of order $Q$
bounded by $O_Q(B\sqrt l/D)$ by \eqref{eq:empirical} and $B\ge C$.
The maximum $Y$ of these deviations, each divided by $B\sqrt l/D$,
has norm $O_Q(D^{6/Q})$ since there are $O(D^6)$ blocks.
An interval with smallest covering block of length $l$ contains
at least $(l-2)_+$ full cells. Each pays at least $cB/D$ in the
integral penalty. Maximizing $Y\sqrt l-c(l-2)_+$ leaves at most
$O_c(1+Y^2)$ in units of $B/D$. Choose $Q>\max(24,2q)$ and
sum the norms over the dyadic bands and the bounded number of
intervals. This proves \eqref{eq:empcharge}.

\section{Cuts at different times and the loss from overlaps}\label{sec:cuts}

To the ordinary word add a fixed number of higher letters of
counts $r_i=d+\be_i n_*\ge0$ with $\be_i$ bounded above.
Put the detached letters above all others, in decreasing count
order from highest to lowest. The remaining added letters may be
in any order below that block. We will use only their counts
in the upper bound and omit them from the lower bound.
Read their independent uniform times \emph{backwards}, using $y=1-t$.
A path that leaves the ordinary word at time $1-y_l$ uses
added letters during $[0,y_l]$ in this coordinate, in
nonincreasing order of letter. First we show that several such
paths can simultaneously reach their cuts with little loss.

\begin{lem}[Different deadlines]\label{lem:flow}
For a fixed word and integer $J\ge1$, let $D(t_1,\ldots,t_J)$
be the maximum
total length of $J$ disjoint weakly increasing subsequences,
the $l$th restricted to the prefix ending at $t_l$.
Empty subsequences are allowed. Then
\begin{equation}\label{eq:flow}
       \frac1J\sum_{l=1}^J L_J(t_l)
           \le D(t_1,\ldots,t_J)\le\sum_{l=1}^J L(t_l).
\end{equation}
\end{lem}

\begin{proof}
The upper bound follows path by path. For the lower bound give
each occurrence an input and output vertex joined by a directed
edge of capacity and reward one. An output can reach the input
of any later occurrence of at least its value. A common source
connects to all inputs. An output at time $t$ can reach terminal
$l$ if $t\le t_l$, and the source can reach each terminal directly.
Each terminal connects to the sink with capacity one.
All unspecified capacities are $J$ and other rewards zero.
The best integral flow of value $J$ has reward $D$ by path
decomposition.

For each $l$ take $J$ disjoint paths of total reward $L_J(t_l)$
by Greene's theorem. Send $1/J$ units along each to terminal
$l$ and on to the sink. Add these flows over $l$. No occurrence
carries more than one unit, and each terminal receives one.
This fractional flow can be rounded without loss. The undirected
graph of edges of nonintegral flow has no vertex of degree one,
by integer net supply. On a cycle change the flow by a common
amount, positively on edges traversed forwards and negatively
on the others. Choose the direction with nonnegative reward
change and stop at the first integer encountered. Capacities are
respected and the number of nonintegral edges decreases. Iterating
proves the lower bound.
\end{proof}

In particular, for fixed $J$ and any deterministic times,
$D(t_1,\ldots,t_J)=\sum_l f(t_l)+O_{L^q}(B)$ by
\eqref{eq:atcut}. The times can depend on the parameters.
This will be our lower bound on the ordinary part.

\subsection{Following a particular group}

Use the rule in Theorem~\ref{thm:top} for the added counts.
Fix one group $A$ of size $l$ with first count $M=d+\be n_*$.
Write $P$ for the set of $p$ letters of all preceding groups,
and $F$ for all added letters below the group. In this argument
$p$ thus counts the letters preceding the chosen group only.
Set
\begin{equation}\label{eq:groupunits}
 \begin{aligned}
   &h=1-\be^{-2},\qquad \omega=Ch\to\infty,\qquad
     S=\sqrt{Mh}\asymp B\sqrt\omega,\qquad
                    n_*h^2/S\asymp\omega^{3/2},\\
   &h_i=1-\be_i^{-2}\quad (i\in P),\qquad
     g(y)=f'(1-y)=d+n_*/\sqrt{1-y},\qquad
     a_0(y)=\max(M,g(y)).
 \end{aligned}
\end{equation}
The $h_i$ are at least $h$ and at most $1-\delta$ for some
fixed $\delta>0$. For a single path using only letter $i\in P$
after its cut, the largest deterministic value is
\[
          F_i=f(1)+\int_0^{h_i}(r_i-g(y))\dd y
                         =d+(\be_i+\be_i^{-1})n_* .
\]
The same value for rate $M$ is $F_*=d+(\be+\be^{-1})n_*$.
Indeed $g(h_i)=r_i$ and $g$ increases. The identity
\[
   f(t)+(1-t)r_i
           =F_i-\be_i n_*(\sqrt t-\be_i^{-1})^2
\]
exhibits the loss if the cut is moved.

Let $0\le j\le l$, $J=p+j$, and $T_J=\mu_1+\cdots+\mu_J$
with $T_0=0$ for the final shape $\mu$.
For each of $J$ paths choose $y_e\in[0,1]$ and subdivide
$[0,y_e]$ into successive intervals of the added letters in
reverse order, with empty intervals allowed. Write $E_i$ for
the union of all intervals assigned to letter $i$, and $X_i$
for the count of its points in reverse time. Then
\begin{equation}\label{eq:upperpaths}
    T_J\le\sup\left\{\sum_{e=1}^J L(1-y_e)+\sum_i X_i(E_i)\right\}.
\end{equation}
In fact a family of disjoint subsequences uses at most these
occurrences, since an occurrence can only be counted once.
Conversely, given such subdivisions we can realize the sum
with $D(1-y_1,\ldots,1-y_J)$ in place of the sum of the $L$'s.
After the ordinary paths, assign each point in a union to
just one path using that letter there. The order is preserved.
Cuts can be made between sample points. With any fixed endpoint
convention a change at all cut points costs at most a bounded
number of occurrences, since times are almost surely distinct.

\subsection{A loss that keeps track of the labels}

Replace $L$ in \eqref{eq:upperpaths} by $f$ and each $X_i(E_i)$
by $\wt r_i |E_i|$, with $\wt r_i=M$ for $i\in A$ and
$\wt r_i=r_i$ otherwise. The changes $r_i-M$ in $A$ will be
retained as drifts. Let $m(y)$ count active paths at $y$ and
$m'(y)=\sum_i\ind_{E_i}(y)\le m(y)$.
The loss $\cD$ of this deterministic expression from
$\sum_{i\in P}F_i+j F_*$ is exactly
\begin{align}
 \cD={}&\sum_{i\in P}\int_{E_i\triangle[0,h_i]}|r_i-a_0(y)|\dd y
       +\sum_{i\in A}\int_{E_i}(a_0(y)-M)\dd y\notag\\
     &+\sum_{i\in F}\int_{E_i}(a_0(y)-r_i)\dd y
       +\int_0^1 (m-m')a_0\dd y
       +\int_0^1(J-m)(a_0-g)\dd y .\label{eq:loss}
\end{align}
Indeed the deterministic expression equals $J f(1)$ plus the
integral of $\sum_i\ind_{E_i}\wt r_i-mg$. Subtract $a_0$
from the rates, using that $a_0-g$ is positive just before
$h$ and $r_i-a_0$ is positive before $h_i$ for $i\in P$.
All terms of the loss are nonnegative.

A second lower bound retains the cut locations. Let
$y_{(1)}\ge\cdots\ge y_{(J)}$ be the ordered durations and
$(z_1,\ldots,z_J)=(h_1,\ldots,h_p,h,\ldots,h)$. Then
\begin{equation}\label{eq:costcut}
                   \cD\ge\frac{n_*}4
                        \sum_{e=1}^J(y_{(e)}-z_e)^2 .
\end{equation}
At every $y$ the $m(y)$ active paths earn at most the sum of
the $m(y)$ greatest modified rates. Integrate by rank and
use $g'\ge n_*/2$ between the prescribed and actual cuts.
This proves \eqref{eq:costcut}.

\section{Independent Gaussian matrices for the detached rows}
\label{sec:groups}

Keep the notation of \eqref{eq:groupunits}. Put
$Z_i(E)=X_i(E)-r_i|E|$. For $i\in A$ define on $0\le v\le1$
\[
                 Y_i(v)=\frac{X_i([0,hv])-Mhv}{S}.
\]
These empirical processes are local to the present section.
For $j$ paths on $[0,1]$ taking values in the group $A$ in
reverse letter order, require that their values be distinct
almost everywhere. Sum the increments of the $Y_i$ over the
intervals on which the paths use letter $i$ and take the
supremum, denoted by $\cB_{j,N}$. Each path uses successive
intervals in this order, so its choice is specified by finitely
many subdivision points. Use right-closed, left-open intervals
for the increments, with the value at zero set to zero.
Put $\cB_{0,N}=0$.

We will show, simultaneously for $0\le j\le l$,
\begin{equation}\label{eq:groupapprox}
      \frac{T_{p+j}-\sum_{i\in P}(F_i+Z_i([0,h_i]))-jF_*}{S}
                                =\cB_{j,N}+o_{L^q}(1)
\end{equation}
for every fixed $q\ge1$. The same term for the preceding
letters occurs for all $j$, including zero. Taking successive
differences will remove it even if its fluctuations are much
larger than $S$. If $p=j=0$, \eqref{eq:groupapprox} holds
identically with $T_0=0$. Assume henceforth $p+j\ge1$.

\subsection{Paying for errors outside the time interval of the group}

For the lower bound take the deterministic ordinary cuts at
$1-h_i$ and $1-h$ and use Lemma~\ref{lem:flow}.
Continue each of the first $p$ paths with its own letter, and
the remaining paths by subdivisions within $1/S$ of the supremum
defining $\cB_{j,N}$ in time $v=y/h$. These can be chosen
measurably by considering sample points, the endpoints and a
countable dense set for the other cuts. Ties can be maintained
in the approximation. At most a bounded number of points at
cuts have to be discarded to keep the paths disjoint. After
division by $S$ this costs $O(1/S)$. The loss on the ordinary
word is
$O_{L^q}(B)=o_{L^q}(S)$, proving the required lower bound.

For the upper bound consider \eqref{eq:upperpaths}. Pay for
the excesses $L(1-y_e)-f(1-y_e)$ with one quarter of $\cD$
by \eqref{eq:costcut} and \eqref{eq:pen}. The residual upper
error, uniform in subdivisions, is $O_{L^q}(B)$.
Pass to a subsequence along which each $h_i/h$ for $i\in P$
stays bounded or tends to infinity. For a letter in the latter
class,
\[
                      |r_i-a_0(y)|\ge c n_* |y-h_i|.
\]
For $y\ge h$ this follows from $g'\ge n_*/2$, and for $y<h$
use $h_i-h\ge h_i/2$ eventually. Apply \eqref{eq:empcharge}
to both parts of the symmetric difference in \eqref{eq:loss}.
This pays for $Z_i(E_i)-Z_i([0,h_i])$ up to an upper error
$O_{L^q}(B)$.

For the remaining $i\in P$ choose fixed $L_0>2$ with
$h_i\le L_0 h/2$. Restrict the remaining random errors to
$0\le y\le\min(L_0 h,1)$. Indeed, beyond this interval
$a_0(y)-\wt r_i\gg n_* y$ for all remaining letters, including
those in $A$ and $F$. For $i\in A$ the drift outside the
interval is nonpositive since $r_i\le M$. Apply
\eqref{eq:empcharge} at zero. All the empirical errors just
treated can use one quarter of \eqref{eq:loss} in total,
since each uses a separate part of the integrals. This leaves
at least $\cD/2$ in the upper bound and a further error of
order $O_{L^q}(B)$.

On the compact scale $v=y/h\le L_0$, extend processes constantly
if $hv>1$. For each remaining letter the centred count divided
by $S$ is bounded in every fixed $L^q$ norm of the supremum and
is equicontinuous in probability. In fact divide the interval
into cells of length at most $\eta$, with at most $1+L_0/\eta$
cells. By \eqref{eq:empirical} the norm of order $q>2$ of the
largest within-cell oscillation is at most
\[
                      C_{q,L_0}\eta^{-1/q}(S^{-1}+\sqrt\eta).
\]
Use equal cells of length comparable to $\eta$ so that an
interval of length $\eta$ meets a bounded number of cells.
First take the size limit and then $\eta\downarrow0$.
The group drifts on this scale are bounded by \eqref{eq:theta}.

\subsection{The surviving path assignments}

The lower bound now forces $\cD=O_{\PP}(S)$ for subdivisions
whose value differs from the supremum in \eqref{eq:upperpaths}
by at most one, because
all the remaining errors and $\cB_{j,N}$ have bounded moments
after division by $S$. Such subdivisions can be chosen measurably
by the finitely many choices between consecutive points.
We describe the implications of \eqref{eq:loss}.

For $i\in P$ with bounded $h_i/h$, we have
\begin{equation}\label{eq:separated}
            (r_i-M)h/S\to+\infty,\qquad
            |E_i\triangle[0,h_i]|/h\to0
                                  \quad\text{in probability}.
\end{equation}
For the first assertion, the preceding group ends within a
bounded number of its count scales $S'/h'$ of its first count,
whereas $M$ is separated from that first count by a diverging
number of those scales. Within any group the durations are
equivalent, since an $O(S'/h')$ change in count changes
the duration by $O(S'/(n_* h'))=o(h')$ by \eqref{eq:groupunits}.
Thus if $h_i/h$ is bounded, the preceding group's count scale
is comparable to $S/h$, and ordering gives the assertion for $i$.
Outside an $\eps h$-neighbourhood of $h_i$ the price per unit
length in \eqref{eq:loss} is at least
$\min(r_i-M,\eps n_*h/2)$. Use $n_*h^2/S\to\infty$ and then
let $\eps\downarrow0$ to obtain the second assertion.
For $h_i/h\to\infty$ the corresponding duration conclusion
on $0\le y\le\min(L_0h,1)$ follows from the bound by
$c n_*|y-h_i|$ above.

For $i\in F$, $(M-r_i)h/S\to\infty$ by the group rule.
Consequently $|E_i|/h\to0$ in probability. This also covers
all letters with $C(\be_i-1)$ bounded above, since
$n_*h^2/S\to\infty$. For $i\in A$ one has
$|E_i\setminus[0,h]|/h\to0$ by the same argument outside
$h+\eps h$. All these sets are unions of a bounded number
of intervals. Equicontinuity on the compact scale shows that
the remaining centred errors from $P,F$, and the errors for
$A$ beyond $v=1$ in this compact range, are $o_{\PP}(S)$.

The excess overlap $\int(m-m')/h$ tends to zero in probability,
since $a_0\ge M$ and $Mh/S=S\to\infty$. By \eqref{eq:costcut}
each duration is at least $h-o_{\PP}(h)$ since
$n_*h^2/S\to\infty$. Thus on $[0,1]$ in the rescaled time,
outside a set of length tending to zero in probability,
all $J$ paths are active on distinct letters, the $p$ labels
of $P$ are present and the other $j$ belong to $A$.

For precision, truncate all subdivisions to $[0,1]$ in this time
coordinate. The resulting endpoints lie in a compact set,
including empty intervals. Letter domains depend continuously
on them in measure of symmetric difference. The measure of the
exceptional time set just described is continuous as well, by
the same interval observation. The distance to the compact set
where it vanishes therefore tends to zero in probability.
For any subdivision in the latter set, sort the paths at each
time. The order statistics of monotone paths are monotone and
the letter unions are unchanged up to endpoints. All letters of
$P$ are on one side of $A$ in the alphabet. Removing their ranks
leaves $j$ admissible paths in $A$. Equicontinuity of the
normalized processes then bounds the remaining contribution by
$\cB_{j,N}+o_{\PP}(1)$ in units of $S$. Changes at endpoints
are $O(1/S)$ per cut. The upper and lower bounds had moments of
all fixed orders after centring and rescaling, so the error tends
to zero in every $L^q$. This proves \eqref{eq:groupapprox}.

\subsection{Why only the diagonal variances change}

For $i\in A$ the independent processes $Y_i$ converge to Gaussian
processes of means $\theta_i v$ and covariance
\begin{equation}\label{eq:bridge}
                 \min(v,v')-(1-\alpha^{-2})vv'.
\end{equation}
Indeed a uniform point contributes covariance
$h\min(v,v')-h^2vv'$ to its indicators, $r_i/M\to1$ and
$h\to1-\alpha^{-2}$. The finite-dimensional central limit
theorem applies by bounded summands divided by $S\to\infty$.
The modulus bound above gives tightness towards continuous
limits. The path maxima are Lipschitz in the uniform norm,
with constant depending only on the number of letters and paths.
They converge jointly with moments by \eqref{eq:empirical}.

Use Theorem 1 of Benaych-Georges and Houdr\'e \cite[p.~3]{BGH}.
For independent standard Brownian motions, the maxima of sums
of increments over disjoint ordered paths have the law of sums
of largest GUE eigenvalues, jointly over all ranks and all
initial subalphabets. Order the letters in their traversal order.
Their strict pointwise path ordering gives the same maxima as
our distinctness almost everywhere. Sort as above, take values
on the right at jumps and the left limit at the final endpoint.
This does not change increments of continuous functions.
The matrix normalization in that theorem is density proportional
to $\exp(-\Tr(G^2)/2)$ on Hermitian matrices.

The joint identity includes the vector of Brownian endpoints
and the diagonal of the matrix. For the conditional argument
see also Houdr\'e and Kidonakis \cite[Theorem 4.2, Corollary 4.3
and the proof of Theorem 6.2, p.~29]{HK}. Indeed the full-rank
maximum on an initial subalphabet is the sum of its endpoints,
and the corresponding eigenvalue sum is the trace of the
principal minor. Take successive differences. Weight this joint
identity by the product of the density ratios of
$\cN(\theta_i,\alpha^{-2})$ to $\cN(0,1)$ at those coordinates.
On the Brownian side the independent bridges conditional on the
endpoints are unchanged, giving exactly \eqref{eq:bridge} and
the indicated means. On the matrix side only the diagonal laws
change. A permutation of the diagonal parameters does not affect
the spectral law, by conjugation.

Finally subtract consecutive instances of \eqref{eq:groupapprox}
within each group. The resulting approximation uses only the
independent sets of uniform points for the letters of that group.
This proves \eqref{eq:detached} for the added-letter model, jointly
over the groups and with convergence of moments. In particular
the first $p_{\rm tot}$ rows, where $p_{\rm tot}$ counts all
detached letters, escape to $+\infty$ on the ordinary upper
scale. Their centre excess in units of $B$ is
$C^2(\be-1)^2/\be\asymp\omega^2$, while $S/B\asymp\sqrt\omega$.

\section{Local inversion below the detached rows}\label{sec:inversion}

Return to $p$ for the \emph{total} number of detached letters.
We still need to identify the edge starting at row $p+1$.
The two Poisson words of Section~\ref{sec:transfer} can have
differences much greater than $B$ in the first $p$ rows,
so squeezing their row sums does not directly locate row $p+1$.
We will invert the counts of these letters and the critical ones
together, only for inclusion probabilities in a compact window.
This suffices because the number of escaping rows is now known.

Take independent Poisson ordinary letters of mean $d$ and add
only the detached and critical letters, in fixed integer counts
$r_i=d+\be_i\sqrt N$. Write $b'$ for their total number,
and $\bw$ for the finite limiting parameters. Suppose as before
that the $\be_i$ are bounded above. Temporarily allow the
added letters to have independent Poisson counts of complex
parameters $z_i$, in the sense of analytic continuation.
The kernel \eqref{eq:Q} applies with parameters
$\zeta_i=(z_i-d)/\sqrt N$. For any fixed finite set of sites,
the inclusion probability is entire in the $z_i$ by the
Poisson series with bounded conditional probabilities.
The determinant formula agrees with it for distinct positive
real parameters and hence throughout by analytic continuation,
with removable singularities interpreted by interpolation.

\subsection{Separating the circles}

Number the added letters for this calculation by \emph{increasing}
$r_i$. Put
\[
 R_i=r_i+i\sqrt{M_0},\quad z_i=R_i e^{\ii t_i},\quad
 u_i=t_i\sqrt{M_0},\quad \gamma_i=(R_i-d)/\sqrt N,
 \quad w_i'=C(\zeta_i-1).
\]
Here $i$ in $i\sqrt{M_0}$ is the integer index. All $r_i\asymp M_0$.
Since $\sqrt{M_0}/\sqrt N=C^{-3/2}$, we have
\begin{equation}\label{eq:separate}
 \begin{split}
   &\gamma_i=\be_i+O(C^{-3/2}),\qquad
    |\zeta_i|\ge\gamma_i\ge1-O(1/C),\\
   &|w_i'-w_j'|\ge C^{-1/2}\quad(i\ne j),\qquad
    |w_i'-C(\be_i-1)|\ll(1+|u_i|)/\sqrt C .
 \end{split}
\end{equation}
For the separation use $|z_i-z_j|\ge|R_i-R_j|$.
Thus even equal counts do not create poles in individual
interpolation terms along the contours.

To recover the fixed-count correlation integrate the corresponding
minor against the product of
\begin{equation}\label{eq:invert}
        \frac{r_i!\,R_i^{-r_i}\exp(R_i e^{\ii t_i}-\ii r_i t_i)}
                       {2\pi\sqrt{M_0}}\dd u_i,
                       \qquad |u_i|\le\pi\sqrt{M_0}.
\end{equation}
This is coefficient extraction after multiplication by
$\exp(\sum z_i)$. Each factor has total mass one and is bounded
in modulus by $C_1 e^{-c_1 u_i^2}\dd u_i$, by Stirling and
$R_i-r_i=O(\sqrt{r_i})$.

\subsection{Disappearance of the large parameters on compact windows}

For a site $m=R^2+By$ on a compact window use the entire function
$g(w)=\sqrt{B/C}\,G_{1+w/C}(m)$ of \eqref{eq:interp}.
For fixed $K_1$ and small enough $c>0$ we have
\begin{equation}\label{eq:sector}
    |g(w)|\ll(1+\Re w)^{-1/2},\qquad
       1\le\Re w\le K_1 C,\quad |\Im w|\le c\Re w.
\end{equation}
In fact the logarithmic derivative of \eqref{eq:H} in $\be$ is
\[
             -\frac{s a^2(\be-1)^2}{\be(s+a\be)}
                                     +\frac{a B y}{s+a\be}.
\]
Integrating from $1$ to $1+w/C$ on the segment gives
$\sqrt{B/C}|H_{1+w/C}(m)|\ll\exp(-c'|w|^3+O(|w|))$.
Indeed $sa^2/R=C^3$ and $aB/R=C$, and on this sector
the argument of $w^3/(\be(s+a\be))$ along the segment is
bounded away from $\pm\pi/2$ in the right half-plane.
For the subtracted terms $l<0$ in \eqref{eq:H} use
$\sum_{l<0}|\varphi_{k+l}(m)|^2=O(1/B)$ and
$\sum_{l<0}\rho_l^2|1+w/C|^{2l}\ll C/\Re w$.
Cauchy--Schwarz proves \eqref{eq:sector}.

In the central integration region $\max |u_i|\le C^{1/8}$,
the finite nodes $w_i'$ receive perturbations $o(1)$ and
the other nodes have real parts tending to infinity and
imaginary parts $o(1)$. The polynomial interpolating $g$ at
these nodes converges coefficient by coefficient to the
interpolant of $V_w(y)$ at the finite parameters alone, or to
zero if there are none. To see this apply \eqref{eq:interp}
with nodal polynomial $P$ and bounded evaluation argument $v$.
On a fixed circle around all the finite parameters the additional
ratios $(v-w_i')/(w-w_i')$ from the diverging ones tend to one.
Choose that circle to contain the bounded evaluation points too.

For the diverging nodes, pass to any subsequence along which
they can be grouped by comparable real parts of order $D\to\infty$,
with ratios between groups tending to zero or infinity. After
division by the corresponding $D$ take positive finite limits
in each group. Surround each distinct limit by a small circle
inside the sector of \eqref{eq:sector}, and multiply the contours
back by $D$. On these contours $P(v)/P(w)$ is bounded. Indeed
each node of comparable size stays a distance $\gg D$ from
the contour, larger nodes give bounded ratios and smaller
ones give ratios tending to zero. The length is $O(D)$,
$1/(v-w)=O(1/D)$, and \eqref{eq:sector} gives $o(1)$ for
the integral over them. The union of these contours and the
fixed circle gives the residues in \eqref{eq:interp}.
Evaluating at $b'$ distinct bounded arguments gives the
assertion for the coefficients. The subsequence argument gives
uniformity over the central region and compact site windows.
Equations \eqref{eq:F} and \eqref{eq:FP} now show that
the rescaled kernel tends to $\calK_{\bw}$ there.

\subsection{Why a large circular arc is harmless}

For general angles in \eqref{eq:invert}, the coefficients of
the Lagrange polynomials in the variable $w$ are bounded by a
fixed power of $1+C+\sum|u_i|$ up to a constant, by
\eqref{eq:separate}. In the rescaled kernel $B Q$, the left
vectors normalized as in \eqref{eq:FP} thus satisfy a polynomial
bound on the fixed site window, by linearity in a fixed basis
of polynomials. The ordinary part is bounded. In expanding a
fixed minor by columns, each right vector $g(w_i')$ is needed
\emph{at most once} in a nonzero term, since two columns from
the same rank-one term are proportional. We can therefore use
its own Poisson factor for each right vector.

The subtracted sum from $l<0$ in $g(w_i')$ is bounded by the
weighted Cauchy--Schwarz argument for \eqref{eq:G}, since
$|\zeta_i|\ge1-O(1/C)$. For the full vector the exact cancellation is
\begin{equation}\label{eq:cancel}
   e^{R_i(\cos t_i-1)} |H_{\zeta_i}(m)|
                 = H_{\gamma_i}(m)(\gamma_i/|\zeta_i|)^k .
\end{equation}
Indeed $s+a\zeta_i=z_i/s$ and $sa\zeta_i=z_i-d$.
The normalized real vector on the right is bounded by the proof
of \eqref{eq:G} or \eqref{eq:sector}. Also
\[
 |\zeta_i|^2=\gamma_i^2+\frac{2R_i}{k}(1-\cos t_i),\qquad
    (\gamma_i/|\zeta_i|)^k\le(1+c_2 u_i^2/k)^{-k/2}.
\]
For every fixed $J$ the last bound is $O_J((1+|u_i|)^{-J})$
for all sufficiently large $k$, by monotonicity of $(1+x/k)^k$.
The modulus of the prefactor in \eqref{eq:invert} at $t_i=0$
is bounded. Hence these power bounds or the Gaussian bounds
absorb the polynomial losses on $\max|u_i|>C^{1/8}$ by choosing
$J$ large enough. The integral there is $o(1)$, uniformly even
when $d$ grows arbitrarily rapidly relative to $k$.

In the central region the absolute masses are bounded, and the
integral of the product of \eqref{eq:invert} is $1+o(1)$.
We have proved that the correlation of each fixed number of
distinct sites in any compact edge window, multiplied by $B$
per site, converges uniformly to the corresponding determinant
of $\calK_{\bw}$. This proof controls the integrated determinants.
It does not require the fixed-count process itself to be
determinantal.

\section{The remaining rows and the choice of the ordinary alphabet}
\label{sec:residual}

\subsection{Returning to a fixed ordinary length}

We first keep just the critical and detached letters. Write
$\lambda^0,\lambda^c,\mu$ for the ordinary shape, the shape with
the critical letters and the shape with all these letters.
Order the alphabet in these three blocks, from low to high.
Inserting the occurrences of one new largest letter adds a
horizontal strip, by restriction of the insertion tableau.
Thus consecutive shapes interlace and
\begin{equation}\label{eq:squeeze}
                   \la^0_{p+j}\le\mu_{p+j}\le\la^c_j .
\end{equation}
In particular at ordinary length $N$, with independent uniform
ordinary letters, the middle variables centred at $d+2\sqrt N$
and divided by $B$ have moments of every fixed order bounded
uniformly in the size, by Sections~\ref{sec:fixed}
and~\ref{sec:transfer}.

The local inversion has a Poisson ordinary length $Z$ of mean
$N$. We couple the two lengths, with the same fixed added
counts, at a cost of $O_{L^q}(B/C)$ in each fixed row.
Take $n_0=\max(Z,N)$ independent uniform ordinary letters at
independent uniform times. Delete $|Z-N|$ of them uniformly
for the shorter word, leaving the added letters unchanged.
An optimal family for the sum of the first $j$ rows of the longer
word uses at most $jL$ ordinary points, where $L$ is the largest
row of the longer ordinary subword. Conditional on the words
before deletion and the sizes, the loss on this family is
hypergeometric. Its falling factorial moments show that its
$q$th moment for integer $q\ge1$ is at most
\[
                   C_{j,q}\big(1+(L|Z-N|/N)^q\big).
\]
This bounds the change in the sum, by monotonicity under deletion.
Conditional on $n_0$, the norms of $L$ of any fixed order are
$O_q(n_0/k+\sqrt{n_0})$ by the ordinary upper edge estimates.
Poisson moments give the claimed cost $O_{L^q}(1+\sqrt N/k)$
for each sum, hence for each row by subtraction.

In the Poisson ordinary model with the added counts fixed,
the first $p$ rows therefore still escape to the right, by
Section~\ref{sec:groups}, and the subsequent rows are tight
at each fixed rank on the edge scale. On any finite family of
disjoint bounded intervals, the factorial moments of the site
counts converge by Section~\ref{sec:inversion} and Riemann
summation. They determine the limiting joint law by the local
exponential moments for $\calK_{\bw}$. The shift from site to
row coordinates for a fixed rank is $O(1/B)$ in these units.
To recover the first $j$ ranks after $p$, take a compact interval
large enough to contain them with probability near one, by
\eqref{eq:squeeze} and the coupling. With probability tending to
one no escaping rank is in that interval or to its left.
The first $j$ ranks inside the interval then suffice.
The limiting process has no atoms at fixed endpoints, so letting
the interval grow gives \eqref{eq:res}. The coupling gives the
same conclusion with ordinary length fixed, with convergence of
moments by the bounds above.

\subsection{Changing the ordinary content and restoring lower counts}

At fixed length the two rightmost variables of \eqref{eq:squeeze}
now have the same limiting law in the common units. Their
difference divided by $B$ tends to zero in probability by
ordering, hence in every $L^q$ by the moment bounds. The
chain formula after \eqref{eq:pair} and \eqref{eq:l2} transfer
this last assertion to prescribed ordinary counts with
$H\le K$, $u\le\rho<1$. For those counts $\la^c_j$ still has
the critical limit by Section~\ref{sec:transfer}.

Suppose we also have finitely many added letters with
$C(\be_i-1)\to-\infty$. Place them below the ordinary alphabet.
Inserting a new smallest letter also adds a horizontal strip.
Indeed reversing both time and the alphabet preserves all
row sums by Greene's theorem and turns it into a new largest
letter. The new row at rank $p+j$ is therefore at least the
old one. It is bounded above by row $j$ after deleting the
$p$ detached letters. This upper bound has the same limit and
bounded moments in the common units by symmetry of the shape
law and Section~\ref{sec:transfer}. This proves \eqref{eq:res}
with the further letters.

Finally place all added letters above the ordinary ones with
the detached block last, ordered as in Section~\ref{sec:groups}.
By symmetry the full shape law is unchanged. The comparison
with row $j$ after deleting the detached block still holds,
so the gap is again $o_{L^q}(B)$. This latter shape is independent
of the uniform times of the detached letters. By the successive
differences in \eqref{eq:groupapprox} those times alone
approximate the detached rows in their own units up to errors
tending to zero in all fixed moments. This proves the joint
independence and moment assertions in the added-letter model.

\subsection{Taking the parameters from a single list}

To finish Theorem~\ref{thm:top}, go back to the full alphabet
of size $k$ and length $N$. Take out all letters with
$|\be_i|\ge1/2$, at most $4H$ letters. Pass to a subsequence
on which their number $b_0$ is fixed. Use a subscript zero for
parameters of the remaining ordinary alphabet. We have
\begin{equation}\label{eq:base}
 \begin{split}
 k_0&=k-b_0,\qquad N_0=N-b_0d-\sqrt N\sum_{\rm removed}\be_i,\\
 N_0/N&=1+O(1/k+1/\sqrt N),\qquad d_0-d=O(\sqrt N/k),\\
 \be_i^0&=(m_i-d_0)/\sqrt{N_0}
                  =\be_i+O(1/k+1/\sqrt N).
 \end{split}
\end{equation}
The last estimate holds for every letter. On the ordinary list
$u_0\le2/3$ eventually, and $H_0\le H N/N_0$ by centring at
its own mean. Thus all the preceding results apply with this
choice of ordinary word.

We have $B_0/B,C_0/C\to1$, and $C(\be_i^0-\be_i)=o(1)$ since
$C^3\le k$, $BC^2=\sqrt N$. Hence all finite and infinite
limits in the transition coordinate are preserved. Both the
ordinary and the detached centres change by
$O(1+\sqrt N/k)=O(B/C)$. For a detached letter $Ch\to\infty$,
so $h$ retains its equivalent. The counts and their differences
are unchanged, giving the same groups, scales up to equivalence
and parameters in \eqref{eq:theta}. This proves the theorem.

\section{The finite word left after saturation}\label{sec:terminal}

For the rest of the proof we use the extraction
\eqref{eq:base}. To prove the joint assertion in
Theorem~\ref{thm:bottom} we keep all the letters removed there
above the ordinary alphabet. The detached block is highest as
in Section~\ref{sec:cuts}. We first describe the approximations
to the top and the modes in this coupling.

\subsection{Which letters must be kept?}

Each group of detached rows in its own units is approximated
by a function of the times of that group alone, by
\eqref{eq:groupapprox}. For each of the following rows we
may use the corresponding row after deleting the detached block,
by Section~\ref{sec:residual}. In the latter word we may further
delete any subset of the added letters whose upper transition
parameters tend to $-\infty$. Indeed the sums of the first
$j$ rows before and after these deletions are ordered, with
the same limits and bounded moments in the upper edge units
by Section~\ref{sec:transfer} and symmetry. Thus their difference
is $o_{L^p}(B)$, and we subtract consecutive sums. The centred
polynomial statistics can be replaced by those of the ordinary
shape alone by \eqref{eq:shiftcouple}. All these approximations
hold together for any fixed ranks, degrees and moment orders.
In particular deleting all such letters leaves just the critical
and ordinary word. Its upper edge is asymptotically independent
of the ordinary modes by Section~\ref{sec:transfer}. This proves
joint independence at the top with the modes in all regimes.

\subsection{Locating the time available for the rare letters}

Here $s-a\to+\infty$ and $q=1-k/d$. We have $qa\to\infty$
since $qa\asymp s-a$ for $1<s/a\le2$ and $q\ge3/4$ otherwise.
Arrange the $r$ retained letters of Theorem~\ref{thm:bottom}(iii)
immediately above the ordinary letters. They are among the $b_0$
letters removed in \eqref{eq:base}. Use independent uniform
times for all occurrences. We study disjoint strictly decreasing
subsequences, so the ordinary letters come \emph{last} on each
path. We claim that the letters which matter for the column
defects are the retained ones with times in $[0,q]$.

Indeed $d_0-d=O(s/a)$ and $k_0=k-b_0$, so
$k_0/d_0=k/d+O(1/k)$ and $d_0\sim d$. Take $\delta>0$ with
\[
  \delta/q\to0,\qquad a\delta\to\infty,\qquad
       \delta m_i\to\infty\quad\text{on the other }b_0-r
                                      \text{ removed letters}.
\]
For instance, take $\delta=q/\sqrt D$, with $D$ the minimum
of $qa$ and the $qm_i$ for these other letters. All the terms
in this minimum tend to infinity.
Let $t_\pm=k/d\pm\delta$, replacing $t_-$ by zero if negative.
Then
\begin{equation}\label{eq:windows}
     \sqrt{d_0t_+}-\sqrt{k_0}\to+\infty,\qquad
     \sqrt{k_0}-\sqrt{d_0t_-}\to+\infty .
\end{equation}
For example $d_0t_+\ge k_0+d_0\delta/2$, with
$d_0\delta/\sqrt{k_0}\to\infty$. The other inequality follows
by subtraction or $t_-=0$.

Fix $j$. With probability tending to one, the final interval
of length $t_+$ contains $j$ disjoint ordinary paths each of
length $k_0$, while the final interval of length $t_-$ contains
no ordinary path of length $k_0-jb_0$. To verify this, reverse
time and alphabet so these are prefixes. The reversal preserves
all row sums by Greene. First take independent uniform ordinary
letters. The number $n$ of ordinary points in a final interval
of length $t$ is binomial and
$\sqrt{n/k_0}-\sqrt{d_0t}=o_{\PP}(1)$ by the binomial variance
bound. Conditional on the size, apply Theorem~\ref{thm:two}
for independent letters, using \eqref{eq:windows}.
At $t_+$ the last row tends to infinity in probability since
its centre $(\sqrt{n/k_0}-\sqrt{k_0})^2$ dominates its scale.
At $t_-$ the first hole tends to infinity by the same comparison
in the opposite regime, with bounded lengths immediate.
These conclusions apply to random lengths by conditioning and
the sequence criterion for limits. The likelihood of the path
of prefix shapes and ordered times transfers both high probability
events to prescribed ordinary counts as in Section~\ref{sec:estimates}.

\subsection{An equality with probability tending to one}

Use the column form of Greene's theorem. An optimal family of
$j$ strict paths has total length at least $jk_0$ on the events
just proved. At most $jb_0$ points are from the removed letters,
so each path needs at least $k_0-jb_0$ ordinary letters.
All its retained letters must therefore occur before $1-t_-$.
Conversely, with probability tending to one, each path can
first use every one of the $b_0-r$ other removed letters.
Allocate to them successive equal parts of $[0,\delta]$
in decreasing order, each containing at least $j$ occurrences
with probability tending to one by $\delta m_i\to\infty$.
If the list is empty skip this step. Next concatenate optimal
paths of retained letters on $[\delta,q-\delta]$, followed
by the $j$ full ordinary paths on the final interval of length
$t_+$.

Thus the sum of the first $j$ columns lies between $j(k-r)$
plus the sums for the words of retained letters in
$[\delta,q-\delta]$ and in $[0,1-t_-]$. Both words agree with
the one in $[0,q]$ except with probability at most
$3\delta\sum_{\rm retained}m_i=o(1)$. The counts in this last
word are independent binomials with parameters $m_i,q$, and
the order is uniform given the counts. They converge in law to
the counts defining $W$, giving \eqref{eq:terminal} by subtraction
of column sums. For uniform moment bounds use
\[
                  0\le k-\la'_j\le b_0+k_0-(\la^0)'_j
\]
and Theorem~\ref{thm:two}(iii) for the ordinary shape $\la^0$.
The approximation by a word of the retained letters alone
is therefore valid in all fixed moments. Its times are independent
of all those used in the approximations at the start of this
section, where we delete all the retained letters. This proves
the joint assertion in case (iii).

\section{A second interpolation at the first hole}\label{sec:holes}

In cases (i) and (ii) of Theorem~\ref{thm:bottom} we must identify
two edges of the same shape. We will need their joint law only
with the critical letters and, in case (ii), the retained rare
letters added to the ordinary ones. Use $k,N,d,a,s$ again for
the ordinary alphabet and $B,C$ for its upper edge. The counts
are first independent Poisson variables of the indicated means.
The new letters have parameters
\begin{equation}\label{eq:twonodes}
    \be_i=1+w_{i,N}/C\quad (b\text{ letters}),\qquad
    \be_i=(t_{i,N}-s)/a\quad (r\text{ letters}).
\end{equation}
Here $w_{i,N}\to w_i\in\R$ and $t_{i,N}\to t_i\in[0,\infty)$,
so the second group has means $s t_{i,N}$. We take $r=0$
in case (i). The full sites use dimension $k+b+r$.
Use $P_k$ and the oblique projection $Q$ of \eqref{eq:Q}
for these data, now with $b+r$ added letters. Zero means
are included by continuity.

\subsection{The rare letters on their own}

Suppose first that $(k-d)/s\to\gamma\in\R$ and $b=0$.
The variable for interpolation at zero is $t=s+a\be$.
Put $A=(-s)^k e^{-d/2}/\sqrt{k!}$, of modulus comparable
to $s^{-1/2}$ by Stirling. For $t$ in a fixed compact subset
of $\C$ we have
\begin{equation}\label{eq:rarevec}
  A H_{(t-s)/a}(m)=e^{-st}(1-t/s)^{-k}t^m/\sqrt{m!}
         \ \longrightarrow\ e^{\gamma t+t^2/2}t^m/\sqrt{m!}
\end{equation}
uniformly in $\ell^2$ on the sites, by expansion of the scalar
factor. The projections $P_k$ converge weakly to $D_\gamma$
by Section~\ref{sec:outside} and density of finite vectors.
In the Hermite representation with basis $h_m$, the vector
$(t^m/\sqrt{m!})_{m\ge0}$ is $e^{-t x-t^2/2}$.
Applying $I-P_k$ to \eqref{eq:rarevec} therefore gives
\[
                  A G_{(t-s)/a}(m)\longrightarrow V(t,m)
\]
at each fixed site, locally uniformly also for derivatives.
The left coefficient in \eqref{eq:F} divided by $A$ for a
polynomial $L$ in $t$ is
\[
                 \sqrt{n!}\,[z^n]e^{sz}(1-z/s)^k L(z).
\]
Since $e^{sz}(1-z/s)^k\to e^{-\gamma z-z^2/2}$ locally uniformly,
interpolation on a fixed circle in $t$ gives precisely
\eqref{eq:rare}. The limiting finite-site laws are consistent
and positive by construction. In the coupling with ordinary
letters the $j$th hole is at most the ordinary $j$th hole plus
$r$, while the $j$th particle counted from zero is at most the
corresponding ordinary particle by interlacing. Thus each of
these ranks is tight and the limiting process has infinitely
many sites of both kinds almost surely.

\subsection{Bounds needed when both groups are present}

Each interpolation is localized at its own edge, but this is
hard to see in the entries linking opposite edges. For example
moving a polynomial of degree $r-1$ from the variable $t$ back
to $\be$ may cost a factor $a^{r-1}$. We keep separate bounds
$U$ on left vectors of the kernel and $W$ on right vectors.
The table also gives the number scale $L$ of sites in a window,
and a bound $J$ up to a constant on ordinary columns
$\varphi_{k+l}$ with $l$ fixed. Only bounded windows are considered.
Use $R_-=a-s$ and $C_-=aB_-/R_-$ in (i).
\begin{equation}\label{eq:table}
\begin{array}{lcccc}
 \toprule
 \text{site }n & L & J & U & W\\
 \midrule
 (a+s)^2+O(B) & B &(BC)^{-1/2}& J C^{-b}&J C^b\\
 R_-^2+O(B_-)\ \text{in (i)} & B_- &(B_- C_-)^{-1/2}& J & J\\
 O(1)\ \text{in (ii)} & 1 &s^{-1/2}& J s^{-r}& J s^r\\
 \bottomrule
\end{array}
\end{equation}
Thus $L U W=o(1)$ in every row of the table.
Subscripts $n$ on $J,U,W,L$ refer to its row.

The ordinary column bound at the top is \eqref{eq:offset}.
At fixed sites in (ii) use \eqref{eq:phi}, pulling out $A$ as
above. For (i) extract the coefficient at
$z=-R_-e^{-1/B_-+\ii\theta}$ of modulus $r'$. At $-R_-$
with index $k$ the factor including the factorials is
$O(\sqrt{R_-/a})$ by Stirling. The change in log modulus
on the radial move is bounded. Indeed the first derivative in
$\log|z|$ starts at $O(B_-)$ after subtracting the site,
and the second derivative $sz(1-k/(z-s)^2)$ is $O(B_-^2)$
on the segment since $B_-^2 C_-=sR_-$. The logarithmic loss
on the circle is at least
\[
        sr'\left(\frac{k}{(s+r')^2}-1\right)(1-\cos\theta)
                                           \gg B_-^2\theta^2 .
\]
Use $\log(1-v)\le-v$ in the polynomial factor.
For a fixed column offset the comparison at the starting and
ending negative radii is by bounded factors, and replacing
$k$ by $k+l$ in the angular bound preserves it as $C_-/k\to0$.
Integration supplies $1/B_-$, giving the claimed bound.

Write $g_m(q)=G_q(m)$ and define the coefficient map
\[
    \mathcal F_n f=\sqrt{n!/k!}\,e^{-d/2}
                [z^n]e^{s z}(z-s)^k f((z-s)/a).
\]
Introduce
\[
 \Lambda(q)=\frac{q}{\sqrt N}+\frac1k,\qquad
 \cL_0=q+q^{-1}+\Lambda(q)\partial_q,\qquad
                         D(n)=\frac{n-k-d}{\sqrt N}.
\]
Two elementary identities drive the argument,
\begin{align}
 D(n)\mathcal F_n f&=\mathcal F_n(\cL_0 f),\label{eq:dleft}\\
 (\cL_0-D(m))g_m(q)&=-\varphi_{k-1}(m)+q^{-1}\varphi_k(m).
                                                  \label{eq:dright}
\end{align}
The first is $z\partial_z$ in the coefficient, with
$q=(z-s)/a$. For the second use the recurrence in the column
index on $g_m(q)=\sum_{l\ge0}\rho_l q^l\varphi_{k+l}(m)$.
Reindexing the adjacent terms, the coefficients at column $k+l$
after dividing by $\rho_l$ are $q^{l+1}$ and
$(1+l/k)q^{l-1}$ for $l\ge1$. At the lower endpoint
the latter term is missing for $l=0$ and a term at $k-1$
appears, giving the two boundary terms in \eqref{eq:dright}.

\subsection{Estimating a right vector at the opposite edge}

By \eqref{eq:G} and \eqref{eq:rarevec}, on fixed discs of the
respective rescaled variables,
\begin{align}
 |g_m(1+w/C)|&\ll C J_m &&(m\text{ upper}),\notag\\
 |g_m((t-s)/a)|&\ll s J_m &&(m\text{ lower in (ii)}).\label{eq:same}
\end{align}
For $m$ instead at the opposite edge to the group of nodes
in question we claim the stronger bound
\begin{equation}\label{eq:opp}
             |\partial_q^h g_m(q)|\ll_h J_m\qquad(h\ge0)
\end{equation}
on the corresponding discs, with derivatives in the original
variable $q$. There are three estimates.

First take $m$ lower in (ii), or lower in (i) with $s\ge2a/3$.
For $\beta$ in a small fixed disc about one use the identity
\begin{equation}\label{eq:remainder}
        g_m(\beta)=\mathcal F_m\left(
                k\int_0^1(1-v)^{k-1}e^{k\beta q v}\dd v\right).
\end{equation}
Indeed the integral including its prefactor has coefficients
$\rho_l^2\beta^l$ at $q^l$, by the beta integral, and
$\mathcal F_m(q^l)=\rho_l^{-1}\varphi_{k+l}(m)$.
On a fixed circle in $z$ in (ii), and the negative saddle
circle of the column estimate in (i), we have
$\Re(\beta(z-s))\le0$ for large sizes, since $R_-\le s/2$
in this part of (i). The integral is bounded and the same
column estimates apply. Cauchy's estimates give the derivatives.

For $m$ lower in (i) with $s<2a/3$, $C_-\asymp C$.
By \eqref{eq:laplace} for holes,
$\sum_{l\ge0} e^{ul/C_-}|\varphi_{k+l}(m)|^2=O_u(1/B_-)$.
Use Cauchy--Schwarz with $u$ sufficiently large and $\rho_l\le1$
to obtain $g_m(q)=O(C_- J_m)$ on any fixed disc in $w=C(q-1)$.
In \eqref{eq:dright} the quantity $D(m)-q-q^{-1}$ is separated
from zero and $\Lambda=O(C^{-3})$ on this disc. Solve for
$g_m$ and substitute the resulting expression into itself.
The operator
\[
                 \frac{\Lambda(q)}{D(m)-q-q^{-1}}\partial_q
\]
costs $O(C^{-2})$ on slightly smaller discs by Cauchy's estimate.
The inhomogeneous terms from the two ordinary columns and any
fixed number of iterates of this operator are $O(J_m)$ with
all fixed derivatives on a small fixed disc in $q$ about one.
After $l$ substitutions and $h$ derivatives the remaining term
is $O(C^{h-2l} C_- J_m)$, enough for $2l>h+1$.

Finally let $m$ be upper in (ii), with $q=(t-s)/a$.
By \eqref{eq:rarevec} and projection we have $g_m=O(\sqrt s)$
uniformly on fixed discs in $t$. Now
$\Lambda=t/(a^2s)=O(s^{-3})$, again with the denominator
separated from zero. The same substitutions give remainder
$O(s^{h-2l+1/2})$. This proves \eqref{eq:opp} on choosing
$l$ large, since $B,C\asymp s^{2/3}$ in (ii).

\section{A cancellation between opposite edges}\label{sec:cross}

Write $P=P_+P_-$ for the monic polynomial with roots
\eqref{eq:twonodes}, separating the upper and lower groups.
Let $I_m$ be the polynomial interpolating $g_m$ at these roots,
of degree below $b+r$ and zero if the list is empty. Set
$E_m=g_m-I_m$ and $T_m=E_m/P$, an entire function. We have
\begin{equation}\label{eq:bothkernel}
       Q(n,m)=P_k(n,m)+\mathcal F_n I_m,\qquad
            (I-Q)(n,m)=\mathcal F_n E_m .
\end{equation}
The first formula is \eqref{eq:Q}. The second uses completeness
of the columns and $\mathcal F_n(\rho_l q^l)=\varphi_{k+l}(n)$.
The defining series converge locally uniformly so coefficient
extraction commutes with summation.

\subsection{The two diagonal blocks}

Split $I_m$ into the interpolant of $g_m/P_-$ on the upper
nodes times $P_-$, plus the interpolant of $g_m/P_+$ on the
lower nodes times $P_+$. Indeed these terms give the required
jets separately. The other group's factor stays away from zero
at the group being interpolated. The contribution of the group
opposite $m$ has coefficients $O(J_m)$ by \eqref{eq:opp},
using the bounds on divided differences at real nodes by
derivatives of the corresponding orders divided by factorials.
These bounds follow by repeated Rolle's theorem, also at
coincidences by continuity. For the group of $m$, use (respectively)
$w=C(q-1)$ or $t=s+aq$ and \eqref{eq:same} on a circle.
Changing back to $q$ costs at most $O(C^{b-1})$ or
$O(s^{r-1})$ for a nonempty group. Thus all coefficients
of $I_m$ are $O(W_m)$.

For sites $n,m$ at the same edge the contribution to
$\mathcal F_n I_m$ from the opposite group is $O(J_n J_m)$.
It disappears after multiplication by $L_n$. For the group
at that edge the factor from the other group in the numerator
and the factor in the denominator have ratio tending to one
in the rescaled variables. More explicitly, at the upper edge
$P_-(1+w/C)$ converges to $2^r$ as a polynomial in $w$, and
its reciprocal on the interpolation circle to $2^{-r}$.
Use \eqref{eq:FP} and \eqref{eq:G} to recover
\eqref{eq:Qlimit}. At the lower edge in (ii),
$P_+((t-s)/a)$ tends to $(-2)^b$ with the same cancellation
in the extraction after \eqref{eq:rarevec}. We recover
\eqref{eq:rare}. In (i) there is no lower group, giving
the ordinary Airy kernel for the holes.

\subsection{The off-diagonal blocks}

We claim that for sites on opposite edges,
\begin{equation}\label{eq:crossbound}
                          |Q(n,m)|\ll U_n W_m.
\end{equation}
It is important here to keep \emph{all} the nodal factors
in $\mathcal F_n$ until the last step. To do this consider
$J_m^*=(\cL_0-D(m))E_m$. By \eqref{eq:dright}, $J_m^*/P$
is rational, bounded at infinity and has at most a simple
pole at zero. At a root of $P$, use $E_m=P T_m$. Its only
singular term after division by $P$ comes from
$\Lambda(P'/P)T_m$. Thus
\begin{equation}\label{eq:recover}
    J_m^*(q)=c_0 P(q)+c_{-1}P(q)/q+
        \sum_i\Lambda(\be_i)T_m(\be_i)\frac{P(q)}{q-\be_i},
\end{equation}
where the sum counts multiplicities. The two coefficients are
\[
 c_0=-[q^{b+r-1}]I_m\quad(b+r>0),\qquad
             c_{-1}=(\varphi_k(m)-I_m(0))/P(0).
\]
For $b+r=0$ take $c_0=-\varphi_{k-1}(m)$.
Both are $O(W_m)$ since $|P(0)|$ stays away from zero.

At a root opposite to $m$ we have $T_m(\be_i)=O(W_m)$.
Use \eqref{eq:opp} and the coefficient bounds for $I_m$ to
bound the derivatives of $E_m$ through the size of that group.
The quotient by the group's product at a root is the divided
difference with that root listed once more, since all the data
of $E_m$ on the group vanish. The other product is separated
from zero. For roots at the edge of $m$ the bounds are
$O(C W_m)$ at the top and $O(s W_m)$ at the bottom.
Indeed, on a fixed surrounding circle in $w$ or $t$ the
bounds \eqref{eq:same} still hold for $E_m$, by the splitting
of the interpolation and the circle formula \eqref{eq:interp}.
Dividing by $P$ costs $O(C^b)$ or $O(s^r)$ respectively, and
the maximum principle gives the result inside.

Now $\mathcal F_n$ of $P$ or $P/q$ is $O(U_n)$.
Every upper factor on the upper contour gives
$(C(z-R)/a-w_{i,N})/C$ in \eqref{eq:FP}, and at the bottom
in (ii) every lower factor gives $(z-t_{i,N})/a$ in the
fixed coefficient extraction. Division by $q$ changes the
initial column by one, preserving these bounds. At the top
one can also use $|q|\ge1$ on the circle of \eqref{eq:angle}.
In (i) at the bottom use the ordinary column estimates for the
bounded Laurent polynomial. For $P/(q-\be_i)$ this reasoning
loses at most a factor $C$ for an upper root, $O(s)$ for a
lower root. But $\Lambda(\be_i)$ is $O(C^{-3})$ and $O(s^{-3})$
respectively. We conclude $\mathcal F_n J_m^*=O(U_n W_m)$.
By \eqref{eq:bothkernel} and \eqref{eq:dleft} this is
$(D(m)-D(n))Q(n,m)$ when $n\ne m$. The gap tends to four
in modulus, proving \eqref{eq:crossbound}.

\subsection{The same normalization for all mixed moments}

For (i), complement rows of the lower window to observe the
holes. That is, replace those rows of $Q$ by the corresponding
rows of $I-Q$, as follows by inclusion and exclusion in each
minor. Conjugate by the usual signs on this window.
In both cases multiply row and column $n$ by $\sqrt{L_n}$
to obtain a kernel relative to the measure assigning weight
$1/L_n$ to site $n$. This leaves the minor times the product
of the site weights unchanged. Finally
conjugate by multiplying row $n$ by $\sqrt{W_n/U_n}$ and
column $n$ by its inverse. The two off-diagonal blocks are now
$o(1)$ uniformly by \eqref{eq:crossbound}, since
$\sqrt{L_n U_n W_n L_m U_m W_m}=o(1)$. The diagonal blocks
retain exactly the local limits above. Thus all mixed factorial
moments of counts on disjoint bounded windows converge to
those of independent processes.

For joint moments with the polynomial modes use the formal tilt
\eqref{eq:tilted} and the bounded-index argument of
Section~\ref{sec:criticalmodes}. All nodes in \eqref{eq:twonodes}
are bounded, so the polynomial remainders there have bounded
coefficients. At each fixed positive order the left vector is
$\mathcal F_n$ applied to a polynomial divisible by $P$, with
bounded degree and coefficients. Its quotient by this monic
polynomial has bounded coefficients. The estimates just used
for $\mathcal F_n P$ give $O(U_n)$. The last row on the right
is a transposed ordinary column at bounded distance from $k$
or a coefficient of $I_m$ times a bounded factor, of size
$O(W_m)$. Thus after the same normalization every positive
order of the tilted kernel tends to zero in all blocks.
The proof with mixed factorial moments in
Section~\ref{sec:criticalmodes} applies to the two windows together,
using \eqref{eq:modeplus}. The limiting count laws on compact
windows have exponential moments and the ordinary modes have
normal limits. This proves joint convergence and independence
of both windows and the ordinary modes.

The ordered ranks are tight on each side in this coupling.
For the first holes and particles at the bottom in (ii) use
interlacing as for \eqref{eq:rarevec} with $b+r$ letters.
In (i) each added letter changes a hole by at most one.
For the upper rows there is the lower bound from the ordinary
shape. For an upper bound on the largest row one can raise all
rare means to the upper threshold by adding Poisson points
and then use \eqref{eq:criticalouter}. Consequently the window
limits give joint convergence for the fixed ranks as well.

\section{Prescribing the counts at both edges}\label{sec:joint}

We finish the proof of Theorem~\ref{thm:bottom} in cases
(i) and (ii). Start with the reduced word consisting only of
the ordinary letters and the groups \eqref{eq:twonodes}.
Use the coupling by rectangles of Section~\ref{sec:transfer}.
For a retained rare letter of count $l$ in case (ii) take heights
\[
               (l-4A\sqrt l)_+/N,\qquad (l+4A\sqrt l)/N .
\]
For $l=0$ there is nothing to check. For $l>0$ the upper bound
fails with probability $O(1/A)$ uniformly by the Poisson variance
bound, since the upper mean on the strip of width $T$ is
$l+(4+o(1))A\sqrt l$ up to an error $O(A l/\sqrt N)$
when $|T-N|\le A\sqrt N$. The lower bound is automatic for
$l\le16 A^2$ and has error $O(A^{-2})$ otherwise.
The change in either mean divided by $s$ tends to zero for
each fixed $A$. The ordinary length change preserves the two
lower regimes and their normalizations as in Section~\ref{sec:fixed}.

By Greene, use simultaneously the sums of the first $j$ rows
and of the first $j$ columns for finitely many $j$. All are
monotone under taking subwords. As in Section~\ref{sec:transfer}
the differences between the enclosing sums tend to zero in
probability on their respective scales, by their common marginal
limits and ordering. For (ii) the column sums are equivalently
specified by the sums of the first holes, with fixed dimension
$k+b+r$ across the three words. The martingale \eqref{eq:mart}
retains joint convergence with the ordinary modes. Taking $A$
to infinity last proves the joint assertion at fixed lengths,
then \eqref{eq:pair} and Section~\ref{sec:likelihood} transfer
it to prescribed ordinary counts. Uniform moment bounds follow
from interlacing with the ordinary shape at the bottom, and
Section~\ref{sec:transfer} at the top.
In (ii) the ordered holes determine the first particles as
well. Indeed on any fixed set they determine its complementary
configuration from finitely many ranks, and the first particle
ranks are tight by interlacing.

\subsection{Which added letters can affect a hole?}

Use the order of Section~\ref{sec:terminal}, with the retained
rare letters followed by the critical ones just above the
ordinary alphabet. Add the remaining letters above these,
keeping the detached block highest. As each letter increases
every hole by zero or one, the extra letters have negligible
effect on this scale in case (i).

In (ii) a bounded integer shift could matter. We show first
that the marginal limit of the holes after any fixed number
of additional letters with counts divided by $s$ tending to
infinity is unchanged. Compare with the word of ordinary
and rare letters alone. Its holes are a lower bound for
the final ones. For an upper bound on sums of holes, keep the
final alphabet size the same and reduce the additional counts
to $\lfloor j L s\rfloor$, numbering these letters
$j=1,2,\ldots$ and fixing $L$ sufficiently large.
For large sizes these are reductions for all such letters.
The sums of holes can only increase by Greene.
For each fixed $L$ the new word has the limit just proved,
with the extra parameters $j L$.

Only after taking the size limit at fixed $L$ do we send
$L\to\infty$. The extra parameters then disappear in
\eqref{eq:rare}. For each fixed $m$ we have $V(t,m)=O_m(1/t)$
for $t>0$ by \eqref{eq:lowv}. The Lagrange polynomials for the
nodes $j L$ have bounded coefficients, also with the finite
nodes present. The contribution of finite nodes, including
repetitions, can be calculated on their own circle in
\eqref{eq:interp}. The added ratios $(z-jL)/(t-jL)$ there
tend to one for bounded $z$, giving convergence of the
interpolants. Thus the finite-site laws converge, and the
first holes are tight uniformly in $L$ by interlacing.
The bounds on their sums prove the claimed unchanged limit.
This argument includes the upper critical letters among those
with counts divided by $s$ tending to infinity.

In particular, in our coupling the full holes and those of the
reduced word with both groups \eqref{eq:twonodes} are ordered
with the same marginal limits. Their differences tend to zero
in probability and in every fixed moment by the ordinary bounds.
The first particles follow as before. In both cases (i) and (ii)
we can therefore use this reduced word for the bottom and for
the upper rows after the detached block, by the approximations
of Section~\ref{sec:terminal}. The detached times are independent
of it and the centred modes have the ordinary approximation
\eqref{eq:shiftcouple}. This proves the required joint assertion.

Finally all the lower normalizations can use the full list in
place of the ordinary one. In (i), \eqref{eq:base} gives
$|a_0-a|+|s_0-s|=O(1/a)$ and the change of the centre
$2\sqrt N-d$ is $O(1)=o(B_-)$. The scales are equivalent.
In (ii), $k-d$ changes by $O(1)$, $s_0/s\to1$, and the limits of
$m_i/s$ are unchanged. Case (iii) was already on the full scale.
This completes Theorem~\ref{thm:bottom}.

\section{Reading consecutive values from the start}\label{sec:run}

Return to $d$ copies of each letter and the independent circular
waiting times $W_i$ of Section~\ref{sec:start}. How many letters
can we read if we insist on $1,2,3,\ldots$ up to the first
failure? The answer in the six-letter example is two. If we
delete the two 1's while still asking for a run starting at 1
on the same alphabet, the answer becomes zero although we can
still read a strictly increasing pair.

With fresh letters available indefinitely, set
\[
 R_d=\sum_{j\ge1}\ind_{\{W_1+\cdots+W_j\le1\}},
 \qquad R_{d,k}=\min(k,R_d).
\]
Thus $R_{d,k}$ is the answer for the finite word, and
$\{R_{d,k}=k\}=\{L_{<}=k\}$ on the same word.
Clifton, Deb, Huang, Spiro and Yoo \cite[Theorem 1.1]{CDHSY}
found the limiting mean as $k\to\infty$ and estimated it to
exponential accuracy in $d$. See also their Theorem 2.1 for
the complete reading count of Horton and Kurn. The clock
representation is from \cite[\S5]{EMP}, where we take the
convention of counting from jump one just before Proposition 5.13.
There the authors announce a positive answer to
\cite[Conjectures 4.1 and 4.2]{CDHSY} and Proposition 5.13 proves
a Gaussian limit in distribution. We give the moment estimates
with their error orders, including the odd centred terms which
disappear on the Gaussian scale.

\subsection{The pole of the renewal transform}

\begin{prop}\label{prop:run}
As $d\to\infty$, uniformly on compact subsets $K$ of $\Re y>0$,
\begin{equation}\label{eq:run}
     \EE y^{R_d}=\exp\{d(y-1)+1-y^{-1}\}(1+O_K(d^{-1})).
\end{equation}
For $\eps>0$ and $k\ge(1+\eps)d$ this holds for $R_{d,k}$ on
a fixed disc about $1$ depending on $\eps$.
Put $\psi(z)=\EE e^{-zdW_1}$. For fixed integer $r\ge1$ and
$0<\delta<1$,
\begin{equation}\label{eq:binrun}
 \EE\binom{R_d}r=[z^0]e^{dz}
    \left(\frac{\psi(z)}{1-\psi(z)}\right)^r
                     +O_{r,\delta}(e^{-(1-\delta)d}),
\end{equation}
where the constant term is taken at zero.
\end{prop}

For example, since $[z^l]\psi(z)=(-d)^l/\prod_{i=1}^l(d+i)$,
the constant term for $r=1$ is $d+1-1/(d+2)$. Each such term
is rational in $d$ and needs only coefficients through $l=r+1$.

\begin{proof}
The density of $dW_1$ on $[0,d]$ is $f_d(x)=(1-x/d)^{d-1}$.
Uniformly for $\Re z\ge-1+\delta$ we have
\[
 \psi(z)=\frac1{1+z}+\frac{z}{d(1+z)^3}+O_\delta(d^{-2}),
 \qquad |\psi(z)|\ll_\delta (1+|z|)^{-1}.
\]
Indeed, for $x\le d^{1/4}$,
$f_d(x)=e^{-x}(1+(x-x^2/2)/d+O((1+x^4)/d^2))$.
Use $f_d(x)\le e^{-(1-1/d)x}$ beyond this range.
The second bound follows by parts, since
$\int_0^d e^{(1-\delta)x}|f_d'(x)|\dd x=O_\delta(1)$ for large $d$.

Write $N(t)$ for the number of renewals up to $t$ with jumps
$dW_i$, so $N(d)=R_d$. The bound $f_d\le1$ gives
$\PP(N(t)\ge j)\le t^j/j!$. Thus $\EE y^{N(t)}$ is continuous
in $t$, of exponential order locally uniformly in $y$, and has
Laplace transform on a sufficiently far right half-plane
\[
 \frac{1-\psi(z)}{z(1-y\psi(z))}
       =\frac1z+\frac{(y-1)\psi(z)}{z(1-y\psi(z))}.
\]
This follows by summing the transforms $\psi(z)^j/z$ of the tails.

Choose $2\delta<\min(1,\inf_{y\in K}\Re y)$. In $\Re z\ge-1+\delta$
there is just one zero of $1-y\psi(z)$, simple and given by
\[
                \zeta=y-1+(1-y^{-1})/d+O_K(d^{-2}).
\]
Indeed the comparison function $(1+z-y)/(1+z)$ is bounded away
from zero outside the disc of radius $\delta$ about $y-1$.
Rouch\'e's theorem applies on that circle, and substitution gives
the expansion.

Invert the second term at $t=d$, moving the line to $-1+\delta$.
The decay is quadratic in the imaginary direction, uniformly in
the strip for large imaginary part, and the new integral is
$O_K(e^{(-1+\delta)d})$. When $y\ne1$ the residue at zero cancels
the inverse of $1/z$. The other residue is
\[
 e^{d\zeta}\,\frac{(1-\psi(\zeta))/\zeta}{-y\psi'(\zeta)}.
\]
The fraction is $1+O_K(1/d)$ by the uniform expansion and
Cauchy's formula, using the removable value for its numerator at
zero. This proves \eqref{eq:run}, including $y=1$ by continuity.
Alternatively, taking $[(y-1)^r]$ before inversion gives the
transform $z^{-1}(\psi/(1-\psi))^r$. Only the pole at zero
contributes on shifting the line, now for any fixed $0<\delta<1$.
This proves \eqref{eq:binrun}.

Finally take $\eta>0$ with $(1+\eps)\log(1+\eta)>\eta$.
On $|y-1|\le b<\eta$ the cost of the cap is at most
$2((1+b)/(1+\eta))^k\EE(1+\eta)^{R_d}$. For sufficiently small
$b$ this is exponentially small even relative to the main term.
\end{proof}

Substitute $y=e^t$ in \eqref{eq:run}. By analytic differentiation
of the logarithm near zero, the cumulant of each fixed order
$r\ge1$ for $X=R_{d,k}$, $k\ge(1+\eps)d$, is
$d+(-1)^{r+1}+O_{r,\eps}(1/d)$. Thus
\[
 \EE X^r=d^r+\binom{r+1}2d^{r-1}+O_{r,\eps}(d^{r-2}).
\]
Indeed the partitions into singletons and those with just one
pair and the rest singletons give these terms. For centred
moments singletons vanish. For $r\ge2$ the maximal number of
blocks comes from pairs, with one triple for odd $r$. Hence
\[
 \EE(X-\EE X)^r=c_r d^{\lfloor r/2\rfloor}
            +O_{r,\eps}(d^{\lfloor r/2\rfloor-1}),
 \qquad c_r=
 \begin{cases}
 r!/(2^{r/2}(r/2)!),&r\text{ even},\\
 r!/(3\cdot 2^{(r-1)/2}((r-3)/2)!),&r\text{ odd}.
 \end{cases}
\]
The first centred moment is zero.

\subsection{Reading the full alphabet}

For $k\ge d$ we will prove \eqref{eq:readall}.
For $k/d$ in a compact subinterval of $(1,\infty)$, the same
factor $e^{1-d/k}$ follows from the more precise separated-tail
expansion in \cite[Theorem 7.1]{ProveIt}
by Stirling's formula and summation of the Poisson tail. For
ratios in a compact subinterval of $(0,1)$ the corresponding
statement there concerns failure.
Theorem 13.1 of the same preprint gives both tails to any fixed expansion order
on compact subintervals of $0<k/d<\infty$, including the
transition. We will allow both endpoints of the ratio range.

When $d$ is much larger than $k$, failure to read all the
letters can itself be very unlikely. How far does the same
correction to the Poisson probability work?

\begin{prop}\label{prop:fail}
Let $d\ge k\to\infty$ with $d/k^{3/2}\to b\in[0,\infty]$.
Then
\begin{equation}\label{eq:missall}
 \frac{\PP(L_{<}<k)}{e^{1-d/k}\PP(P_d<k)}
                       \longrightarrow e^{b^2/2},
\end{equation}
with infinite limit for $b=\infty$.
For $d/k$ bounded the ratio is $1+O(k^{-1/2})$, with constant
depending only on the bound.
\end{prop}

\begin{proof}
For $j\ge1$ take $T_1,\ldots,T_{j+1}$ uniform on the simplex of
sum one. Integrating the $j$ waiting densities and the survival
probability at the remaining time $T_{j+1}$ gives
\[
 \PP(R_d=j)=\frac{d^j}{j!}\frac{j}{j+1}
              \EE\prod_{i=1}^{j+1}(1-T_i)^{d-1}.
\]
Indeed the extra factor $1-T_{j+1}$ in the survival probability
averages to $j/(j+1)$ by symmetry. Thus with
$h(t)=-\log(1-t)-t$ and $Z=\sum_i h(T_i)$ we have
\begin{equation}\label{eq:simplexrun}
 r_d(j):=\frac{\PP(R_d=j)}{\PP(P_d=j)}
        =\frac{ej}{j+1}\EE e^{-(d-1)Z}.
\end{equation}
These ratios increase in $j$ from $r_d(0)=0$ and are bounded by
$e$. Indeed the $T_i$ are the spacings of $j$ independent
uniform points in the unit interval. Adding a point splits one
spacing, decreasing $Z$ by convexity of $h$ and $h(0)=0$.

Each $-\log(1-T_i)$ is exponential of rate $j$.
Thus $\EE Z=1/j$ and $\Var Z=O(j^{-3})$. Indeed distinct
summands have nonpositive covariance since conditionally on $T_i$
each other coordinate is distributed as $1-T_i$ times a variable
of fixed law. Bound each second moment using $x-1+e^{-x}\le x^2/2$
for $x\ge0$.

Taylor expansion about the mean with second derivative at most
$(d-1)^2$ now gives $r_d(j)=e^{1-d/j}(1+O_C(1/j))$ for
$d\le Cj$. To sum over $j\ge k\ge d$, observe that for $l\ge1$
\[
 \PP(P_d\ge k+l\mid P_d\ge k)
       \le\prod_{a=1}^l\frac{d}{k+a}
\]
by shifting the masses. The sum of these bounds is $O(\sqrt k)$
by Gaussian decay up to $k$ and geometric decay thereafter.
The derivative of $e^{1-d/j}$ is $O(1/k)$ throughout the range,
proving \eqref{eq:readall}. For $k\ge(1+\eps)d$ the relative
error is $O_\eps(1/k)$ by the geometric bound alone.

For $k\le d\le Ck$, shift to the left instead. Conditionally
on $P_d<k$, the probability of $P_d<k-l$ is bounded by
$\prod_{a=1}^l((k-a)/d)$ for $1\le l<k$.
Thus the conditional mean distance from $k$ is $O(\sqrt k)$.
Apply the local estimate on $[k/2,k)$ and bound $r_d$ by $e$
on the exponentially small remaining tail. This proves
the last assertion of the proposition.

It remains to treat $d/k\to\infty$, which suffices by taking
subsequences. Since $r_d$ is increasing, the same upper bounds
on conditional probabilities give
\[
 \PP(L_{<}<k)/\PP(P_d<k)=r_d(k-1)(1+O(k/d)).
\]
We need fluctuations of $Z$ for $j=k-1$, on a scale missed by
the first-order estimate. With $n=j+1$ write
$T_i=X_i/\sum X_i$ for independent standard exponentials $X_i$.
Then for every fixed $p\ge1$,
\begin{equation}\label{eq:simplexclt}
 V_j=j^{3/2}(Z-1/j)\Longrightarrow{\cal N}(0,1),\qquad
                     \|V_j\|_p=O_p(1).
\end{equation}
Indeed the error in replacing $Z$ by $Q=\sum_i T_i^2/2$ has
$p$-norm $O_p(j^{-2})$, since for $l\ge2$
\[
 0\le h(t)-\sum_{a=2}^l t^a/a
     =\int_0^t \frac{u^l}{1-u}\dd u
     \le \frac{(-\log(1-t))^{l+1}}{l+1}.
\]
Now $nQ$ is the average of $X_i^2/2$ divided by the square
of the average of $X_i$. Linearization gives the centred
summands $X_i^2/2-2X_i+1$, of variance one. The norm bound
follows from the usual even moment expansion of centred sums
on $\sum X_i\ge n/2$ and $Q\le1/2$ on the exponentially small
complement.

Also $\PP(V_j\le-t)\le C_1e^{-c_1 t^2}$ for $1\le t\le\sqrt j$,
and the probability vanishes for larger $t$. Indeed $Z\ge Q$,
so for large $j$ either the average of the $X_i$ exceeds its mean
by at least $ct/\sqrt j$, or the average of $X_i^2/2$ falls
short by that much, with $c$ a small absolute constant.
Exponential Markov bounds apply in these two directions.

For clarity, with $j=k-1$ the exact correction is
\[
 e^{d/k-1}r_d(j)
  =\frac{j}{j+1}\exp\left(\frac{d}{j+1}-\frac{d-1}{j}\right)
                      \EE e^{-(d-1)V_j/j^{3/2}} .
\]
For finite $b$ the lower tail bound permits passage to the limit in
$\EE\exp(-(d-1)V_j/j^{3/2})$, giving $e^{b^2/2}$.
Here $d/(j+1)-(d-1)/j=o(1)$. For $b=\infty$, restrict to
$V_j\le-1$, of limiting positive probability. The gain
$(d-1)/j^{3/2}$ in the exponent dominates $d/(j(j+1))$.
This proves \eqref{eq:missall}.
\end{proof}

\subsection{Local probabilities in the two ranges}

For $x=d/j\le C$ and any fixed $l\ge1$, the argument gives
polynomials $P^{*}_a$ of degrees at most $2a$ such that
\[
 r_d(j)=e^{1-x}\left(1+\frac{x^2}{2j}
           +\sum_{a=2}^l \frac{P^{*}_a(x)}{j^a}
           +O_{C,l}(j^{-l-1})\right).
\]
To see this, expand the exponential in \eqref{eq:simplexrun}
about $Z=1/j$ through degree $2l+1$. The remainder costs
$O_{C,l}(j^{-l-1})$ by \eqref{eq:simplexclt} and $Z\ge0$.
Replacing $h$ by its series through degree $l+2$ costs
$O_{p,l}(j^{-l-2})$ in each fixed norm for $Z$, hence is allowed
in that expansion. All the moments now are rational in $j$
by grouping equal indices and using
$\EE\prod T_i^{q_i}=\prod q_i!/\prod_{a=1}^{\sum q_i}(j+a)$.
The term of degree $v$ in the Taylor expansion is
$O_{C,v}(j^{-v/2})$ and has degree at most $v$ in $x$ after
removing the exponential prefactor. Only the variance contributes
at order $1/j$, since $e^{1/j}j/(j+1)=1+O(j^{-2})$ and
$\EE V_j^2\to1$.

\subsection{A uniform expansion with a growing number of terms}
\label{sec:saddle}

The exact saddle removes the need to expand in $d/j$.
This also gives an estimate of both tails for unequal counts.
For context on saddlepoint approximations see Jensen
\cite{Jensen} for log-concave densities and Nadarajah, Jiang
and Chu \cite{NJC} for sums of beta variables. We use the
half-line form of \cite[Theorem 13.1]{ProveIt}, retaining
its Gaussian integrals. The estimate below allows unbounded
ratios and an increasing order of expansion.

Take $k\ge2$ and positive counts $m_i$. With a missing letter
the probability of complete reading is zero. By the same clock
argument take independent $W_i$ with
$\PP(W_i>x)=(1-x)^{m_i}$ on $[0,1]$. Define
\[
 S=\sum_i W_i,\qquad \Lambda(t)=\log\EE e^{tS},\qquad
 \Lambda'(t)=1,\qquad \sigma^2=\Lambda''(t).
\]
The equation determines a unique real $t$ since the derivative
increases from zero to $k$. Under the tilt by $e^{tS-\Lambda(t)}$
write
\[
 b_i^2=\Var_t(W_i)/\sigma^2,\quad b_*=\max_i b_i,\quad
 Y=(S-1)/\sigma,\quad u=|t|\sigma .
\]
Here $b_i$ is nonnegative. Write $\kappa_j$ for the cumulants
of $Y$ under this tilt. Put $\varepsilon=1$ for $t\ge0$ and
$-1$ otherwise. Thus $T=\PP(\varepsilon(S-1)\ge0)$ is the
failure probability when $t\ge0$ and the success probability
otherwise. At $t=0$ either half-line may be used if the
probabilities are interchanged, since the sum has no atom at one.

For $r\ge0$ define the polynomials $D_r$ and the signed density
$g_R$ by
\begin{align*}
 D_r(z)&=[w^r]\exp\left(\sum_{l\ge3}
                  \kappa_l\frac{z^l}{l!}w^{l-2}\right),\\
 g_R(x)&=\sum_{r=0}^R D_r(-\partial_x)\phi(x),\qquad
 T_R=e^{\Lambda(t)-t}\int_0^\infty e^{-ux}g_R(\varepsilon x)\dd x .
\end{align*}
The variable $w$ is formal here. For instance the term of order
one in $g_R$ is $\kappa_3(x^3-3x)\phi(x)/6$.

\begin{thm}\label{thm:saddle}
There are absolute constants $c,c_0,C>0$ such that for
$b_*\le c_0$ and integers $0\le R\le c/b_*^2$,
\begin{equation}\label{eq:grow}
 \frac{|T-T_R|}{\min(T,1-T)}
 \le C\left((C b_*\sqrt{R+1})^{R+1}+e^{-c/b_*^2}\right).
\end{equation}
In particular for equal counts $b_*=k^{-1/2}$ for every $d$.
Taking $R=\lfloor c'k\rfloor$ with $c'>0$ sufficiently small
gives relative error $O(e^{-c'' k})$ for both probabilities,
uniformly for $d\ge1$.
\end{thm}

\begin{proof}
After tilting the variables are still independent and have
log-concave densities. We use only these properties. Standardize
them individually to mean zero and variance one and denote the
resulting characteristic functions by $\varphi_i$.

Each standardized density is bounded by $C_1e^{-c_1|x|}$.
Indeed its maximum $A$ at a mode $a$ is bounded below by
Chebyshev's inequality. At distance $e/A$ the density is at most
$A/e$ by integration, giving the envelope $Ae^{1-A|x-a|/e}$
by log-concavity. Thus $1+a^2\ll A^{-2}$.
It follows that in a fixed complex disc about zero the logarithms
vanishing at zero satisfy
$\log\varphi_i(v)=-v^2/2+O(|v|^3)$ uniformly. Also, on the
whole real line, for some absolute $a_0>0$,
\[
              |\varphi_i(v)|\le(1+a_0 v^2)^{-1/2}.
\]
Use the expansion near zero and the bound $O(1/|v|)$ by
unimodality at infinity. On a compact set of $v$ avoiding zero,
the set of $x\in[-2,2]$ where $vx$ is within $\eta$ of any
given angle modulo $2\pi$ has length $O(\eta)$ uniformly.
It therefore cannot carry most of the mass for small $\eta$.
Projecting onto the direction of the mean phase gives the
required gap in modulus.

The transform $\varphi(v)=\prod_i\varphi_i(b_i v)$ of $Y$
under the tilt now satisfies
\[
 |\varphi(v)|\le (1+a_0 b_*^2 v^2)^{-1/(2b_*^2)}
\]
by concavity of $\log(1+x)$ and $\sum b_i^2=1$. For any small
fixed $\delta>0$ its integral in modulus beyond
$|v|=\delta/(2b_*)$ is $O(e^{-c_2/b_*^2})$, also with weight
$1/|v|$. Indeed change variables to $b_*v$, retaining two
powers of the denominator for integrability.

For real $v\ne0$, consider the function
\[
  A_v(w)=\exp\left(\sum_i
       \frac{\log\varphi_i(b_i v w)+(b_i v w)^2/2}{w^2}\right).
\]
It is regular at zero and its coefficients are $D_r(\ii v)$.
For $|w|\le\delta/(b_*|v|)$ it is bounded by $e^{v^2/8}$
for small enough absolute $\delta$, since $\sum b_i^3\le b_*$.
Consequently
\begin{equation}\label{eq:growcoef}
 |e^{-v^2/2} D_r(\ii v)|\le
                   e^{-3v^2/8}(b_*|v|/\delta)^r .
\end{equation}
For $|v|\le\delta/(2b_*)$ the sum of these Fourier terms through
order $R$ differs from $\varphi(v)=e^{-v^2/2}A_v(1)$ by at most
twice the right hand side with $r=R+1$. Its error integrated
in modulus, with or without the weight $1/|v|$, is at most
$C_3(C_3b_*\sqrt{R+1})^{R+1}$ by Gaussian moments.
Beyond this interval reserve $e^{-v^2/8}$ in
\eqref{eq:growcoef} for a factor $e^{-c_3/b_*^2}$. The remaining
integrals summed over $r\le R$ are bounded if
$C_4 b_*\sqrt R\le1/2$ for a sufficiently large absolute $C_4$.

Thus Fourier inversion bounds the uniform error in the tilted
density of $Y$ by the right hand side of \eqref{eq:grow}, adjusting
constants. The same holds for its distribution function against
the integral of $g_R$ from $-\infty$, by dividing the difference
of the transforms by $-\ii v$ before inversion. Indeed both
densities integrate to one. The quotient just bounded is
integrable, so its inverse transform tends to zero at both
ends of the line. Its derivative is the density difference,
which identifies the primitive.

To undo the tilt, integrate on the indicated half-line. For
$u\ge1$ use the density bound, and for $0\le u<1$ integrate by
parts using the distribution function bound. This gains a factor
$O(1/(1+u))$ before multiplication by $e^{\Lambda(t)-t}$.
At $R=0$ the Gaussian integral is comparable to $1/(1+u)$,
with error $O(b_* /(1+u))$. This proves the relative estimate
for $T$. Moreover $e^{\Lambda(t)-t}\le1$ by convexity and the
Gaussian integral is at most $1/2$, so $T\le3/4$ for small $b_*$.
This gives \eqref{eq:grow}.
\end{proof}

The estimate concerns the expansion in exact arithmetic.
It gives no rule for the best truncation at a given finite size.

For the local mass of $R_d$, put $n=j+1$ and use the saddle
with $n$ letters of count $d$. Write $M(t)=\EE e^{tW_1}$ and
$\sigma_1^2=(\log M)''(t)$, so $(\log M)'(t)=1/n$.
The simplex identity shows that $\PP(R_d=j)$ is $j/(dn)$ times
the density of $\sum_{i=1}^n W_i$ at one. In the density estimate
above take $R=1$ and observe that the odd correction vanishes
at zero. Hence uniformly over $d\ge1$ as $j\to\infty$,
\begin{equation}\label{eq:runsaddle}
 \PP(R_d=j)=\frac{j}{dn}
        \frac{M(t)^ne^{-t}}{\sigma_1\sqrt{2\pi n}}(1+O(j^{-1})).
\end{equation}
In particular for $d/k\to\infty$ use $j=k-1$ and multiply by
$1+O(k/d)$ to estimate $\PP(L_{<}<k)$.

\section{Mixed moments for a characteristic polynomial and its reciprocal}
\label{sec:unitary}

Let $U$ be Haar distributed on $\mathrm U(M)$ and write
$X_j=[z^j]\det(I-zU)$, including $X_0=1$ and $X_1=-\Tr U$.
A normalized mixed moment is the increasing subsequence
distribution function
\begin{equation}\label{eq:secular}
  \frac{\prod_i m_i!}{N!}\,\EE\left[\left(\prod_i X_{m_i}\right)
               \overline{X_1}^{\,N}\right]
       =\PP_{\nu_m}\{\lambda_1\le M\}.
\end{equation}
This is the unitary moment formula of Gorodetsky
\cite[Proposition 4.1, (4.1)]{GMagic} with one
composition equal to $(1^N)$. To see the truncation directly,
the signs cancel and the two symmetric functions paired by
Haar integration are $\prod_i e_{m_i}$ and $e_1^N$.
By Pieri their Schur coefficients at $\la'$ are $K_{\la,m}$
and $f^\la$. Schur orthogonality retains exactly the $\la'$
of length at most $M$, giving \eqref{eq:laws}. This includes
the vanishing of both sides when some $m_i>M$.

For instance, with $N=kd$ and every $m_i=d$, if
$(M-d-2\sqrt N)/B_+\to x\in\R$, then
\[
            \frac{(d!)^k}{N!}\EE\big[X_d^k\overline{X_1}^{\,N}\big]
                                 \longrightarrow F_2(x).
\]
For arbitrary bounded $H$ and no detached letters the limit
at the same threshold is the distribution function of the
largest point of $\cA_{\bw}$ at $x$. With detached letters,
use instead $M_{\rm lead}=m_1$ for the largest count and
$\be,h,\alpha,\theta$ from its group. If
\[
          \frac{M-d-(\be+\be^{-1})\sqrt N}{\sqrt{M_{\rm lead}h}}
                                    \longrightarrow x ,
\]
the limit of \eqref{eq:secular} is
$\PP\{\lambda_{\max}(G(\alpha,\theta))\le x\}$.
These are continuity points since the point process has a
continuous intensity and the matrix has a density.

At the other edge, for $Y_r^{\rm inv}=[z^r]\det(I-zU)^{-1}$ one has
\begin{equation}\label{eq:complete}
 \frac{\prod_i m_i!}{N!}\EE\left[
       \left(\prod_i Y_{m_i}^{\rm inv}\right)
          \overline{Y_1^{\rm inv}}^{\,N}\right]
       =\PP_{\nu_m}\{\la'_1\le M\}.
\end{equation}
Indeed these are the complete homogeneous symmetric polynomials,
so the same Pieri argument pairs coefficients at $\la$ itself,
as in \cite[Proposition 4.1, (4.2)]{GMagic}. Thus
Theorem~\ref{thm:bottom} gives the transition in dimension for
this moment. For equal counts, $k\ge2$ and $M=k-1$, the
moment in \eqref{eq:complete} is exactly the failure probability
of Section~\ref{sec:run}. For $d\le k$ its distance from one
is estimated in \eqref{eq:readall}, and for $d\ge k$ its size
is given by \eqref{eq:missall} and \eqref{eq:runsaddle}.
For arbitrary positive counts with small $b_*$ as in
Section~\ref{sec:saddle}, Theorem~\ref{thm:saddle} estimates
the same normalized moment and its complement to one with
relative errors on both quantities.
Both identities concern mixed moments. Neither identifies a
coefficient in law with a subsequence length.

\section*{AI assistance and verification}
OpenAI Codex (GPT-6) developed the arguments, searched the
literature and wrote and reviewed the manuscript.
Lean 4 with Mathlib checked finite inequalities for repeated
assignments and tangent losses, and a polynomial version of
the division identity in the two-edge calculation.
Exact calculations in Python tested the likelihood, the cycle
identities, small interleavings, path bounds, unitary integrals
and renewal probabilities. Numerical checks compared
the projection with direct determinant calculations and the
inversion with finite tableau sums. They also tested the
two-edge commutator and the first-hole formula with repeated
parameters. A separate JavaScript calculation compared the
tilted expansion with exact probabilities for equal and unequal
counts. These checks cover finite cases. The asymptotic arguments
rely on the written proofs. No independent review is claimed.

\phantomsection

\end{document}